\documentclass[11pt,letterpaper,twoside]{article}
\usepackage[letterpaper,margin=1.04in,headheight=15pt,headsep=18pt,footskip=25pt]{geometry}
\usepackage{amsmath,booktabs,microtype,fancyhdr,tikz,hyperref}
\definecolor{ink}{HTML}{132B3D}
\definecolor{sea}{HTML}{006963}
\definecolor{rulegray}{HTML}{B6C7CD}
\definecolor{gold}{HTML}{A0501A}
\hypersetup{colorlinks=true,linkcolor=sea,citecolor=sea,urlcolor=sea,pdfauthor={Justin Candler},
pdftitle={The Third State Always Matters},pdfsubject={Price counts and loss range in robust policy evaluation}}
\newcommand{\done}{\unskip\nobreak\hfill\hbox{\rule{4pt}{4pt}}\par}
\newcommand{\topic}[1]{\par\medskip\noindent\textit{#1}\enspace}
\newcommand{\proof}{\topic{Proof.}}
\newcommand{\tv}{\operatorname{TV}}
\newcommand{\spn}{\operatorname{span}}
\newcommand{\one}{\mathrm{1}}
\newtheorem{theorem}{Theorem}

\newtheorem{cor}{Corollary}
\newtheorem{prop}{Proposition}
\newcommand{\sect}[2]{\par\noindent{\color{sea}\small\bfseries #1}\par\vspace{5pt}\noindent{\Large\bfseries #2}\par\medskip\noindent}
\DeclareMathSizes{10}{10}{8}{8}
\DeclareMathSizes{10.95}{10.95}{8}{8}
\definecolor{gr}{HTML}{BFCFD5}
\newcommand{\E}{\mathrm{E}}
\begin{document}\color{ink}
\thispagestyle{empty}\vspace*{.45in}
\begin{center}

\vspace{21pt}
{\fontsize{26}{31}\selectfont\bfseries The Third State Always Matters\par}
\vspace{9pt}
{\large Price counts and loss range in robust policy evaluation\par}
\vspace{21pt}
{\large Justin Candler\par}\vspace{3pt}
Nous Enterprises LLC\par
\vspace{6pt}
{\small Preprint, version 1.0 \quad $\cdot$ \quad 23 December 2026}
\end{center}
\medskip
\begin{quotation}\small
\noindent\textbf{Abstract.}
A forecast couples an immediate loss to a law for the next state. Maximizing the two costs separately can overstate a fixed policy's cost by a factor of order $\ln T$. Can a limit on the number or range of losses make two states as powerful as three? We prove a strict increase in the worst logarithmic coefficient for every positive pair of budgets. Losses lie in $[0,1]$, shared cost is at least one and total variation is at most $1/4$ within menus and $1/2$ across rows. Positive menu maxima, called prices, span at most a factor $T^p$ and number at most $A\ln T$ up to rounding. We determine the two-state coefficient and represent the three-state limit by finite sequences. A third state permits an early payment at a price used again later. At the minimum count for the full range rate, five logarithmic gaps recur. At a benchmark budget the three-state coefficient lies between $0.71337856$ and $0.75486830$. We identify an exact capital-ratio threshold for a rule that charges only payments too large to recur. A separate construction shows why delaying every charge until the last use can defeat a bound at intermediate dates. Global sharpness of the benchmark construction remains open.
\end{quotation}
\bigskip
\begin{quotation}\small\noindent\textbf{Keywords.} Robust Markov decision processes, policy evaluation, uncertainty coupling, total variation, sharp bounds, finite-state models.
\end{quotation}

\newpage
\sect{CONTENTS}{The argument at a glance}
Theorem A answers the state-count question. Theorems B and C describe what happens as prices become scarce. Sections 16 and 17 examine a possible exact formula for the frontier between these regimes.

\bigskip
{\small\renewcommand{\arraystretch}{1.23}
\noindent\begin{tabular*}{\linewidth}{@{}l@{\quad}l@{\extracolsep{\fill}}r@{}}
\toprule
Section & Topic & Page\\\midrule
1 & Introduction, example and related work & 3\\
1.4 & Notation and proof dependencies & 7\\
2 & Model and strict state comparison (Theorem A) & 8\\
3--5 & Localization and the distribution of cost & 16\\
6--7 & Range laws for three states and growing state spaces & 20\\
8--9 & Continuation geometry and finite examples & 24\\
10--11 & The five logarithmic gaps (Theorem B) & 27\\
12 & Threshold for the full three-state rate & 38\\
13--15 & Representation by finite words and computation & 40\\
16 & Periodic tests and counterexamples & 52\\
16.5 & Seven dates and the improved benchmark & 57\\
17 & Support without a loading charge & 64\\
17.9 & Five capital ratios (Theorem 12) & 73\\
17.13 & Comparable inputs and the cost of averaging & 77\\
17.23 & Limits of separate reward estimates (Theorem 14) & 87\\
17.27 & Optimal payments and stability of two constructions & 91\\
17.30 & Large payments and the cutoff (Theorem 17) & 94\\
17.34 & The cost of deferring charges (Theorem 18) & 98\\
18 & Quantitative penalty for too few prices (Theorem C) & 99\\
19 & Conclusion and open question & 103\\
20 & Proof coverage and research process & 104\\
 & References & 105\\
A & How Many States Really Matter? & A-1\\
\bottomrule
\end{tabular*}}
\bigskip

\noindent Appendix A can be read separately. It develops a geometric criterion for reducing the state space and a finite count-and-range bound. Its equations, results and references use local numbering.

\newpage
\sect{1 \quad INTRODUCTION}{What can one more state buy?}
Suppose two forecasts agree about the expected total cost. One predicts a costly event today and a quiet day tomorrow. The other predicts no cost today but sends the system toward a costly state. Taking the worse prediction at each step can count both costs. A long sequence of such choices can build a large ratio even when the possible transition laws remain close.

Each time the evaluator combines incompatible forecasts, it can gain another contribution to the ratio. Two restrictions limit this effect. One is the range between the smallest and largest positive losses that enter the split sum. The other is the number of distinct amounts, which we call prices. A price counts once across the entire horizon, however often it is paid. We ask whether these restrictions can ever make two states as powerful as three.

\topic{The answer.} For any positive growth allowances for range and count, the largest asymptotic coefficient with three states strictly exceeds its two-state counterpart. This is a statement about extreme models. Adding a redundant state to a particular model can leave its evaluation unchanged.

With two states, subtracting a common continuation value leaves just one coordinate to carry the discrepancy. Reusing a price yields successively smaller gains as the shared value grows along the trace. A third state leaves a second coordinate available. It can carry a small amount forward and pay the next cycle's price before the current cycle has ended. That payment improves the ratio while adding only one boundary price over arbitrarily many repetitions.

\topic{One comparison.} Write $g=80-16\sqrt{17}$, $\lambda=\ln g$ and $c=(153-\sqrt{17})/(68\lambda)$. Choose the range exponent $p_*=c\ln3$ and the price density $A=c$. The table compares the largest limiting ratios divided by $\ln T$.
\begin{center}\small
\begin{tabular}{@{}ll@{}}\toprule
State allowance & Coefficient of $\ln T$ at the benchmark\\\midrule
Two & $c\ln3/\ln4=0.6569053645\ldots$\\
Three & $0.71337856913337<V(p_*,c)<0.754868296598$\\
Three with the count cap removed & $c^2\ln3=0.7548698467\ldots$\\
Unrestricted finite & $c=0.8289222795\ldots$\\\bottomrule
\end{tabular}
\end{center}
Here two states already have enough prices to attain their range bound. Three states would benefit from more prices. The number of states in the last row can grow with the horizon. The first row follows from Theorem A, the second from Theorems 10 and C, and the last two from Theorems 3 and 4.

\newpage

\sect{1.1 \quad A FINITE EXAMPLE}{A split between today and tomorrow}
There are three states A, B and C. On the final date, give each state one forecast. Only A incurs a loss, of one. All rows coincide. The shared and split continuation values are both $(1,0,0)$. A day earlier, B offers two forecasts.
\begin{center}
\begin{tabular}{@{}lccc@{}}
\toprule
Forecast & Loss today & Probability of A & Joint cost\\
\midrule
Collect now & $1/4$ & $0$ & $1/4$\\
Continue & $0$ & $1/4$ & $1/4$\\
\bottomrule
\end{tabular}
\end{center}
\noindent All remaining probability goes to C. Use only the zero-loss row concentrated at C in the other states. The largest total variation distance is $1/4$. Starting in B, the shared value is $1/4$ and the split value is $1/2$. The split arithmetic attributes half its value to a certain loss of $1/4$ and half to a loss of one seen with probability $1/4$. These are equal contributions from two distinct scales. This example illustrates the recursion before imposing an exposure floor.

\topic{What is counted.} At each state and date, take the largest immediate loss offered by any forecast. Those maxima are the loss levels. A small loss on an alternative forecast can change the shared optimum, but it does not enter the split sum directly. A level contributes its amount times the expected number of visits under split continuation choices. We measure shares of this weighted sum.

\topic{The value of exact reuse.} Paying $3/16$ of a shared cost of $1/4$ uses the same amount as paying $1/4$ of a shared cost of $3/16$. This identity drives the finite counterexample in Theorem 8. It explains why a search restricted to the extreme transition probabilities of a single update can miss a better construction. Equality of two payments is a constraint across updates.

\topic{Guide to the argument.} Section 2 proves the state comparison. Sections 3--9 describe which loss scales contribute and compare three states with a growing state space. Sections 10--12 determine the minimum price density for the full three-state rate and the spacing forced at that density. Sections 13--15 reduce the two-budget problem to finite sequences. Section 16 improves the lower bound. Section 17 tests sharpness. Theorem 14 explains why the two rewards must be studied jointly. Theorems 16--18 examine payment choice and the timing of charges. Section 18 quantifies the cost of too few prices. Appendix A relates the number of states to continuation values. Its numbering is local.

\newpage

\sect{1.2 \quad RELATED WORK}{Which uncertainty has been separated?}
A discrepancy is possible before there is any question about the order of decisions. Fix a continuation vector $f$ and a compact menu $M$. Write $\mathcal L$ and $\mathcal P$ for its loss and row projections. Then
\[
 \max_{\ell\in\mathcal L}\ell+\max_{P\in\mathcal P}Pf
 -\max_{(\ell,P)\in M}(\ell+Pf)
 =\min_{(\ell,P)\in M}\{(\max\mathcal L-\ell)+(\max_{Q\in\mathcal P}Qf-Pf)\}.
\]
The right side is the smallest total shortfall of any one forecast. It vanishes exactly when a common maximizer exists. Even a convex menu can have a strictly positive shortfall. Taking a convex hull preserves all three maxima. Taking the product of the projections can change the third.

\topic{How much can a product cost?} Gorissen and den Hertog [8] explain how imposing separate robust bounds for terms in a sum can introduce conservatism. Bertsimas et al.\ [5, Theorem 3.2] bound the ratio of adaptive objective values by shrinkage factors for convex uncertainty sets in the nonnegative orthant, subject to positivity and finiteness conditions. In the recursion below the shared and split continuations can themselves differ. Moreover, moving a payment by an arbitrarily small amount can change whether a level already occurs at another date. A comparison at a single fixed $f$ cannot count these coincidences.

\topic{Which maximizers must agree?} Xu and Mannor [3] model uncertainty in the distribution of model parameters. Wiesemann, Kuhn and Rustem [10] study robust policies for uncertain transition laws. Goyal and Grand-Clément [11] allow different rows to depend on a common uncertain factor matrix. Li and Shapiro [9] compare game and static formulations. Grand-Clément, Si and Wang [4, Theorem 1, (3.3)] ask when a single kernel solves statewise minimizations simultaneously. Here the policy is fixed and the menus already allow a separate choice in each state. The two incompatible choices occur \emph{inside} one state at one date. Both evaluations admit backward induction.

\newpage
\sect{1.3 \quad PRIOR RESULTS}{What the two budgets change}
\topic{A value gap need not indicate a change of policy.} In a multistage inventory example of Xin and Goldberg [12, Theorem 7 in the preprint], strong time consistency coexists with values $5$ and $\sqrt{26}$. That example compares a static formulation with a distributionally robust dynamic program. Our policy has no decision left to optimize. We vary the entire admissible model and ask how fast the worst ratio grows.

\topic{What is scarce?} Mannor, Mebel and Xu [13] budget deviations from nominal parameters. In our setting a price can occur in every state on every date and cost one unit of count. Conversely, two prices separated by an arbitrarily small amount cost two. There is no nominal model. Range bounds how far apart the positive levels can lie. Count bounds how many different levels can occupy that range. Theorem A compares two and three states even when either budget is very small.

\topic{What enters from earlier work?} Theorem 5 of [1] counts distinct \emph{vectors} of menu maxima across dates. With $k$ states and $m$ positive prices there can be $(m+1)^k$ such vectors, including zeros. A bound linear in their number need not resolve a coefficient on the scale $\ln T$ when $m$ itself grows as $\ln T$. For at most three states under the variation and loss caps of Section 2, [2, Theorem 5] gives, whenever $J>0$,
\[
 S/J\le c\ln(T/J)+4.0241 .
\]
Sections 4--5 use the two-coordinate comparison behind this estimate to isolate a band of prices. Section 6 counts the prices in the earlier extremal cycle. Sections 10--11 use the \emph{strict} comparisons of the same certificate to control departures from that cycle. Knowing the coefficient alone would give no such conclusion. The evidence archive includes the finite comparison checks.

\topic{Three useful parallels.} The oscillation estimate is classical [6]. Equal contributions on log intervals also arise with an equal-revenue tail [7], although here the measure weights cost rather than visits. As in graph-based Lyapunov bounds [14], a certificate must survive every permitted update. Here the quantity charged at an update depends on which prices have already occurred. Theorem 14 tests one particular choice of what information to keep.

\newpage
\sect{1.4 \quad READING GUIDE}{How the results fit together}
\noindent The comparison, the structure of near equality and the numerical value of the optimum are separate questions. Arrows indicate the main inputs to each conclusion.
\begin{center}
\begin{tikzpicture}[x=1cm,y=1cm,every node/.style={align=center,font=\small},src/.style={text width=5.18cm,inner sep=5pt,draw=rulegray},res/.style={text width=6.18cm,inner sep=5pt,draw=sea,fill=sea!4}]
\node[src] (a) at (0,0) {Scalar trace and early payment\\Sections 2.2--2.7};
\node[src] (b) at (0,-1.8) {Word representation\\Theorem 7 and Proposition 4};
\node[src] (d) at (0,-3.6) {Three-state certificate [2]\\Localization and inverse estimates};
\node[res] (x) at (7.1,0) {\textbf{Theorem A}\\Strict separation at all budgets};
\node[res] (y) at (7.1,-1.8) {\textbf{Theorems 8--18}\\Counterexamples and sharpness tests};
\node[res] (z) at (7.1,-3.6) {\textbf{Theorems B and C}\\Spacing and cost of a count shortfall};
\foreach \i/\j in {a/x,b/y,d/z,b/x,b/z}{\draw[->,thick,sea] (\i.east) -- (\j.west);}
\end{tikzpicture}
\end{center}
Theorem 7 supplies existence of the three-state limit in A and the conversion to words in C. The strict separation from the lower limit already follows from the constructions and their realization. The conclusion about spacing in B uses the inverse estimates directly.

\topic{Notation by scale.} Natural logarithms measure range. A doubling is one unit of $\log_2$ in the scalar comparison.
\begin{center}\small\renewcommand{\arraystretch}{1.24}
\begin{tabular}{@{}p{.23\linewidth}p{.70\linewidth}@{}}
\toprule
Model & Meaning\\\midrule
$T,J,S,H_n(i)$ & Horizon, shared cost, split cost and local maximum loss.\\
$m,R,A,p,s$ & Count, range ratio, count allowance, range exponent and effective exponent $s=\min(p,1)$.\\
$D_k,V_k^{\rm st},V$ & Worst ratio for at most $k$ states, its log coefficient and the three-state coefficient.\\
$c,\lambda,K$ & Three-state range rate, log cost of its cycle and additive constant in the localization bound.\\
\midrule
$X,W,P,B,h$ & Capital, reward, live matrix, removed submatrix and payment vector in a finite word.\\
$x,G_w,m_w$ & Selected exit capital, normalized reward and price count.\\
$K_w,\ell_w,V_k$ & $\ln(1/x)$, loaded cost $K_w+\ln2$ and value with word length at most $k$ in Section 13.\\
$\alpha,\beta$ & Charges for log cost and count on the $F_7$--$E_4$ line from Section 16.7 onward.\\
\bottomrule
\end{tabular}
\end{center}

\newpage
\sect{2 \quad SETTING}{The same forecast must pay both costs}
Let $E$ be a nonempty finite state space. At update $n$, in state $i$, a forecast in the nonempty menu $\mathcal M_{n,i}$ is a pair $(\ell,P)$ with $0\le\ell\le1$ and $P$ a probability row on $E$. Require attainment of the immediate, continuation and joint maxima for any continuation vector. Compact menus suffice. Write $Pf=\sum_jP_j f(j)$. With $J_0=S_0=0$ count dates backwards, so $n$ counts available continuation dates. Put
\begin{align}
 H_n(i)&=\max_{(\ell,P)\in\mathcal M_{n,i}}\ell,\nonumber\\
 J_{n+1}(i)&=\max_{(\ell,P)\in\mathcal M_{n,i}}(\ell+PJ_n),\nonumber\\
 S_{n+1}(i)&=H_n(i)+\max_{(\ell,P)\in\mathcal M_{n,i}}PS_n . \label{eq:bell}
\end{align}
The policy is fixed. A shared evaluator chooses a feasible pair. The split evaluator optimizes its coordinates separately. All rows used in one menu have pairwise total variation distance at most $\delta_{\rm in}=1/4$. All rows used at one date, even across states, have pairwise distance at most $\delta_{\rm all}=1/2$. Here $\tv(P,Q)=\frac12\sum_j|P_j-Q_j|$. No restriction relates rows on different dates.

At a chosen start write $J=J_T(i)$, $S=S_T(i)$ and $z=S/J$ when $J>0$. In asymptotic ratio comparisons impose $J\ge1$. Let $m$ count distinct positive $H_n(i)$ for $n<T$ and let $R$ be the largest divided by the smallest. If the list is empty then $S=J=0$ and the start is ineligible. We use natural logarithms.

\topic{The budgets.} A positive $H_n(i)$ is a price. At horizon $T$, let $D_k(T,A,p)$ be the supremum of $S/J$ with at most $k$ states, $J\ge1$, $R\le T^p$ and $m\le\max(1,\lfloor A\ln T\rfloor)$. Put $s=\min(p,1)$. We write $V_k^{\rm st}(s,A)$ for the limit of $D_k(T,A,p)/\ln T$ when it exists. We abbreviate $V_3^{\rm st}$ to $V$. A subscript on $V$ without the superscript will denote a length restriction in Section 13.

The cap on $s$ has a simple explanation. Zeroing the losses in every menu whose largest loss is below $1/T$ can remove at most one unit of split cost. Since $J\ge1$, these small losses cannot change a leading logarithmic coefficient.

\newpage
\sect{2.1 \quad MAIN RESULT}{The exact cost of the two-state restriction}
A doubling means a factor of two in the ratio of the largest price to the smallest. The relevant horizontal coordinate measures available doublings per permitted price. The vertical coordinate measures gain in the ratio per permitted price.

\textbf{Theorem A (strict state comparison).} Let $F$ interpolate linearly through
\[
 (0,0),\qquad (n+1,\,3/2-2^{-n})\quad(n=1,2,\ldots).
\]
For every fixed $p,A>0$,
\begin{equation*}\tag{A1}
 V_2^{\rm st}(s,A)=A F\left(\frac{s}{A\ln2}\right)< V(s,A).
\end{equation*}
Here $V$ exists by Theorem 7. The two-state coefficient reaches its plateau $s/\ln4$ precisely at $A\ge s/\ln4$. The same results hold for the ceiling count convention. The strict inequality compares suprema. An individual policy may have the same cost under both evaluations.

\topic{Units.} Set $b=s/(A\ln2)$. One unit of $b$ is a factor of two in range per permitted price. At $b=2$, a single active state can give one unit of growth per price. At $b=3$, it can give $5/4$. Additional doublings earn progressively less. When $b<2$, the model may leave part of the count budget unused.

\topic{Plan of proof.} We first bound a finite two-state model without making any assumption about which input has higher cost at the next update. A running maximum along the resulting path separates a bounded error from a sequence of payments on disjoint intervals. Grouping those payments by price gives the polygon $F$. One active state and one absorbing state realize every knot. A mixture of neighboring constructions then realizes the whole curve.

To prove strictness it suffices to improve the positive knots with three states. Most of them admit a common construction. The first two require a separate pair of short sequences. Section 2.7 gives exact rows for both. All comparisons use actual prices, including those used only at the transition between repetitions.

\newpage
\sect{2.2 \quad THE FINITE BOUND}{Following one active coordinate}
\topic{A finite estimate.} For every two-state model of positive exposure with $m$ prices,
\begin{equation*}\tag{A2}
 \frac SJ\le mF\left(\frac{\log_2(2R)}m\right)+6 .
\end{equation*}
Scale all losses so the greatest price equals one. Let $r$ be the largest ratio at any state and date with positive shared value. A zero shared value forces zero split value by induction. Duplicate a state if needed, assigning no incoming mass to its copy.

\topic{Removing a common baseline.}
At each update order the input shared costs as $a+u,a$, $u\ge0$. If $q_0$ is the infimum of the probability placed on the higher state among all rows, use baseline $d=a+q_0u$ at the output. At each node write $y=J-d$ and $v=S-rd$ using that layer's baseline, with initial baseline zero. We have $H\le y\le2$ since $\operatorname{span} J_{n+1}\le1+\frac12\operatorname{span}J_n$.
At the high input let $Y,V$ be the corresponding residuals. For a row maximizing split continuation with high probability $q$, put $P=(q-q_0)u/Y$ when $Y>0$, and zero otherwise. Then $0\le P\le1/2$ and
\begin{equation*}\tag{A3}
 y=PY+e,\quad e\ge0,\qquad H\le e+Y/4,\qquad v\le H+PV.
\end{equation*}
Indeed the loss-maximizing row differs by at most $1/4$ in high probability. The low split cost is at most $ra$. With high split cost $S_h$, the residual continuation is at most $(q-q_0)(S_h-ra)$, since $S_h-ra\le ru$. Also $S_h-ra\le uV/Y$ by $V\le rY$. When $Y=0$, both shared costs equal $a$ and the residual continuation is nonpositive.

\topic{Following the high input.} Start at the earliest positive maximizer of $r$. It has $H>0$, since otherwise a split-maximizing row would assign positive weight to an input with positive shared value already attaining $r$. Thus $y_0\ge1/R$ and $v_0=ry_0$. Stop when $v\le0$, which includes $y=0$. At a live node put $w=v/y$, $z=H/y$, $\alpha'=PY/y$, $\epsilon=1-\alpha'$ and $t=Y/y$. If $Y=0$ then $w\le1$. Otherwise (A3) gives
\[
 w\le z+\alpha' w',\qquad w'=V/Y,\quad
 0\le\alpha'\le1,\qquad t\ge2\alpha',\quad z\le\min(1,t/4+\epsilon).
\]
Follow this high input deterministically. When the capital falls, the small multiplier $\alpha'$ limits how much that fall can cost.

\newpage
\sect{2.3 \quad RECORDS AND REVERSALS}{Why downward moves cost only a constant}
Let $M$ be the largest capital seen so far on the path, initially $y_0$. Set $M'=\max(M,Y)$. Introduce an allowance for falling below the record,
\[
 D(M,y)=
 \begin{cases}1+3\ln(M/y)&0<y<M,\\ 0&y=M.\end{cases}
\]
The logarithm measures how much growth is needed to return to the record. The extra unit pays for the last step back to it.

\topic{Induction along the path.} At a live node there is a subsequence of positive-price visits with successive intervals $[y_i,Y_i]$ ordered from left to right in $[M,2]$, $t_i=Y_i/y_i\ge3/2$, and
\[
 N=\sum_i(z_i-6\epsilon_i)\ge0,\qquad w\le6+D(M,y)+N .
\]
Take the empty list at termination or when $Y=0$. For $Y>0$ let $D'=D(M',Y)$ and let $N'$ be the nonnegative sum for the remaining path, zero if it stops there. Using $\alpha'N'\le N'$ yields
\[
 w\le6+N'+z-6\epsilon+\alpha'D'.
\]
If $\alpha'\ge3/4$ and $y=M$, then $t\ge3/2$ and $D'=0$. Prepend this visit if $H>0$. The next interval starts no earlier than $Y$. If the resulting sum is negative, replace the list by the empty list. If $H=0$, simply omit the visit.

In every other case omit this visit. To justify the omission we need $z+\alpha'D'\le D+6\epsilon$. For $\alpha'\ge3/4$ and $y<M$, either the step reaches the record or it reduces $D$ by at least $3\ln(3/2)>1$. For $\alpha'<3/4$ and $Y\ge y$, use $D'\le D$ and $z\le1\le6\epsilon$. Finally, when $Y<y$ we have $\alpha'\le1/2$ and $D'\le D+1+3\ln(y/Y)$. For $\alpha'>0$,
\[
 \alpha'\ln(y/Y)\le\alpha'\ln(1/(2\alpha'))\le 1-\alpha'.
\]
The left side vanishes at zero. Now $1+\alpha'+3(1-\alpha')\le6(1-\alpha')$. This completes the induction.

At the initial record $D=0$. The retained intervals have disjoint interiors in $[1/R,2]$, so $\sum_i\log_2 t_i\le\log_2(2R)$. It remains to bound their net payment $N$.

\newpage
\sect{2.4 \quad PRICE REUSE}{Charging each distinct price once}
An isolated retained visit earns at most one unit. A repeated price earns less each time, because its denominator has increased since the last retained visit. The argument must allow intervening visits at other prices.
 
\topic{Grouping.} For a price appearing at $n$ retained dates in path order, write $r_i=t_i$ and $\epsilon_i$ for the corresponding factors and losses of weight. The capital at the next such date is at least $r_i$ times the current one. Its entire contribution is therefore at most
\[
 \min(1,r_1/4+\epsilon_1)
 \left(1+\sum_{j=1}^{n-1}\prod_{i=1}^j r_i^{-1}\right).
\]
Put $R_i=\max(2,r_i)$. Replace the prefactor by $\min(1,R_1/4)$ and use $R_i$ in all products. The original expression exceeds the new one by at most $3\epsilon_1+2\sum_i\epsilon_i$. Indeed the sum including one is at most three. Telescoping each product costs at most $3(1/r_i-1/R_i)$ per changed factor after summing the geometric tail, and $1/r_i-1/R_i\le 2\epsilon_i/3$.

Let $u=\log_2 R_1\ge1$. The new expression is at most
\[
 \min(1,2^u/4)\left[1+2^{-u}(2-2^{2-n})\right]\le F(n-1+u).
\]
For $u\ge2$ the left side decreases from $F(n+1)$. On $[1,2]$ it is convex and bounded at the endpoints by $F(n)$ and $F(n+1)$. Since $F$ has slope at most $1/2$ and $\log_2(R_i/r_i)\le2\epsilon_i$, this gives $F(\sum_i\log_2 r_i)+6\sum_i\epsilon_i$ as a bound. Pad with zero-cost groups, apply concavity across $m$ prices and subtract the $6\epsilon_i$ already included in $N$. Thus
\[
 r\le6+N\le6+\sum_{j=1}^m F(B_j)
       \le6+mF\left(\frac{\log_2(2R)}m\right),
\]
where $B_j$ sums the retained doublings for price $j$. This proves (A2).

\topic{What makes the estimate uniform.} The same allowance of six pays for omitted dates in Section 2.3 and for replacing the retained growth factors by factors of at least two here. There is no further charge per reversal or per price. We make no claim that six is the smallest possible constant.

\newpage
\sect{2.5 \quad ATTAINMENT}{The sharp two-state construction}
For $p\le1$, (A2) gives the required asymptotic upper bound. For $p>1$, zero losses in every menu with maximum below $1/T$. The split cost drops by at most one, the shared cost cannot increase and the remaining range is at most $T$. If no exposure survives at the start, its original ratio is at most one. Otherwise apply (A2) to the remaining model and add one using $J\ge1$. The function $mF(B/m)$ is nondecreasing in $m$ by concavity and $F(0)=0$.

\topic{An exact building block.} Keep one absorbing zero state. From the active state with current shared cost $x$, take $n-1$ successive live probabilities $1/2$ and a final $1/4$. At every date use the same price $h=2^{-(n+1)}x$. Offer the row with live probability $P$ and zero loss, and a second row with loss $h$ and live probability $P-h/X$, where $X$ is the shared input on that date. Since $h/X\le1/4$ and $P\ge1/4$, all rows are feasible. The two forecasts tie in shared cost. With split input $W$ the update is
\[
 X'=PX,\qquad W'=PW+h.
\]
The output shared cost is $h$. The ratio increases by exactly
\[
 1+\sum_{j=2}^n2^{-j}=3/2-2^{-n}.
\]
Scaling the next block from the previous output adds these increments, using just one further price per block.

\begin{center}
\begin{tikzpicture}[x=1.9cm,y=1.49cm]
\foreach \y/\v in {0/0,.5/.5,1/1,1.5/1.5}{\draw[gr] (0,\y)--(6.15,\y);\node[left] at (0,\y){\small $\v$};}
\draw[ink,->] (0,0)--(6.28,0);
\draw[ink,->] (0,0)--(0,1.8);
\foreach \x in {1,2,3,4,5,6}{\node[below] at (\x,0){\small $\x$};}
\draw[sea,line width=1.35pt] (0,0)--(2,1)--(3,1.25)--(4,1.375)--(5,1.4375)--(6,1.46875);
\foreach \x/\y in {2/1,3/1.25,4/1.375,5/1.4375,6/1.46875}{\fill[sea] (\x,\y) circle(1.65pt);}
\node[anchor=west] at (.13,1.79){\small Gain per permitted price};
\node at (3,-.60){\small Doublings of range per permitted price $b$};
\end{tikzpicture}
\end{center}
\noindent{\small\textbf{Figure 1.} The sharp two-state function $F$. The gain from one extra doubling halves at successive knots from $b=2$ onwards.}

\topic{Fitting both budgets.}
For $b\ge2$ use the two neighboring knots of $F$ in the proportions giving $b$. For $b<2$ use the origin and the first positive knot, treating the origin as an unused allowance. Begin with a common-row seed of losses $(1,0)$. For fixed $0<\delta<1$ round the two multiplicities down from their proportions times $(1-\delta)A\ln T$. There is room for the seed price. The final exposure $x$ satisfies $x\ge T^{-(1-\delta)s}$, and the range is $1/x$.

Use a common row reading the active state. The shared and split outputs are constant across states, so repeating the entire block $\lceil1/x\rceil$ times adds the two costs separately, with all the same prices. This takes $O(T^{(1-\delta)s}\ln T)=o(T)$ dates. Pad with zero-loss common rows. Sending $\delta$ to zero proves the formula in (A1). At $0<p<1$, rounding down from the full budget and omitting a bounded number of cycles to allow the seed suffices, so the error in $D_2$ is $O_{p,A}(1)$.

\newpage
\sect{2.6 \quad THREE STATES}{Paying next period's price early}
For three states, keep the third state absorbing. On the two live states let $X$ be shared capital and let $W$ be the split contribution starting from zero. A date specifies a nonnegative matrix $P$ with row sums at most $1/2$ and prices $h_i\le B_iX$ for subrows $0\le B_i\le P_i$ of mass at most $1/4$. Offer $(0,P_i)$ and $(h_i,P_i-B_i)$, completing both rows at the absorbing state. The updates are $X'=PX$ and $W'=PW+h$. A transported initial multiple of $X$ carries through unchanged as the same multiple of the new $X$.

\topic{Coordinates for comparing cycles.}
Start at $X=(1,0)^\top$. If a cycle returns to $(\rho,0)^\top$ with gain $G=W_1/\rho$ and $N$ repetitions use at most $Nm_0+O(1)$ prices, write
\[
 b_0=\log_2(1/\rho)/m_0,\qquad y_0=G/m_0.
\]
Finite convex combinations of these points are attainable per price. Indeed allocate the price budget in the mixing proportions, concatenate long runs with each payment scaled by the incoming capital, and use the horizon argument of Section 2.5. A bounded number of additional prices or constant factors in the range is absorbed by $\delta$. The origin permits unused prices or range. In particular, at a given $b$ one may use a point with $b_0<b$.

\topic{A family for all $n\ge3$.}
Put $h=2^{-(n+1)}$, $\rho=h/(1-h/4)$. During the first $n-1$ dates the first state follows the scalar construction, paying $h$ with live row $(1/2,0)$. The second state is unused except on dates $n-2,n-1$. Use the following rows, in actual probability units.
\begin{center}\small
\begin{tabular}{@{}clccc@{}}\toprule
Date & State & Live row & Price & Output capital\\\midrule
$n-2$ & Second & $(1/16,0)$ & $h$ & $h$\\
$n-1$ & Second & $(0,\rho)$ & $\rho h$ & $\rho h$\\
$n$ & First & $(1/4,1/4)$ & $h$ & $h+\rho h/4=\rho$\\
$n$ & Second & $(0,0)$ & $0$ & $0$\\\bottomrule
\end{tabular}
\end{center}
The second state first draws on capital $16h$. The last payment uses the first state's capital $4h$. The intermediate payment $\rho h$ is exactly the price of the next cycle. This accounts for $N+1$ prices over $N$ cycles.

\newpage
\sect{2.7 \quad INTERPOLATION}{Strict improvement at every budget}
Put $g_n=3/2-2^{-n}$. When it first receives $h$, the second state has ratio $L_n=1+(1-2^{-(n-3)})/8\ge1$. Paying $\rho h$ raises its ratio to $1+L_n$. At the final date the scalar contribution is $hg_n$ and the second state contributes $\rho h(1+L_n)/4$. The cycle gain is
\[
 G_n=g_n+\tfrac h4(1+L_n-g_n)>g_n.
\]
Since $\rho>h$, this beats the knot $b=n+1$ while using less range. For $n=3$, $(\rho,G_3)=(4/63,709/512)$.

\topic{A second cycle.}
For the two smallest knots use a four-date construction with $a=1/8$ and $b'=5/256$. Its rows below are multiplied by four. At each output take up to $1/4$ mass from the higher input first to form $B_i$.
\begin{center}\small
\begin{tabular}{@{}cccc@{}}\toprule
Date & Rows of $4P$ & Prices & Output capital\\\midrule
1 & $(1/2,0),(2,0)$ & $(a,a)$ & $(1/8,1/2)$\\
2 & $(1,1),(1,0)$ & $(a,b')$ & $(5/32,1/32)$\\
3 & $(3/8,5/8),(2,0)$ & $(b',b')$ & $(5/256,5/64)$\\
4 & $(1,1),(0,0)$ & $(b',0)$ & $(25/1024,0)$\\\bottomrule
\end{tabular}
\end{center}
Direct substitution gives $\rho=25/1024$, $G=1937/800$ and two prices per cycle. Combine this cycle with $E_6$ from Section 16.3, interchanging the live coordinates of $E_6$. For completeness the rows below are in its original order. Each entry gives one row of $4P$.
\begin{center}\small\begin{tabular}{@{}lcccccc@{}}\toprule
Date & 1&2&3&4&5&6\\\midrule
First & $(0,2)$ & $(2,0)$ & $(1,1)$ & $(1,1)$ & $(1,1)$ & $(0,0)$\\
Second & $(0,1)$ & $(0,4/3)$ & $(0,4/3)$ & $(0,1)$ & $(1/12,11/12)$ & $(1,1)$\\\bottomrule
\end{tabular}\end{center}
Use maximum feasible payments for $E_6$ except for the first row on date two, which pays $1/16$. Its prices are $1/4,1/16,1/48,1/144,5/2304$ and its gain is $1373/300$. The resulting $(b_0,y_0)$ points in order are
\[
 \left(\tfrac15\log_2(9216/25),\tfrac{1373}{1500}\right),\
 \left(\log_2(32/5),\tfrac{1937}{1600}\right),\
 \left(\log_2(63/4),\tfrac{709}{512}\right).
\]
Linear interpolation between the first two at $b=2$ gives $1.00480981\ldots>1$. Between the last two at $b=3$ it gives $1.25377494\ldots>5/4$. Interpolate the strictly improved knots, including the origin for $0<b<2$. This proves the strict part of (A1).\done

\newpage
\sect{3 \quad LOCALIZATION}{The price of a band of losses}
For each state and date fix any row $P_{n,i}$ maximizing the split continuation in (1). For a set $D$ of loss levels define
\begin{equation}
 W^D_0=0,\qquad W^D_{n+1}(i)=H_n(i)\one_{\{H_n(i)\in D\}}+P_{n,i}W^D_n .
\end{equation}
Write $W(D)=W^D_T(i)$ at the chosen start. This is a finite measure with total mass $S$. Its additivity depends on using the same maximizing rows across sets. In general the rows maximizing the contribution from just one band can differ from these rows.

Put
\[
 \rho=\sqrt{17},\quad g=80-16\rho,\quad
 c=\frac{153-\rho}{68\ln g},\quad K=4.0241.
\]
We use a rounded-up rational constant $K$ throughout. No optimality is claimed for the additive constants.

\begin{theorem}[Localization]\label{band}
Suppose $|E|\le3$, $0<a\le b$, and $e_n\ge0$. At each date $n<T$ suppose that every selected maximum $H=H_n(i)\in D$ satisfies
\[
 H\le b\qquad\mathrm{and}\qquad (H\le e_n\ \mathrm{or}\ H\ge a).
\]
Then
\begin{equation}
 W(D)\le \bigl(K+c\ln(b/a)\bigr)J+\sum_{n<T}e_n.
\end{equation}
In particular, if there is a positive maximum, then
\begin{equation}
 S\le (K+c\ln R)J.
\end{equation}
Neither assertion needs a positive lower bound on exposure.
\end{theorem}

\topic{Reduction to the unit cap.} At every unselected menu set all its losses to zero. At every selected menu divide every loss by $b$. Retain all rows, including those whose original losses were positive. The new maxima are attained because a zeroed menu requires only a continuation maximum. The new shared cost satisfies $\widehat J_n\le J_n/b$ by monotonicity. The original split rows remain feasible, so $b\widehat S_n\ge W_n^D$ by induction. Thus it suffices to prove the inequality for all menus together with cap one, lower cutoff $v=a/b$ and small-loss allowances $\eta_n=e_n/b$. Equation (4) then follows by selecting every positive level and taking all allowances zero.

\newpage
\sect{4 \quad PROOF OF THEOREM 1}{A step that charges only small losses}
Set $r=K-c\ln v$ and $w_n=\sum_{d<n}\eta_d$. The induction will prove $S_n\le w_n+rJ_n$. The difficulty is that a loss and a continuation can be collected on different rows. We recall precisely the two-coordinate implication from [2, Sections 6--7] that controls this difference.

\topic{The certificate used here.} Write $B(x)=Kx-cx\ln x$ with $B(0)=0$. For two centered shared values $X,Y$ and split values $U,V$, the assertion $\mathcal I$ consists of 26 inequalities of the form
\begin{equation}
  p\cdot(U,V)+q\cdot(X,Y)\le B\bigl(p\cdot(X,Y)\bigr),
\end{equation}
where $p$ is a probability vector and $q$ is a signed vector. The coordinate tests give $U\le B(X)$ and $V\le B(Y)$. The zero tuple passes. Decreasing split entries preserves the tests. The following two implications are the precise inputs from the certificate.

\begin{enumerate}
\item Suppose $\mathcal I$ holds and $0\le Y\le X\le2$. For each of two outputs choose $a',b'\ge0$ with $a'+b'\le1/2$, and set
\[
 t=a'X+b'Y,\qquad
 \Delta=\min(a',1/4)(X-Y)+\min(a'+b',1/4)Y.
\]
If its output pair $(j,s)$ obeys
\[
 t\le j\le2,\qquad s\le a'U+b'V+\Delta+(j-t),
\]
then the two outputs together satisfy $\mathcal I$.
\item Given two outputs satisfying $\mathcal I$ and $s\le rj$ in both coordinates, subtracting $\xi$ from both shared entries and $r\xi$ from both split entries preserves $\mathcal I$ for $0\le\xi\le\min j$.
\end{enumerate}
These implications are proved in the accompanying source as \texttt{Cert.active} and \texttt{Cert.rebase}. The first uses convexity on the regions cut out by the two minima and finite tests at their vertices. The second permits a change of the state carrying the smallest shared cost.

\topic{Inductive assertion.} Suppress $n$ and write $m_0=\min J_n$, $w=w_n$. In addition to the coordinate bound, maintain $0\le J_n-m_0\le2$ and (5) on every ordered pair of states, with centered coordinates $J_n-m_0$ and $S_n-w-rm_0$. All assertions hold at time zero.

\newpage
\sect{4.1 \quad THE COMMON BASELINE}{Two nested events control all rows}
Keep the two largest centered shared entries $X\ge Y$ and their split entries $U,V$. Discard a minimizing state. Its centered split entry is nonpositive. When fewer than three states are available, one may add copies of a minimizing state carrying no incoming mass. For a row $P$ let $A,B'$ denote its probabilities of the two retained states. Over all rows at this date form
\[
 h=\inf A,\quad l=\inf(A+B'),\quad
 \mu=h(X-Y)+lY,\qquad d=m_0+\mu .
\]
Each event probability varies by at most $1/2$. Hence $0\le PJ_n-d\le X/2$. In particular, writing $j_i=J_{n+1}(i)-d$ and $s_i=S_{n+1}(i)-w-rd$ gives $H_n(i)\le j_i\le2$.

For the split row $P$ at $i$, if $B'\ge l-h$ put $(a',b')=(A-h,B'-l+h)$. Otherwise put $b'=0$ and $a'=(AX+B'Y-\mu)/X$, using zero when $X=0$. In either case both coefficients are nonnegative, their sum is at most $1/2$, and $t=a'X+b'Y=PJ_n-d$. Also $a'\le A$ and $b'\le B'$. The removed masses have shared value $\mu$. Since $U\le rX$ and $V\le rY$, they have split value at most $r\mu$. Thus
\[
  s_i\le H_n(i)+a'U+b'V .
\]

For a row $Q$ attaining the largest immediate loss, feasibility gives $j_i\ge H_n(i)+QJ_n-d$ and $j_i\ge t$. The difference $(P-Q)J_n$ is at most both $t$ and $X/4$. These bounds give $(P-Q)J_n\le\Delta$ when $a'+b'\le1/4$ or $a'\ge1/4$, respectively. In the remaining case $b'>0$, so $a'=A-h$. The two event differences are at most $a'$ and $1/4$ respectively, again giving $\Delta$. Consequently $H_n(i)\le j_i-t+\Delta$. The first certificate implication now applies to every output pair.

\topic{Closing the induction.} If $H_n(i)\ge v$, then $j_i\ge v$ and $s_i\le B(j_i)\le rj_i$. If $H_n(i)\le\eta_n$, feasibility of $P$ gives
\[
 S_{n+1}(i)\le \eta_n+w+rPJ_n\le w_{n+1}+rJ_{n+1}(i).
\]
Thus every output satisfies the new coordinate bound. Decrease all the $s_i$ by $\eta_n$ and apply the second implication with $\xi=\min_i j_i$. This restores the assertion at the actual minimum and completes the proof.\done

\newpage
\sect{5 \quad RIGIDITY}{Equal cost on equal logarithmic intervals}
Let $T>1$, $J\ge1$, and choose maximizing continuation rows as in (2). Since $S\ge J$, the following cumulative share is well defined.
\[
 F_T(u)=\frac{W([T^{-u},1])}{S},\qquad 0\le u\le1 .
\]
A loss of one enters at zero. Values below $1/T$ lie outside the displayed interval. We do not condition on observations above that cutoff.

\begin{theorem}[Distribution of split cost]\label{law}
With at most three states,
\begin{equation}
 \sup_{0\le u\le1}|F_T(u)-u|
 \le \delta_T:=\frac{K+1+|z-c\ln T|}{z}.
\end{equation}
For any sequence with $z/\ln T\to c$, the convergence to the uniform distribution is uniform in $u$ and in the maximizing choices.
\end{theorem}

\proof Theorem 1 with zero allowance bounds the numerator by $(K+cu\ln T)J$. For the complement use $a=1/T$, $b=T^{-u}$ and $e_n=1/T$. Every smaller level satisfies the disjunction in that theorem, including those arbitrarily close to zero. Hence
\[
 S-W([T^{-u},1])\le1+\bigl(K+c(1-u)\ln T\bigr)J .
\]
Divide by $S$ and use $1/J\le1$. The two estimates give (6), and $\delta_T\to0$ under the stated limit.\done

\topic{A test for missing scales.} Let $0\le u<v\le1$. Subtract the two cumulative shares. The fraction of split cost from $[T^{-v},T^{-u})$ differs from $v-u$ by at most $2\delta_T$. If the band is absent, then $(v-u)z\le2(K+1+|z-c\ln T|)$. A fixed gap therefore rules out the full rate, even if the largest and smallest losses are far enough apart. Conversely, a wide range alone provides no guarantee that the split cost is large.

\topic{Which losses are constrained?} The theorem concerns the loss actually charged by the split evaluator. It permits tied maximizing rows to send their probability mass to different states. It also permits extremely small levels whose aggregate weight vanishes. It does not assert convergence of raw state frequencies, of the shared optimizer's prices or of the unweighted list of menu maxima.

\newpage
\sect{6 \quad MATCHING MODELS}{The sharp three-state range law}
For $p\ge0$, let $D_3(T,p)$ be the supremum of $z$ over the models of Section 2 with $|E|\le3$, $J\ge1$ and $R\le T^p$. The model may depend on $T$. There is no count restriction in this definition.

\begin{theorem}[Three-state range law]\label{range}
For every fixed $p\ge0$,
\begin{equation}
 \lim_{T\to\infty}\frac{D_3(T,p)}{\ln T}=c\min\{p,1\}.
\end{equation}
If $0\le p<1$, then $D_3(T,p)=cp\ln T+O_p(1)$. For $p\ge1$ the lower bound is $c\ln T-c\ln\ln T-O(1)$.
\end{theorem}

\proof Equation (4) gives $z\le K+cp\ln T$. Applying (3) directly to all levels with $a=e_n=1/T$ and $b=1$, gives $z\le1+K+c\ln T$. The sharper bound $K+c\ln(T/J)$ follows from [2, Theorem 5]. For $p=0$ a constant unit loss suffices for the claimed order.

\topic{A cycle with known prices.} We use the three-state construction of [2] and track every offered maximum. Work backwards. A seed uses a common row concentrated on A with respective losses $(1,0,0)$. During the active dates C has zero loss and stays at C. Write $(x,y)$ for the shared values at A and B relative to C, and $(u,v)$ for the corresponding split values. Initially both pairs equal $(1,0)$. Each menu in the table has a zero-loss row and a paid row. Entries give probabilities of A and B. All remaining mass goes to C.
\begin{center}
\begin{tabular}{@{}lccc@{}}
\toprule
Menu & Zero-loss row & Paid row & Loss on paid row\\
\midrule
I & $(1/2,0)$ & $(1/4,0)$ & $x/4$\\
II & $(1/4,1/4)$ & $(0,1/4)$ & $x/4$\\
III & $(0,1/4)$ & $(0,0)$ & $y/4$\\
\bottomrule
\end{tabular}
\end{center}
The two forecasts tie in shared value, and the zero-loss row maximizes split continuation. The menus are admissible because each shift moves mass $1/4$ and every active row leaves at least half its mass at C. Use (I, II) at A and B, then (II, III) twice. The displayed losses are computed from the preceding values, so this prescription generates fixed numerical menus before evaluation.

\newpage
\sect{6.1 \quad RANGE ACCOUNTING}{Five prices suffice per cycle}
Write $X=(x,y)^\top$ and $U=(u,v)^\top$. Substitution in (1) gives $X'=PX$ and $U'=PU+QX$ after the three dates, where
\[
 64P=\begin{pmatrix}4&2\\1&1\end{pmatrix},\qquad
 64Q=\begin{pmatrix}9&2\\3&2\end{pmatrix}.
\]
Put $\sigma=1/g=(5+\rho)/128$ and $\Gamma=c\ln g$. To check growth without a limiting eigenvector argument, use
\[
 M=2x+(\rho-3)y,\quad
 N=2u+(\rho-3)v+(2-14\rho/17)y .
\]
Multiplication gives $M'=\sigma M$ and $N'=\sigma(N+\Gamma M)$, with $M=N=2$ initially. A common zero-loss readout with row $(2,\rho-3,0)/(\rho-1)$ therefore gives block shared cost $j_k=2\sigma^k/(\rho-1)$ after $k$ cycles and block ratio at least $1+k\Gamma$, since $2-14\rho/17<0$.

The distinct positive prices within one cycle are drawn from
\begin{equation}
 \frac{x}{4},\qquad \frac{x}{8},\qquad
 \frac{x+y}{16},\qquad \frac{3x+y}{64},\qquad \frac{x+y}{64}.
\end{equation}
Since $0\le y\le x\le1$ throughout the cycle boundaries, each is at least $x'/4$. The first shared coordinate decreases and bounds the readout from above. Thus every positive price is at least $j_k/4$. Counting the seed gives at most $5k+1$ levels.

\topic{Fitting the horizon.} The common readout adds constant offsets to the next block. Both recursions propagate these offsets exactly. Repeat the block $\lceil1/j_k\rceil$ times and pad by common zero-loss dates. This meets the exposure floor with unchanged ratio, uses $H_k=(3k+2)\lceil1/j_k\rceil$ dates before padding, and has $R\le4/j_k\le H_k$ for $k\ge1$.

For $0<p<1$, take $k=\lfloor\ln(T^p/(2(\rho-1)))/\ln g\rfloor$ at sufficiently large $T$. Then $4/j_k\le T^p$ and $H_k=O(T^p\ln T)=o(T)$. For $p\ge1$ take $k=\lfloor(\ln T-\ln\ln T-C)/\ln g\rfloor$. A sufficiently large fixed $C$ gives $H_k\le T$ since $H_k=O(kg^k)$. The ratio $1+k\Gamma$ gives both lower estimates.\done

\newpage
\sect{7 \quad GROWING STATE SPACES}{When the number of prices also matters}
Now allow any finite state space at each $T$. For a fixed $A>0$ impose $m\le m_T=\max\{1,\lfloor A\ln T\rfloor\}$ as well as $R\le T^p$. Denote the supremum by $D_{\rm fin}(T,A,p)$. The next result uses the matching models in Appendix A. We keep both limits on a single horizon sequence.

\begin{theorem}[Joint count and range law]\label{joint}
Put $s=\min\{p,1\}$. For all $A>0$ and $p\ge0$,
\begin{equation}
 \lim_{T\to\infty}\frac{D_{\rm fin}(T,A,p)}{\ln T}
 =G(A,p):=\min\left\{\frac{s}{\ln3},\ \frac32 A(1-e^{-s/A})\right\}.
\end{equation}
The matching sequence needs at most $m_T+1$ states.
\end{theorem}

\proof Write $q=\lfloor\ln R/\ln3\rfloor$. Appendix A, Theorem 3, gives the following finite upper bound for positive exposure, even without a floor.
\[
 C(m,R)=
 \begin{cases}
  3/2 &m=1,\\
  q+1+\tfrac12 R\,3^{-q} &m\ge2,\quad R<3^{m-1},\\
  \tfrac32[1+(m-1)(1-R^{-1/(m-1)})]&m\ge2,\quad R\ge3^{m-1}.
 \end{cases}
\]
To see which range is relevant, zero all losses at menus with maximum below $1/T$. This costs at most one in split value along the original maximizing rows. The new shared value is no larger than $J$. The remaining levels have range at most $T^s$. If none remain, the original split cost is at most one. Otherwise the masked model satisfies the displayed bound, with zero split cost at any zero-exposure start by induction. Thus $z\le1+C(m_T,T^s)$.

For a matching lower bound take $R'=\min(T^p,T/(\ln T)^2)$ at large $T$. Then $R'\ln(1+R')=o(T)$, so Appendix A, Corollary 2, yields $C(m_T,R')-o(1)$ at the unit floor. Its construction uses one state per level and one absorbing state. The smaller range leaves enough dates for repeated blocks to reach the floor.

For either input range, $\ln R/\ln T\to s$. Dividing by $\ln T$ gives the first term in (9) if $s<A\ln3$ and the second if $s>A\ln3$. At equality both give $A$. The function $(1-e^{-x})/x$ decreases for $x>0$, which gives the stated minimum. The limit is zero at $s=0$.\done

\newpage
\sect{7.1 \quad COMPARISON}{A state restriction has a measurable cost}
The smallest range exponent permitting rate $c$ with an arbitrary number of states is
\[
 p_*=c\ln3=0.9106642\ldots .
\]
Indeed Appendix A's bound by geometric slices gives $z\le\ln R/\ln3+5/2$ independently of the number of levels. At $p=p_*$, Theorem 4 reaches $c$ with $A=c$. Every $A<c$ gives a strictly smaller value since $A(1-e^{-p_*/A})$ is strictly increasing in $A$. Rounding the count up instead of down leaves the limit unchanged by the same proof.

\begin{center}
\begin{tikzpicture}[x=8.1cm,y=4.25cm,>=stealth]
\draw[rulegray,thin] (0,.4)--(1.22,.4) (0,.8)--(1.22,.8);
\draw[ink,->] (0,0)--(1.27,0) node[right]{$p$};
\draw[ink,->] (0,0)--(0,1.08);
\node[anchor=west] at (.015,1.04) {\small Coefficient of $\ln T$};
\foreach \x/\n in {0/0,.5/0.5,1/1,1.2/1.2} {\draw (\x,0)--(\x,-.019) node[below]{\small $\n$};}
\foreach \y in {.4,.8} {\draw (0,\y)--(-.01,\y) node[left]{\small $0\y$};}
\draw[sea,line width=1.6pt] (0,0)--(1,.910239)--(1.2,.910239);
\draw[gold,line width=1.6pt] (0,0)--(1,.828922)--(1.2,.828922);
\draw[ink,dashed] (.910664,0)--(.910664,.828922);
\draw[ink,thin] (.910664,.754870)--(.910664,.828922);
\fill[sea] (.910664,.828922) circle(2.25pt);
\fill[gold] (.910664,.754870) circle(2.25pt);
\node[fill=white,inner sep=1pt] at (.910664,-.08) {$p_*$};
\node[anchor=east,text=sea] at (.8,.91) {\small Arbitrarily many states};
\draw[sea] (.79,.88)--(.85,.774);
\node[anchor=west,text=gold] at (.935,.56) {\small Three states};
\draw[gold] (1.02,.61)--(1.07,.82);
\end{tikzpicture}

\begin{minipage}{.93\linewidth}\small
\textbf{Figure 2.} Sharp rates under a range restriction alone. The upper curve follows by taking $A\ge1/\ln3$ in (9) and using the count-independent bound after truncation. The dots mark the two rates at the same exponent $p_*$.
\end{minipage}
\end{center}

\topic{Answer to Appendix A, Section 11.} Three states cannot attain the joint target in Appendix A. In fact, for $R\le T^{p_{\scriptstyle *}}$ Theorem 3 gives the sharp coefficient $cp_*=0.7548698\ldots$ when the count constraint is removed. Imposing $m\le\lceil c\ln T\rceil$ can only decrease it. Section 17 quantifies the shortfall. Two states give only $p_*/\ln4$ by Theorem A, even with unlimited prices.

Thus the range needed at rate $c$ increases from exponent $p_*$ to one when only three states are available. A model with many labels can still behave like a three-state model if the relevant continuation values admit a three-point representation. The next section quantifies when this explanation is impossible.

\newpage
\sect{8 \quad CONTINUATION GEOMETRY}{How often must a fourth vertex matter?}
At date $n<T$, plot $(J_n(i),S_n(i))$ for all states. Let $w_n$ count distinct vertices on the upper boundary of their convex hull, keeping the highest point at a repeated horizontal coordinate. Equivalently, these are the points needed to preserve $\max_i(S_n(i)-rJ_n(i))$ for every real $r$. Let $N_3$ count the dates with $w_n>3$.

\begin{prop}[A finite price for additional vertices]\label{wide}
For any finite number of states and positive levels of range $R$,
\begin{equation}
 S\le (K+c\ln R)J+N_3.
\end{equation}
Consequently a family with $z/\ln T\to c$ and $\ln R/\ln T\le p_*+o(1)$ must satisfy
\[
 \liminf_{T\to\infty}\frac{N_3}{J\ln T}
 \ge c(1-p_*)=0.0740524\ldots .
\]
\end{prop}

\proof At each date retain up to three states, allowing repetitions. Suppose every state can be replaced by a mixture on the retained states with its exact shared value and split value at least the original minus $\varepsilon_n$. Apply the same replacement kernel to every incoming row, and copy the original menus at the retained states. For the final output copy the chosen start. This is the projection of Appendix A, Section 3. Composing with a common kernel cannot increase total variation. Induction preserves shared cost and loses at most $\sum_{n<T}\varepsilon_n$ in split cost.

The projected menus have exactly the maxima of the copied menus. Apply (4) at this stage, before the optional adjustment of split value in Appendix A, Section 4. All positive levels still lie within the original interval. This proves the assertion with the sum of errors in place of $N_3$.

When $w_n\le3$ choose the upper vertices and take $\varepsilon_n=0$. Otherwise mix the extreme shared coordinates to match any intermediate one. The loss is at most the span of the premium $S_n-J_n$, bounded by $\alpha/(1-\beta)^2=1$ by Appendix A, Section 6. Hence $\sum\varepsilon_n\le N_3$. Divide (10) by $J\ln T$ and pass to the lower limit.\done

\topic{Interpretation.} A single unusual date cannot account for the separation at long horizons. The bound requires repeated use of more than three upper vertices. It gives a necessary property of the original diagrams. It does not determine the smallest model realizing one particular pair of final values.

\newpage
\sect{8.1 \quad EQUALITY IN THE COUNT BOUND}{The spacing of the losses is forced}
The construction at $p_*$ uses a ladder whose consecutive levels differ by a factor approaching three. Is that choice merely convenient? The answer follows from stability in the threshold argument. The next statement concerns the distinct offered maxima, counted once each, independently of their visit probabilities.

\begin{theorem}[Spacing at the minimum range]\label{spacing}
Consider any sequence of finite models for which $z/\ln T\to c$, $m\le(c+o(1))\ln T$ and $\ln R\le(p_*+o(1))\ln T$. Order the positive maxima as $h_1<\cdots<h_m$. Then $m/\ln T\to c$, $\ln R/\ln T\to p_*$ and
\begin{equation}
 \frac{1}{m-1}\sum_{i=1}^{m-1}
 \left|\ln(h_{i+1}/h_i)-\ln3\right|\longrightarrow0 .
\end{equation}
\end{theorem}

\proof The count-independent upper bound in Section 7.1 forces the range limit. Write $d_i=\ln(h_{i+1}/h_i)$ and $f(x)=1-e^{-x}$. Appendix A, equation (8), gives
\[
 z\le\tfrac32\left(1+\sum_i f(d_i)\right)
 \le\tfrac32\left(1+(m-1)f\left(\frac{\ln R}{m-1}\right)\right).
\]
The first inequality forces $m\to\infty$ and $\liminf m/\ln T>0$. On any subsequence with $m/\ln T\to a$, the second gives $c\le\tfrac32 a f(p_*/a)$. The right side increases strictly in $a>0$ and equals $c$ at $a=c$. Thus $a=c$ and the mean of $d_i$ tends to $d=\ln3$. The inequalities also force the mean of $f(d_i)$ to tend to $f(d)=2/3$.

The nonnegative tangent deficit $g_d(x)=f(d)+f'(d)(x-d)-f(x)$ therefore has mean tending to zero. For any $\varepsilon>0$ the ratio $g_d(x)/|x-d|$ has positive infimum on $x\ge0$, $|x-d|\ge\varepsilon$. Indeed $f$ is strictly concave and the ratio tends to $f'(d)>0$ at infinity. Hence the mean absolute deviation is at most $\varepsilon+o(1)$ for every $\varepsilon>0$.\done

\topic{A finite diagnostic.} For $m>1$ the mean tangent deficit is at most
\[
 B_m=\frac23+\frac13\left(\frac{\ln R}{m-1}-\ln3\right)
      -\frac{2z/3-1}{m-1}.
\]
For $0<\varepsilon<\ln3$, put $b_\varepsilon=\min\{g_d(d-\varepsilon),g_d(d+\varepsilon)\}>0$. By convexity the fraction of gaps differing from $\ln3$ by at least $\varepsilon$ is at most $B_m/b_\varepsilon$. This estimate uses only the count, the range and the measured ratio.

The conclusion permits exceptional gaps. It forces the fraction of ratios outside any fixed neighborhood of three to vanish. At this resource limit, a repeated fourth vertex and an almost geometric set of losses are both necessary. The theorem places no regularity requirement on the calendar order of these losses.

\newpage
\sect{9 \quad FINITE CHECKS}{What the three-state examples look like}
A diagnostic can be calculated without simulating paths. Start with unit probability at the selected state and transport it forward using the maximizing rows saved in the backward recursion. At each date credit each visited level with probability times amount. Sorting the resulting totals by level recovers the jumps of $F_T$. Check both sides of each jump and both endpoints to compute the supremum distance in (6).

The following calculation uses the menus of Section 6 with a point readout at A in place of the algebraic readout. This keeps the costs rational. For $k$ cycles, repeat the block the least integer number of times needed to reach unit exposure. Set $T$ equal to the resulting horizon, including a readout per copy. The common rows allow the repeated occupancy totals to be obtained by multiplication.
\begin{center}
\begin{tabular}{@{}rrrrrr@{}}
\toprule
Cycles & Levels & $\ln T$ & $z/\ln T$ & Distance & Bound (6)\\
\midrule
1 & 6 & 4.38 & 0.74167 & 0.30769 & 1.66353\\
4 & 20 & 13.35 & 0.73583 & 0.17299 & 0.63795\\
16 & 80 & 46.32 & 0.77931 & 0.07734 & 0.20285\\
64 & 320 & 174.45 & 0.80931 & 0.02831 & 0.05982\\
256 & 1,280 & 682.95 & 0.82224 & 0.00925 & 0.01708\\
512 & 2,560 & 1,359.79 & 0.82514 & 0.00515 & 0.00906\\
\bottomrule
\end{tabular}
\end{center}
\noindent The slow approach is important. Even at 16 cycles the logarithm of the horizon exceeds 46. For a single cycle (6) gives less information than the trivial bound of one. The rate itself need not increase with each additional cycle.

\topic{Implementation checks.} We also generated 180 three-state models with 3--12 dates and one to three forecasts per menu, using seed 20261222. Every row mixes a date-wide row of weight $1/2$, a menu-wide row of weight $1/4$ and an individual row of weight $1/4$. This enforces both diameter constraints. A unit maximum at the start ensures the floor. The 6,489 closed bands with endpoints among the realized levels all passed (3) with zero allowance. As a negative control, a unit loss on every date gives distance one at $u=0$.

Probabilities, Bellman values and occupancy totals use exact fractions. Logarithms and displayed diagnostics use floating point with comparison tolerance $10^{-10}$. The examples test implementation and illustrate the scale of convergence. The general conclusions follow from the inequalities.

\newpage
\sect{10 \quad THE INVERSE PROBLEM}{Five prices per cycle are necessary}
A three-state model can attain the largest possible growth using five loss levels in each cycle of three dates. Could a different choice of forecasts reuse more levels? The answer requires information that the bound on the ratio alone discards. We will trace one sequence of nearly tight inequalities back through the proof of Theorem 1.

Write $\lambda=\ln g$ and $\mathcal A=5/\lambda=1.8930645767\ldots$. We assume at most three states and the restrictions of Section 2. For fewer states, duplicate a state and assign no incoming mass to the copy. This preserves the set of prices. We allow the menus and the number of dates to change along any sequence.

\begin{theorem}[Minimum number of levels]\label{count}
Suppose $L\to\infty$, $J>0$, $R\le e^L$ and $z/L\to c$. Then
\begin{equation}
 \liminf\frac{m}{L}\ge\mathcal A.
\end{equation}
There is no exposure floor in this assertion. At the unit floor, if $z/\ln T\to c$, the same lower bound holds with $L=\ln T$, without any restriction on $R$. Thus the infimum of $\limsup m/\ln T$ over full-rate three-state families is exactly $\mathcal A$.
\end{theorem}

\topic{Consequences of the first assertion.} For the horizon statement set menu losses to zero wherever the maximum is below $1/T$. The new shared cost is at most $J$. The new split cost is at least $S-1$, so the new ratio is at least $z-1$ at large $T$. The new exposure is positive since zero shared cost implies zero split cost. Apply (4) in the opposite direction to squeeze the normalized ratio to $c$. The remaining levels have range at most $T$. The reverse inequality for the infimum follows from the construction in Section 6.1.

In fact each fixed interval $[T^{-v},T^{-u})$ with $0\le u<v\le1$ must contain at least $(\mathcal A-o(1))(v-u)\ln T$ distinct maxima under full-rate growth. Retain just this interval as in Section 3. Theorem 2 bounds its contribution divided by $J$ from below by $(c-o(1))(v-u)\ln T$. Apply (4) and the first assertion with $L=(v-u)\ln T$.

\topic{Strategy.} A near equality need not occur at the specified start. First find a tight coordinate at a possibly different date. We trace inequalities at that coordinate and stop when the shared value has increased through almost the entire log range. The selected sequence lives in a proof. It need not be a sample path of either evaluator.

\newpage
\sect{10.1 \quad THE CERTIFICATE}{Which steps can preserve equality?}
Use the normalized atoms $(p,q)$ of (5). Write $Z=p\cdot X$ and $B_*(Z)=K_*Z-cZ\ln Z$ with $K_*=10$. At positive mass define the normalized deficit
\begin{equation}
 D=K_*-c\ln Z-\frac{p\cdot U+q\cdot X}{Z}.
\end{equation}
It is nonnegative whenever (5) holds. At zero mass we use the unnormalized inequality. Raising $K$ here gives extra room to remove positive slack. The homogeneous transition comparisons are independent of this choice.

For $X_1\ge X_2$ the residual row in Section 4 maps to $(a'X_1+b'X_2,a'U_1+b'U_2+\Delta)$. Its affine cells have the following vertices. The entries give four times the row $P$ and four times the coefficients $Q$ of the advantage $\Delta$.
\[
\begin{array}{c|cccccc}
 &O&h&l&H&M&L\\\hline
4P &(0,0)&(1,0)&(0,1)&(2,0)&(1,1)&(0,2)\\
4Q &(0,0)&(1,0)&(0,1)&(1,0)&(1,0)&(0,1)
\end{array}
\]
Here $L$ as a row label is local to the table. Independently decompose the two residual rows over the vertices of their respective cells. Each vertex pair defines two matrices $P,Q$. For output atom $(p,q)$ let $s$ be the sum of the entries of $P^\top p$. If $s>0$, its input test is given by
\[
 \widetilde p=P^\top p/s,\qquad
 \widetilde q=(P^\top q+Q^\top p)/s+c\ln(s)\widetilde p .
\]
Inserting these expressions in (13) identifies the output deficit with the deficit of this input test at mass $Z_{\rm out}/s$.

\topic{Finite inputs.} The certificate of [2, Section 6] has 26 atoms numbered from 0. Odd indices swap the preceding atom. Atoms 0 and 1 test single coordinates. All others have two positive weights and satisfy
\[
 -c\ln p_i-q_i/p_i>0\qquad(i=1,2).
\]
For a vertex test of positive mass, the comparison is an identity, a strict boundary inequality or a strict mixture inequality. On the next page we give all identities and record precisely the strictness needed from the other comparisons. The archive reconstructs the table from the three-cycle formulas and checks the signs by integer interval bounds.

\topic{Why use a deficit?} Each comparison previously served to prevent the ratio from growing too fast. Reading it in reverse gives a second use. Whenever a comparison is strict it consumes part of a fixed initial deficit. A long trace starting close to the bound can afford few such steps.

\newpage
\sect{10.2 \quad EXACT PULLBACKS}{One cycle and finite branches}
List each exact comparison as an arrow from the output atom to the input atom, with letters giving the two output rows. The odd partner reverses the letters and has the same target, since input coordinates are always ordered.
\begin{center}
\begin{tabular}{@{}cl@{\qquad}cl@{}}
\toprule
Output & Row pair and input & Output & Row pair and input\\
\midrule
2 & $Ml\to6,\ ML\to8$ & 8 & $ML\to16$\\
4 & $HM\to2,\ ML\to10,\ Ml\to12$ & 10 & $ML\to18$\\
6 & $Ml\to4,\ ML\to14$ & 14 & $ML\to20$\\
16 & $ML\to22$ & 20 & $ML\to24$\\
\bottomrule
\end{tabular}
\end{center}
There are no further identity arrows. The only directed cycle is
\[
 2\xrightarrow{Ml}6\xrightarrow{Ml}4\xrightarrow{HM}2 .
\]
In the direction of the Bellman recursion this is precisely the cycle in Section 6. An identity walk can make only a bounded number of steps outside this cycle.

\topic{Strict comparisons.} Write $D_v$ for a vertex deficit. For a boundary comparison the normalized input test is a coordinate test with a strictly negative correction to its cost, giving $D_v\ge D_i+\mu$ for a uniform $\mu>0$. For a mixture let $d_i,b_i>0$ be the two pairs of weights, each pair summing to one. The comparisons in [2] give
\[
 \widetilde p=\sum_i d_i p_i,\qquad
 \widetilde q+\mu(1,1)^\top\le
 \sum_i d_i\left(q_i-c\ln(d_i/b_i)p_i\right).
\]
Here $i$ indexes atoms. With $z_i=p_i\cdot X$, $\bar z=\widetilde p\cdot X>0$ and $\pi_i=d_i z_i/\bar z$, substitution gives
\[
 D_v\ge\sum_{\pi_i>0}\pi_i D_i+
 c\sum_{\pi_i>0}\pi_i\ln(\pi_i/b_i)+\mu .
\]
Indeed $X_1+X_2\ge\bar z$. The middle term is nonnegative by the logarithm inequality. A zero mass contributes a nonpositive cost and can be dropped. The finite checks give 24 identities, 432 strict boundary tests, 444 strict mixtures and 10 zero pullbacks, excluding the trivial pair $OO$. One may take $\mu=0.0006$ for the strict comparisons. The shift bound in Section 10.1 exceeds $0.0319$ for every noncoordinate entry.

\newpage
\sect{11 \quad TRACING A DEFICIT}{Start at a tight coordinate}
\proof We prove the first assertion of Theorem 6. Normalize the largest positive menu maximum to one by multiplying all losses by the same factor. Every positive maximum is now at least $e^{-L}$. Take $r$ to be the largest $S_n(i)/J_n(i)$ among positive shared values at all states and all dates through the horizon. Equation (4) gives
\[
 z\le r\le K+cL,\qquad r=cL+o(L).
\]
At every date the centered values $X_i=J_n(i)-\min J_n$, $U_i=S_n(i)-r\min J_n$ satisfy $U_i\le rX_i$. The same induction as in Sections 4--4.1 gives (5) at every date, including at the provisional baseline $d$ before recentering. Indeed the coordinate bound needed to recenter now follows from the definition of $r$. The span bound $X_i\le2$ still holds.

Choose the earliest date attaining $r$ at positive shared value. Its immediate maximum is positive. Otherwise the split row would give $S_n(i)=PS_{n-1}\le rPJ_{n-1}\le rJ_n(i)$ with equality throughout, forcing an earlier positive maximizer. At the provisional baseline before recentering, the coordinate test therefore has mass $Z_0=J_n(i)-d\ge e^{-L}$ and split entry $rZ_0$. Thus
\[
 0\le D_0=K_*-c\ln Z_0-r=o(L),\qquad \ln Z_0=-L+o(L).
\]

\topic{The path.} Fix $0<\delta<1$. Start at this provisional test and trace back one date at a time until the current mass reaches $e^{-\delta L}$. Each subsequent test is on the two ordered largest centered shared values at the preceding date. Write $Z,D$ for a test and $Z',D'$ for its predecessor in recursion time, the next point along the path. We show that one can choose the path so that
\begin{equation}
 D'\le D,\qquad |\ln(Z'/Z)|\le C(1+D-D')
\end{equation}
for a fixed $C$ and sufficiently large $L$. Moreover, on any steps where $D-D'\to0$, the comparison must be an identity, and the actual rows satisfy the stability conclusions of Section 11.4.

The argument has three parts. Undo the most recent change of baseline, remove the excess over the residual shared value, and then choose one vertex comparison. The initial test starts after the first of these operations.

\newpage
\sect{11.1 \quad CHANGES OF BASELINE}{Undoing a shift without losing control}
We use the following elementary averaging rule. Suppose nonnegative masses $z_j$ have weights $\alpha_j$ summing to one, their mean is $Z>0$, and costs combine affinely or the actual cost is smaller. Assume zero masses have nonpositive costs. Put $\omega_j=\alpha_jz_j/Z$ and $\phi(t)=t-1-\ln t$. Then
\begin{equation}
 D\ge\sum_{\omega_j>0}\omega_j D_j+
 c\sum_j\alpha_j G(z_j/Z),\quad G(t)=t\ln t-t+1,\quad G(0)=1 .
\end{equation}
This follows by expanding (13). For positive branches $\omega_j\phi(Z/z_j)=\alpha_j G(z_j/Z)$. Thus one can select a positive branch with $D_j+c\phi(Z/z_j)\le D$. The estimate $|\ln t|\le1+\phi(t)$ controls the change in log mass. Vanishing loss of deficit forces $t\to1$.

\topic{Application to the change of origin.} Let $(x,y)$ be the two provisional shared coordinates with $x\ge y$ and let $(u,v)$ be the corresponding split entries. The actual shift subtracts $\xi$ from both shared entries and $r\xi$ from both split entries, where $0\le\xi\le y$. This tuple is on the chord between shifts zero and $y$. The endpoint tests hold by Section 4. Apply (15) to the two endpoints. If $y=0$ use the original test directly.

At the full shift, positive mass requires $x>y$ and weight $p_1>0$ on the larger coordinate. The other split entry is nonpositive and $u\le rx$. Hence
\[
 \frac{u-ry}{x-y}\le\frac ux,\quad
 D_{\rm end}\ge D_{\rm axis}(x,u)
   +c\ln\frac{x}{x-y}-c\ln p_1-q_1/p_1 .
\]
Move to the provisional coordinate test at $x$. This pays for the log change up to the fixed term $|\ln p_1|$. For a noncoordinate atom this move costs a fixed positive deficit by Section 10.1. A coordinate test remains a coordinate test. If the larger coordinate was listed second, exchange the indices in this argument.

Consequently a step with vanishing deficit loss that ultimately uses a noncoordinate identity must have taken the unshifted branch. In that case the provisional and current masses have ratio tending to one. Their difference is exactly $\xi$, so the common shift is negligible relative to the current mass.

\newpage
\sect{11.2 \quad POSITIVE LOSS SLACK}{Return to the homogeneous comparison}
Write $x$ for the chosen provisional mass and $D_x$ for its deficit. We have $D_x\le D\le D_0=o(L)$. By Section 11.1, before the stopping condition is reached,
\[
 \ln x\le\ln Z+O(1+D_0)\le-\delta L+o(L).
\]
We use the two residual rows constructed in Section 4.1. Index outputs by $i=1,2$. Write $t_i$ for the shared value carried by the residual row, $\Delta_i$ for its advantage, $j_i$ for its provisional shared output and $H_i$ for the actual largest immediate loss. Put
\[
 e_i=j_i-t_i,\quad h_i=\Delta_i+e_i-H_i,\qquad
 t=p\cdot(t_1,t_2),\quad h=p\cdot(h_1,h_2).
\]
All $e_i,h_i$ are nonnegative by Section 4.1. In particular each provisional split output is at most its homogeneous output plus $e_i-h_i$. The signed part of the atom adds $q_i e_i$. Thus the increase in cost over the homogeneous test is at most $\kappa(x-t)-h$, where $\kappa=\max_{p_i>0}(1+q_i/p_i)<3$ and $q_i=0$ when $p_i=0$.

Let $D_t$ denote the homogeneous deficit when $t>0$. Concavity of $B_*$ and its derivative at $x$ give
\begin{equation}
 xD_x\ge tD_t+(x-t)k_x+h,\qquad
 k_x=K_*-c(1+\ln x)-\kappa .
\end{equation}
For $t=0$ the first term is replaced by zero since the homogeneous cost is nonpositive. Homogeneous deficits are nonnegative by the vertex comparisons and (15). Since $k_x\ge c\delta L-o(L)>D_x$ for large $L$, zero mass is impossible. Rearranging gives
\[
 0\le (x-t)(k_x-D_x)+h\le t(D_x-D_t).
\]
In particular $D_t\le D_x$, and $(x-t)/t=o(1)$ uniformly over the path. If $D_x-D_t\to0$, then $h/t\to0$ as well.

For a noncoordinate atom the two weights are bounded away from zero, since the family is finite. On such a step with vanishing deficit loss, each actual price satisfies $H_i=\Delta_i+o(t)$ and each shared output satisfies $j_i=t_i+o(t)$. This step is essential because the trace must count the model's actual menu maxima.

\newpage
\sect{11.3 \quad SELECTING A VERTEX}{Why controlling only total mass is insufficient}
Decompose the residual rows independently as in Section 10.1. View the resulting vertex pair $v$ as random with probabilities $\alpha_v$. Let $t_{vi}$ be the individual shared outputs and $t_v=\sum_i p_i t_{vi}$. Then $E[t_{vi}]=t_i$ and $E[t_v]=t$. Write $\omega_v=\alpha_v t_v/t$, $r_v=t_v/t$ and $I=E[G(r_v)]$ under $\alpha$. Affinity of the advantage within each cell gives (15) with left side $D_t$.

The total $t_v$ alone can hide errors in the two rows that cancel each other. To prevent cancellation put
\[
 R_{vi}=1+p_i(t_{vi}-t_i)/t .
\]
By independence this is the conditional mean of $r_v$ given row $i$. Jensen's inequality gives $E[G(R_{vi})]\le I$. Hence there exists a positive vertex with
\begin{equation}
 D_v+\frac{cI}{4}
 +\frac{c}{4r_v}\left[G(r_v)+G(R_{v1})+G(R_{v2})\right]\le D_t.
\end{equation}
Indeed average the left side with weights $\omega_v$ and use (15), omitting only nonnegative penalties at zero mass. The term $G(r_v)/r_v=\phi(1/r_v)$ bounds the log jump up to a constant. Vanishing deficit loss forces $I\to0$, $r_v\to1$ and $R_{vi}\to1$.

\topic{Pass to an input atom.} For an identity or boundary comparison the new mass is $t_v/s$. The scale $s$ lies in a fixed finite set of positive numbers. A boundary step consumes at least $\mu$ in deficit. For a strict mixture, Section 10.2 also pays for choosing a component. Indeed
\[
 \sum_{\pi_i>0}\pi_i |\ln(z_i/\bar z)|
 =\sum_{\pi_i>0}\pi_i|\ln(\pi_i/d_i)|\le C_0
\]
for some uniform $C_0\ge1$, by finiteness and boundedness of $-x\ln x$ on $[0,1]$. Choose a positive component with
\[
 D_i+\frac{\mu}{2C_0}|\ln(z_i/\bar z)|\le D_v-\mu/2 .
\]
Its mass is the next $Z'$. Here $\bar z=t_v/s$. This proves both parts of (14) by composition. No step can terminate at date zero with positive mass. Thus the stopping threshold must be reached before the recursion runs out.

\newpage
\sect{11.4 \quad STABILITY}{Recovering actual rows from a near equality}
The total deficit decreases by at most $D_0=o(L)$. Choose a tolerance $\tau_L\downarrow0$ with $D_0/\tau_L=o(L)$, for example $\sqrt{(1+D_0)/L}$. Call a step good if its decrease is at most $\tau_L$. There are $o(L)$ other steps. By (14) their combined absolute log displacement is $o(L)$.

Every good step uses an identity for large $L$. Otherwise the boundary or mixture would cost at least $\mu/2$. Since coordinate atoms have no identity arrows, the full-shift branch of Section 11.1 is also excluded. The successive comparisons therefore satisfy
\[
 x/Z\to1,\qquad t/x\to1,\qquad t_v/t\to1,\qquad Z'=t_v/s .
\]
All errors tend to zero uniformly on good steps. In particular $\ln(Z'/Z)=-\ln s+o(1)$, with $s\le1/2$. Consequently all good steps increase log mass by at least a fixed positive amount. The path has $O(L)$ steps because the final mass is at most two and the total downward motion is $o(L)$.

On the cycle the selected vertex is $HM$ or $Ml$. Let $X\ge Y$ be the preceding centered shared coordinates. The vertex mass is comparable to $X$ because one output carries at least $X/4$ and both atom weights are positive. As $R_{vi}\to1$, $t_{vi}=t_i+o(X)$. Sections 11.1 and 11.2 then show that the actual centered output pair differs from $P_v(X,Y)^\top$ by $o(X)$ in each coordinate. This conclusion uses the labels of the ordered output pair selected at the next date along the trace.

\topic{Recovering the prices.} Suppose $Y/X$ stays in a compact subset of $(0,1)$ avoiding $1/2$. The six possible vertex outputs in units of $X/4$ are $0,1,Y/X,2,1+Y/X,2Y/X$. They are then uniformly separated. For either row the mean of $G(R_{vi})$ over its vertex distribution is at most $I\to0$. The selected vertex has $R_{vi}\to1$, whereas any different letter has $R_{vi}$ bounded away from one. Thus each row puts probability $1-o(1)$ on its selected letter. Its advantage differs from the selected vertex advantage by $o(X)$. By Section 11.2 the actual loss maximum does too.

For example, take equal weights and two rows each choosing between outputs zero and two with equal probability. The pair $(0,2)$ gives exactly the mean total of one but misses each individual mean by one. Its scalar penalty vanishes. The two conditional penalties use $G(1/2)$ and $G(3/2)$, both positive.

The use of a product decomposition is algebraic. No independence of forecasts or transition draws is assumed in the model.

\newpage
\sect{11.5 \quad THE THREE PHASES}{Recovering five different prices}
Split the path at the $o(L)$ exceptional steps. By the graph in Section 10.2, deleting a bounded number of steps at the ends of each remaining run leaves complete cycles from atom 2 back to atom 2. The deleted steps contribute $o(L)$ absolute log motion. In recursion order each such cycle uses $HM,Ml,Ml$.

If $y=Y/X$ at the input to a cycle, the next ratio in recursion order is
\[
 f(y)+o(1),\qquad f(y)=\frac{1+y}{4+2y}.
\]
This follows from Section 11.4 by composing the three linear maps. Each larger output is at least a fixed fraction of the larger input up to the vanishing error. The map contracts $[0,1]$ by a factor at most $1/8$, and its fixed point is $y_*=(\rho-3)/4$. The ratios at the two intermediate dates tend to $(1+y_*)/2$ and $(1+y_*)/(3+y_*)$ after the same contraction. More precisely one may discard $b_L\to\infty$ cycles at the beginning of each run in recursion order, choosing $b_L$ sufficiently slowly that their total count is $o(L)$. If there are $k_L$ runs take $b_L=\lfloor\sqrt{L/(1+k_L)}\rfloor$. The accumulated contraction error is bounded by $8/7$ times the largest one-cycle error.

All three limiting ratios lie strictly between zero and one and differ from $1/2$. The price conclusion of Section 11.4 now applies. In units of the first input $X$ in recursion order, five actual menu maxima therefore converge uniformly to
\[
 1/4,\qquad 1/8,\qquad (1+y_*)/16,\qquad
 (3+y_*)/64,\qquad (1+y_*)/64.
\]
The first date has two prices both approaching $1/4$. We use just one.

\topic{Disjoint windows.} In the direction of the trace let $Z_-,Z_+$ be the smaller and larger endpoint masses of a retained cycle. Put $a=(1+\rho)/8$ and $b=a+(1-a)y_*$. Since the endpoint atom is 2, we have
\[
 Z_+/X\to b,\qquad Z_-/X\to b/g .
\]
All five limiting prices are distinct. They lie strictly inside $(0.35b/g,0.35b)$ since $0.35b/g<0.019$, $(1+y_*)/64>0.0198$ and $0.35b>0.255$. Hence each retained cycle supplies five distinct positive maxima in $(0.35Z_-,0.35Z_+)$. Successive such windows within a run have disjoint interiors.

\newpage
\sect{11.6 \quad COUNTING ACROSS RUNS}{Avoiding double counting after a reversal}
A path that returns to smaller masses could revisit a price already counted. We now exclude this source of duplication. Work in log mass. The displacement from the initial point to the stopping point is at least $(1-\delta)L-o(L)$. Mark each retained cycle as one increasing interval of length $\lambda+o(1)$ by the two endpoint limits of Section 11.5. Treat all other steps as individual moves. Their total absolute length is $o(L)$.

Maintain the running maximum of the log mass, initialized at the first point. Accept an interval only if its lower endpoint is at least the previous running maximum. Its full length then increases the record and its open price window is disjoint from every earlier accepted window. Among skipped intervals within one increasing run, at most one can increase the record. Indeed the first one to cross the old record leaves all following intervals eligible. Its contribution is at most $\lambda+o(1)$. The number of runs is $o(L)$, so all skipped intervals together contribute only $o(L)$ to the record increase.

If $n$ cycles are accepted, their total length is $n\lambda+o(L)$ since the number of steps is $O(L)$. The record increases by at least the net displacement. Therefore
\[
 m\ge5n,\qquad n\lambda\ge(1-\delta)L-o(L).
\]
First let $L$ tend to infinity for fixed $\delta$, then let $\delta$ decrease to zero. This proves (12) and completes Theorem 6.\done

\topic{What equality means.} The argument locates actual offered levels at the required density. A considerable freedom remains. Exceptional dates can occur at arbitrary calendar times. The trace selects inequalities and need not describe the optimizer's visited states. No conclusion of pathwise periodicity follows. One may insert dates with a common zero-loss row, or add inactive offers, without changing the count in the way a rigidity statement about every date would require.

\topic{Where the state restriction enters.} The two residual coordinates and the single cycle of exact comparisons are both essential. With an additional active coordinate, the six-vertex description and its equality graph no longer suffice. The price count of Theorem 6 cannot therefore be applied to the growing-state constructions of Section 7.

\newpage
\sect{11.7 \quad RIGIDITY AT MINIMUM COUNT}{The five logarithmic gaps}
Theorem 6 counts prices. Its proof also describes their spacing. The following consequence concerns the sorted prices, independently of the calendar dates on which they are used.

\textbf{Theorem B (spacing at minimum count).} Suppose $L\to\infty$, $R\le e^L$, $J>0$, $S/(JL)\to c$ and $m/L\to5/\lambda$ for models with at most three states. List distinct prices in descending order $h_1>\cdots>h_m$. Put $y_*=(\sqrt{17}-3)/4$ and
\[
 (a_1,\ldots,a_6)=
 \left(\frac14,\frac18,\frac{1+y_*}{16},
 \frac{3+y_*}{64},\frac{1+y_*}{64},\frac1{4g}\right),
 \quad d_i=\ln(a_i/a_{i+1}).
\]
The empirical law of $\ln(h_i/h_{i+1})$ converges to $\frac15\sum_{j=1}^5\delta_{d_j}$, also in first moment. The gaps occur in this cyclic order except for a vanishing fraction of positions, up to vanishing errors and possible changes of phase after exceptions.
\begin{center}\small
\begin{tabular}{@{}lrrrrr@{}}\toprule
Position & 1 & 2 & 3 & 4 & 5\\\midrule
Log gap & .693147 & .445681 & .445681 & .940614 & .116098\\\bottomrule
\end{tabular}
\end{center}
The duplicate follows from $(1+y_*)^2=(3+y_*)/2$.

\topic{Proof.}
Apply Sections 11.5--11.6, first with fixed stopping parameter and then along a sufficiently slow diagonal tending to zero. The argument supplies $(1+o(1))L/\lambda$ accepted cycles in disjoint price windows, each with five selected maxima uniformly approximating the first five $a_i$ times one scale. Within each increasing run the accepted cycles are a suffix, since the running record, once reached, remains the current endpoint. There are $o(L)$ runs. In descending price order consecutive cycles of a run have scale ratio tending to $g$ by contraction to $y_*$. Their windows abut and no other accepted window intervenes. This yields the fifth gap as well as the four internal ones.

Only $o(L)$ other prices are present. Inserting them can interrupt only $o(L)$ of the selected adjacencies. The intact gaps already sum to $L-o(L)$ since $\sum d_i=\lambda$. The total sum is $\ln R\le L$, so exceptional gaps carry $o(L)$ total length. This proves both conclusions.\done

\begin{center}
\begin{tikzpicture}[x=2.6cm,y=.65cm]
\draw[gr] (0,0)--(5.28244,0);
\foreach \x in {0,.693147,1.138828,1.584509,2.525122}{
 \draw[sea,line width=1.1pt] (\x,-.22)--(\x,.42);
 \draw[gold,line width=1.1pt] (\x+2.64122,-.22)--(\x+2.64122,.42);
}
\draw[ink,line width=1pt] (5.28244,-.22)--(5.28244,.42);
\foreach \x/\t in {0/0,2.64122/\lambda,5.28244/2\lambda}{\node[below] at (\x,-.25){\small $\t$};}
\node[sea] at (1.24,.92){\small First cycle};
\node[gold] at (3.88,.92){\small Second cycle};
\end{tikzpicture}
\end{center}
\noindent{\small\textbf{Figure 3.} Limiting locations on the scale $\ln(h_{\rm first}/h)$ within a long run. The nearest pair of marks straddles the boundary between cycles. Its gap remains positive.}

\newpage
\sect{12 \quad TWO RESOURCES}{Exactly when does the range law remain sharp?}
For $p>0$ let $s=\min(p,1)$. In addition to $R\le T^p$, impose $m\le\max(1,\lfloor A\ln T\rfloor)$ with fixed $A>0$. Denote the resulting three-state supremum by $D_3(T,A,p)$.
\begin{cor}[Sharp count threshold]
With the preceding restrictions, $D_3(T,A,p)/\ln T$ converges to $cs$ if $A\ge5s/\ln g$. For $A<5s/\ln g$ its upper limit is strictly smaller than $cs$.
\end{cor}

\proof If the upper limit equaled $cs$, choose a subsequence approaching it and models within $1/T$ of the corresponding suprema. For $p<1$ use Theorem 6 with $L=p\ln T$. Otherwise apply its horizon version. In either case $\liminf m/\ln T\ge5s/\ln g$ along that subsequence.

For sufficiency cap the choice of $k$ in Section 6.1 also by $\lfloor(\lfloor A\ln T\rfloor-1)/5\rfloor$. This leaves $k/\ln T\to s/\ln g$ even at equality. The horizon and range requirements continue to hold, and the cycle uses at most $5k+1$ levels. Theorem 3 supplies the matching upper bound.\done

\topic{The original simultaneous target.} At $p=p_*$ the necessary count density to achieve the range rate $cp_*$ is $5p_*/\ln g=1.7239\ldots$. This exceeds the proposed count density $c$. The upper coefficient from Section 7.1 therefore decreases strictly when the count cap is imposed. The same proof works with a ceiling. Section 12.1 gives a first bound at the two caps. Section 16.4 sharpens it.
\[
 0.6726981\ldots\le\liminf\frac{D_3}{\ln T}
 \le\limsup\frac{D_3}{\ln T}<cp_*=0.7548698\ldots .
\]
Here $D_3$ uses both caps, namely $m\le\lceil c\ln T\rceil$ and $R\le T^{p_*}$. The strict upper inequality follows by excluding every sequence converging to the endpoint. The proof supplies no explicit positive size for the gap.

\topic{Why the count changes the problem.} A single live state with live continuation probability $1/4$ and a paid alternative that goes to the absorbing state can buy a unit of ratio growth for each new loss level. The three-state cycle generates more growth per unit of log range, but needs more prices to do so. The counts at the two endpoints suggest dividing a block between the two mechanisms. The order matters for a simple proof because the first mechanism can pass its entire accumulated ratio to the second.

\newpage
\sect{12.1 \quad A MATCHING PROBLEM BELOW THE THRESHOLD}{Two kinds of growth in one block}
Set $d=1/\ln4$ and fix $0<p<1$. For $pd\le A\le p\mathcal A$ let
\[
 \theta=\frac{A/p-d}{\mathcal A-d}.
\]
At these parameters the lower limit of $D_3(T,A,p)/\ln T$ is at least
\begin{equation}
 p\big[(1-\theta)d+\theta c\big].
\end{equation}
For $p=p_*$ and $A=c$, this gives $\theta=0.1612093\ldots$ and the lower endpoint on the preceding page.

\proof Start in backward order with the seed of Section 6. With centered shared vector $(x,0)$ and centered split vector $(u,0)$, offer at A a zero-loss row with live mass $1/4$ going to A and a loss of $x/4$ with all mass going to C. At B and C use only a zero loss and all mass at C. The shared forecasts tie and the next pair of vectors is $(x/4,0)$ and $((u+x)/4,0)$. All diameter conditions hold. After $b$ such dates the two vectors are $4^{-b}(1,0)$ and $4^{-b}(1+b,0)$.

Now apply $k$ cycles of Section 6. Their shared input is scaled by $4^{-b}$ and the split input carries $b$ additional copies of this shared input. Under $X'=PX$, $U'=PU+QX$ the same relationship persists with the updated shared vector. The spectral readout thus gives exposure $4^{-b}j_k$ and ratio at least $1+b+k\Gamma$. The seed and the two portions together use at most $1+b+5k$ levels of range at most $4^{b+1}/j_k$.

Take $b,k$ to be the nonnegative parts of
\[
 \lfloor (1-\theta)p\ln T/\ln4\rfloor-C,\qquad
 \lfloor\theta p\ln T/\ln g\rfloor-C
\]
for a sufficiently large fixed positive integer $C$. The log range is at most $p\ln T$ because $4/j_k=2(\rho-1)g^k$. Also $1+b+5k\le\lfloor A\ln T\rfloor$ for large $T$ by the definition of $\theta$, including at the endpoints. Repeat the block $\lceil4^b/j_k\rceil$ times. The horizon used is $O(T^p\ln T)=o(T)$. Pad by zero-loss common rows and divide the resulting ratio by $\ln T$ to obtain (18).\done

The construction gives two usable rates of exchange between range and count. To see which other rates are possible, we now allow arbitrary finite sequences of menus.

\newpage
\sect{13 \quad THE TWO CONSTRAINTS}{A variational formula for the entire rate}
A short sequence of menus can spend very little range and many prices, or save prices at the cost of range. We will allow a mixture of sequences. The difficulty is that a price used twice in the original model should be charged only once, even if we cut the model between its two uses.

\topic{A word.} Start with two columns $X=u\in[0,1]^2$ and $W=0$. For each of $d\ge1$ dates choose nonnegative two-by-two matrices $P,B$ and a price column $h$ satisfying, coordinatewise,
\[
 B\le P,\qquad P\one\le\tfrac12\one,\qquad
 B\one\le\tfrac14\one,\qquad 0\le h\le BX .
\]
Update $X'=PX$, $W'=h+PW$. Choose an output $i$ with $x=X_i>0$ after the last update. Record the word $w$ by its log cost, count and gain
\[
 \ell_w=\ln(2/x),\qquad m_w=\#\{\text{distinct positive entries of all }h\},
 \qquad G_w=W_i/x .
\]
Induction gives $W\le dX$ at date $d$, and $x\le 2^{-d}$. The factor two in $\ell_w$ pays for loading the next word from a single coordinate.

\topic{The optimization.} Write $s=\min(p,1)$ as before. For a positive integer $k$ define
\begin{equation}
 V_k(s,A)=\sup\left\{\sum_w a_wG_w:
 \ a_w\ge0,\quad \sum_w a_w\ell_w\le s,\quad
 \sum_w a_w m_w\le A\right\}
\end{equation}
over finite lists with $d\le k$. Put $V(s,A)=\sup_k V_k(s,A)\le s/\ln2$.
\begin{theorem}[Two budgets]\label{two}
For every fixed $p,A>0$, with the count convention of Section 12 or its ceiling variant,
\begin{equation}
 \lim_{T\to\infty}\frac{D_3(T,A,p)}{\ln T}=V(s,A).
\end{equation}
For every integer $j\ge2$,
\[
 0\le V(s,A)-V_{j^4}(s,A)\le 162s/j .
\]
At most two words are needed in each finite optimization.
\end{theorem}
The bound is conservative. It gives a way of approaching the answer and says little about the accuracy of a short numerical search.

\newpage
\sect{13.1 \quad ATTAINMENT IN THE LARGE-HORIZON LIMIT}{Passing the accumulated ratio to the next word}
\proof We first realize any finite feasible list. Put $L=\ln T$ and fix $0<\delta<1$. Use $\lfloor(1-\delta)a_w L\rfloor$ copies of each word, in any order. Begin the backward recursion with a one-date seed having losses $(1,0,0)$ and all rows pointing to C. State C will keep its zero loss and absorbing row throughout the construction of one block.

Suppose the selected output has shared value $z_0>0$ and ratio $r_0$. At the next date the two active rows send probability $u_i/2$ to this output and the rest to C, at zero loss. The shared and split inputs are now $z_0u/2$ and $r_0 z_0u/2$. Implement each letter with two forecasts per active state, showing only their live coefficients,
\[
 (0,P_i),\qquad (z_0h_i/2,P_i-B_i).
\]
Complete every row at C. Within a menu the distance is at most $1/4$. Any two rows share at least $1/2$ at C. The first row maximizes both the shared evaluation and the split continuation by $h\le BX$ and nonnegativity. Thus the output is $z_0x/2$ with ratio $r_0+G_w$. No common choice of eigenvector is needed across words.

\topic{Enforcing the actual range.} The final shared value $y$ is the product of $x/2$ over all copies, so $y\ge T^{-(1-\delta)s}$. Set every positive payment below $y$ to zero. The shared recursion is unchanged. At each date the resulting split error on the live states is at most $y$ plus half the previous error. The final ratio falls by at most two. The seed is retained, hence $R\le1/y\le T^p$. There are at most $1+(1-\delta)AL$ positive levels, within the cap eventually.

End the block with a zero-loss common row reading the selected output. Both values are now constant across states. Translation by constants commutes with each Bellman update, so repeating this block $\lceil 1/y\rceil$ times adds the two block values separately. The floor holds, the price set is unchanged and the number of dates is $O(T^{(1-\delta)s}\ln T)=o(T)$. Pad with zero-loss common rows. This works at every sufficiently large horizon. Divide by $L$, then let $\delta$ tend to zero and take the supremum. This proves the lower bound in (20).

\newpage
\sect{14 \quad REDUCTION OF AN ARBITRARY MODEL}{A path weighted by shared cost}
For the converse we need a representation that permits new shared cost at any date. It must also allow changes in the identity of the cheapest state. We trace the model from an output toward its inputs. In the rest of this proof a superscript $+$ indicates the next layer \emph{along this trace}.

If $p>1$, set losses to zero at menus with maximum below $1/T$ as in Section 7. The decrease in split cost is at most one and shared cost cannot increase. If the new shared cost is zero, the old ratio was at most one. Otherwise the new ratio is at least the old ratio minus one. Normalize the largest remaining maximum to one. Every positive maximum is then at least $e^{-sL}$. For $p\le1$ just normalize. Let $r$ be the largest positive-exposure ratio across all dates and states of this model.

\topic{The transfer.} At each output use the provisional baseline $d_0$ of Section 4.1, and put $y=J-d_0$, $v=S-rd_0$. Thus $H\le y\le2$ and $v\le ry$. Start with the earliest maximizer as in Section 11. Its price is positive, its capital $x_0$ is at least $e^{-sL}$ and $v_0=rx_0$. Thereafter keep the two states of largest shared value on each layer, padding by zero columns if necessary. For suitable $P,B$ satisfying the matrix constraints of Section 13 we have
\begin{equation}
 y=Py^++e,\qquad e\ge0,\qquad
 H\le By^++e,\qquad v\le H+Pv^+ .
\end{equation}

Indeed take the residual row of Section 4.1 and its subrow of mass at most $1/4$ giving $\Delta$, filling the larger coordinate first. The input used there is centered at its actual minimum. If that minimum exceeds its provisional baseline by $b$, each positive provisional coordinate satisfies
\[
 v^+-rb\le (1-b/y^+)v^+ .
\]
Multiply that column of both rows by $1-b/y^+$. This preserves the shared contribution and the advantage exactly, and gives an upper bound on split continuation. A zero coordinate contributes at most zero to split cost and can be dropped. This proves (21), including changes of minimum and ties. The last input is zero.

\newpage
\sect{14.1 \quad LENGTH AND MOVEMENT}{How long can the trace survive?}
At a live node of capital $y>0$ use the probabilities
\[
 \pi_{i l}=P_{i l}y_l^+/y_i .
\]
Pay $H_i/y_i$ before the move and kill the path with the missing probability $e_i/y_i$. Zero capitals receive no probability. Unrolling (21) bounds $r$ above by the expected sum of these payments, each in $[0,1]$. After the last input the path is dead.

Write $y_t$ for the capital observed at layer $t$ on a live path, starting at $t=0$. Expectations involving a missing endpoint use zero for that term. From the row sum bound, conditional on any live node,
\begin{equation}
 \mathrm{E}_t\left[\frac{y_t}{y_{t+a}}\,;\ \text{alive at }t+a\right]\le2^{-a}.
\end{equation}
For one step the capitals cancel, and the general case follows by conditioning. In particular survival to $a$ has probability at most $2^{1-a}/x_0$. Stop at
\[
 N=\left\lceil(sL+\ln2)/\ln2\right\rceil .
\]
The expected omitted reward is at most two by the geometric series. Use empty layers if the original trace is shorter.

\topic{Two estimates for cuts.} Put $D=sL+\ln2+N$. The expected sum of absolute log changes over live edges up to $N$ is at most $D$. Indeed the signed changes telescope to at most $\ln(2/x_0)$ up to the last live node. Each negative part has expectation at most $1/2$ by (22) and $(\ln z)_+\le z$. Adding twice these negative parts proves the assertion.

Let $M_t=\max_{0\le a\le t}y_a$ on a live history. At every deterministic boundary $t$,
\begin{equation}
 \mathrm{E}[\ln(M_t/y_t)\,;\ \text{alive at }t]\le1 .
\end{equation}
The log is bounded by $\sum_{a<t} y_a/y_t$ and the corresponding expectations sum to at most $\sum_{b\ge1}2^{-b}$. Likewise the expected positive log drop across any fixed interval, counted when both ends are live, is at most one. These estimates require no lower bound on the intermediate capitals.

\newpage
\sect{14.2 \quad CHOOSING THE CUTS}{A two-state reason for using two lengths}
At the end of a piece we will reload its capital vector from a single number. If one endpoint has much smaller capital than another, using the larger one to reload both could consume far more range than the path actually used. Two live states give a way to avoid this problem.

Fix an integer $j\ge2$ and set
\[
 k=j^4,\qquad h_0=j,\qquad F=j^3,\qquad \epsilon=1/j .
\]
Call a layer close if its positive capitals have log spread at most $F$, including layers with fewer than two positive capitals. Divide the $N$ steps into consecutive groups of $k$ steps with a possibly shorter final group. In each group take a single long piece from its start to the last close layer strictly after that start, if there is one. Cut the remaining steps into short pieces of length $h_0$, with the last possibly shorter. All cuts are deterministic. For the number $n_\ell$ of long pieces and the total number $C_0$ of pieces,
\[
 n_\ell\le\lceil N/k\rceil,\qquad
 C_0\le N/h_0+2\lceil N/k\rceil .
\]

\topic{Success.} Given a live entrance, a long piece succeeds if the path reaches the end alive. A short piece additionally requires each absolute log change to be at most $F/2$. At each next layer in a short piece the two positive capitals, when present, are more than $F$ apart in log units. From a fixed parent at most one child can satisfy the jump condition. Consequently the possible successful endpoints have log spread at most $F$ for a long piece and zero for a short piece. The test concerns possible paths, before their endpoints are sampled.

Write $q$ for the conditional success probability at an entrance, and $n$ for its piece length. Sum over pieces entered alive. A death can spoil only one piece. Every other failure requires a jump larger than $F/2$ in a short piece. The absolute movement bound therefore gives
\begin{equation}
 \mathrm{E}\sum n(1-q)\le k+2h_0D/F .
\end{equation}
A failed jump does not terminate the sampled path. Later pieces still count. This distinction keeps the error proportional to the length of the affected piece.

\newpage
\sect{14.3 \quad EXTRACTING A WORD}{Removing capital that enters after the cut}
Fix a live entrance of capital $x$. Within its piece retain only permitted edges, writing $P^*,B^*$ for the matrices with other entries zeroed. At the end put $u=y$ on possible successful endpoints and zero elsewhere. Propagate toward the entrance by $u=P^*u^+$. Then $0\le u\le y$, and $u=xq$ at the entrance by cancellation of the intermediate capitals. Two entries per layer suffice because the restriction on an edge depends only on its endpoints.

Set $a=B^*u^+$ at each internal node. Since $B\le P$,
\[
 By^+-B^*u^+\le Py^+-P^*u^+,\qquad H\le a+y-u .
\]
Keep $H$ unchanged when $H\le(1+\epsilon)a$ and replace it by zero otherwise. Denote this payment by $\widehat H$. A rejected payment satisfies $\epsilon a<y-u$, so
\[
 0\le H-\widehat H\le(1+1/\epsilon)(y-u).
\]
This choice preserves exact equalities among surviving prices. Capping each payment at its feasible value instead could create many distinct new levels.

\topic{Total loss.} Starting with zero terminal reward, let $Z=H+PZ^+$ be the original unnormalized reward and $\widehat W=\widehat H+P^*\widehat W^+$ the retained one. At a node with $b$ steps left,
\begin{equation}
 0\le Z-\widehat W\le b(1+1/\epsilon)(y-u).
\end{equation}
Indeed $Z\le by$ by induction. On discarded edges charge the full child reward, using zero retained capital there. On other edges use (25) at the child. The continuation loss is at most
\[
 (b-1)(1+1/\epsilon)(Py^+-P^*u^+)
 \le (b-1)(1+1/\epsilon)(y-u).
\]
The immediate loss supplies the remaining term. At the entrance $Z/x$ equals the conditional expected original payment sum in the piece. If $q=0$, (25) already covers the entire sum. Otherwise the retained payments are feasible with capital $(1+\epsilon)u$. We next remove prices that could be charged elsewhere.

\newpage
\sect{14.4 \quad DISTINCT PRICES}{A payment can be charged at only one cut}
For $q>0$, let $l,U$ be the smallest and largest positive successful endpoint capitals and put $b_*=\ln(U/l)$. Let $M$ be the running record at the entrance, including $x$. Keep only payments in
\[
                      (M,l] .
\]
If this interval is empty, keep none. Denote the resulting entrance reward by $W_*$. On any realized path, these intervals for successful pieces are disjoint. Indeed the next record is at least the preceding successful endpoint, hence at least its $l$. This works even if intervening pieces fail. No count is assigned on failure.

\topic{The cost of trimming.} We claim that
\begin{equation}
 (\widehat W-W_*)/x\le10+6\ln(M/x)+6b_* .
\end{equation}
Use the original rows $P$ and capitals $y$ for this estimate. They dominate the removed payments propagated by $P^*$. All payments at most $x$ together contribute at most $2x$ before division by $x$, by the geometric row bound. For any band $[a,2a]$, stop the original normalized path at its first payment in the band. Its capital there is at least $a$. The remaining unnormalized band reward, including this visit, is at most $4a$. Thus the expected normalized contribution of the band is at most four. The same argument applies to any designated subset of nodes with prices in that band.

Each retained payment before trimming is at most $(1+\epsilon)U/4\le U$, since $\max u\le U$. Cover $[x,M]$ and $[l,U]$ separately by factor-two bands. An interval of log width $b$ costs at most $4+4b/\ln2\le4+6b$. Together with the low payments this proves (26). In particular, this estimate divides by $x$, even if $xq$ is arbitrarily small.

\topic{The resulting word.} Divide the capital $(1+\epsilon)u$ and the final payments by $(1+\epsilon)U$. Read the matrices in backward recursion order, from endpoints to entrance. This gives an admissible word of length $n$ with
\[
 \ell_w=\ln\frac{2U}{xq},\qquad G_w=\frac{W_*}{(1+\epsilon)xq}.
\]
The common rescaling within each word preserves its price count. We compare the counts in original units across pieces.

\newpage
\sect{14.5 \quad PROOF OF THE UPPER BOUND}{Adding the two budgets along the path}
Assign the entrance word only on success. Expectations of sums over successful pieces are finite mixtures. Put $Q=\mathrm{E}\sum G_w$, $E=\mathrm{E}\sum\ell_w$. We have $\mathrm{E}\sum m_w\le m$ by the disjoint intervals. For a success ending at $y'$,
\[
 \ell_w=\ln(y'/x)+\ln2+\ln(U/y')+\ln(1/q).
\]
Sum the first terms up to the last success. Including the skipped pieces would telescope to at most $sL+\ln2$. Omitting them can increase this by at most the sum of their positive log drops, bounded in expectation by $C_0$ using Section 14.1 over all deterministic pieces. With no success the sum is zero. The third terms cost at most $Fn_\ell$, and $q\ln(1/q)\le1$ bounds the expected last term per entrance. Thus
\[
 E\le sL+\ln2+3C_0+Fn_\ell .
\]
For reward, the conditional expectation of the successful gain times $1+\epsilon$ equals $W_*/x$ when $q>0$. Equations (23)--(26), with the tail estimate, give
\begin{align*}
 r\le {}&2+(1+1/j)Q\\
 &+(1+j)(k+2h_0D/F)+16C_0+6Fn_\ell .
\end{align*}
For fixed $j$, the upper limits of $N/L,D/L,C_0/L,n_\ell/L$ are at most $2s,3s,6s/j,2s/k$, respectively. Thus $E/L\le s(1+20/j)+o(1)$. Divide the mixture weights by $L(1+20/j+o(1))$, taking a common nonnegative vanishing allowance sufficient for both budgets. It follows that
\[
 \limsup Q/L\le (1+20/j)V_k(s,A).
\]
Since $Q\le N$, the extra $Q/j$ costs at most $2s/j$ in the limit. The short failures, piece count and spread cost at most $(12+96+12)s/j$. All estimates are uniform in the model. Consequently
\[
 \limsup D_3(T,A,p)/L\le(1+20/j)V_k+122s/j\le V_k+162s/j .
\]
Together with Section 13.1 this gives (20) and the truncation error. The support assertion follows next.

\newpage
\sect{15 \quad FINITE OPTIMIZATION}{Which finite search would certify an answer?}
Fix any finite feasible list in (19). If three or more weights are positive, the corresponding cost vectors $(\ell_w,m_w)$ have a nonzero linear dependence with both signs, since the first coordinate is positive. Move the weights along the dependence, choosing the direction that does not decrease gain, until one vanishes. Repeat. This proves the support assertion, and finishes Theorem 7.\done

\topic{Two further approximations.} Fix $k$. If we discard words of output $x<2^{-b}$ for a positive integer $b$, the gain lost is at most
\[
                ks/((b+1)\ln2).
\]
Indeed each discarded word costs more than $(b+1)\ln2$ and yields at most $k$. The remaining problem is compact. Enumerate lengths, outputs and assignments of the payment positions to zero or to at most $2k$ named prices per word. Charge each used name once, allowing different names to take equal values or zero. This can only overcharge. Every actual equality pattern occurs with its exact count. Therefore maximizing over the assignments recovers the truncated problem, even at ties.

For clarity, one can obtain converging bounds with rational interval arithmetic for positive computable budgets. Subdivide the bounded variables, including the two weights in $[0,2]$, into boxes. Retain boxes meeting every constraint in interval arithmetic and take the largest objective upper endpoint. Compute log enclosures to vanishing error on $x\ge2^{-b}$ by integrating bounds for $1/t$ on a refined mesh. Any persistent excess in the upper bounds would yield a convergent subsequence of boxes with diameters tending to zero, hence a feasible limiting point with that excess.

For lower bounds enumerate rational feasible words without the output cutoff. Round seed entries and both matrices down on the same mesh, preserving $B\le P$. Recompute capitals. For each price name round down after taking the minimum with all new advantages $BX$ at its positions. These data converge to the original word, and the count can only decrease. Slightly reduce the weights to give strict budget slack before rational approximation. Thus lower bounds approach at least the cutoff optimum. Together with the two error bounds this supplies a terminating approximation for any prescribed tolerance. It need not be computationally economical.

\newpage
\sect{15.1 \quad A BETTER CONSTRUCTION}{Two states can share one new price}
A three-date cycle is expensive when prices are scarce. We can run both active states at a common price every date. The resulting matrix is a scaled Fibonacci matrix. Let
\[
 t=(\sqrt5-1)/2,\quad \varphi=1+t,\qquad
 P=\tfrac14\begin{pmatrix}1&1\\1&0\end{pmatrix},\qquad
 B=\tfrac14\begin{pmatrix}1&0\\1&0\end{pmatrix}.
\]
Start at $u=(1,t)^\top$ and take $h=BX$. Both prices equal $X_1/4$. Write $\rho_{\rm Fib}=\varphi/4$. Since $t(1+t)=1$ and $P$ is symmetric,
\[
 X_n=\rho_{\rm Fib}^n u,\qquad u^\top W_n=n\rho_{\rm Fib}^n .
\]
Indeed $u^\top h_n=\rho_{\rm Fib}^{n+1}$. At least one coordinate thus has gain at least $n/(1+t^2)$, since the weighted ratio is an average of the two coordinate ratios. Its log cost is at most $n\ln(4/\varphi)+\ln(2/t)$ and there are exactly $n$ positive prices. By comparison the single active state of Section 12.1 gives gain $n$ for $n$ prices and log cost $n\ln4+\ln2$.

\begin{cor}[A shared price at the two caps]
Let $d=1/\ln4$, $f=1/\ln(4/\varphi)$, and $\gamma=1/(1+t^2)$. For $d\le A/s\le f$ put $\eta=(A/s-d)/(f-d)$. Then
\begin{equation}
 V(s,A)\ge s\big[(1-\eta)d+\eta f\gamma\big].
\end{equation}
\end{cor}
\proof Allocate fractions $1-\eta,\eta$ of the log budget to the two words, giving each weight equal to its allocation divided by its log cost. The counts fit because each log cost includes a positive loading term. Let $n$ tend to infinity in (19).\done

For $A=c$, $s=p_*=c\ln3$, we obtain
\[
 0.69195473249 < V(p_*,c) < c^2\ln3=0.7548698467\ldots .
\]
The upper inequality is Corollary 1. The lower construction improves (18) by about $0.01926$. The next construction shows why this two-word allocation can be improved.

\newpage
\sect{15.2 \quad PAYING LESS TO REUSE A PRICE}{Four prices can buy four or five dates}
The construction in Section 15.1 uses the highest price allowed by each chosen subrow. That restriction misses a better trade. Reducing one payment can identify its price with a later one without reducing shared capital.

Work in units of the starting scale, with $X=(1,1/2)^\top$. In the table each row of $P$ is given in quarters. For $B$ take one quarter from the first column when available, otherwise from the second, and zero from an empty row. The last column gives the new shared vector. Call this four-date word $R_4$.
\begin{center}
\begin{tabular}{ccccc}
\toprule
Date & $4P_1$ & $4P_2$ & $h^\top$ & $(PX)^\top$\\
\midrule
1 & $(1,1)$ & $(0,1)$ & $(1/4,3/32)$ & $(3/8,1/8)$\\
2 & $(1,1)$ & $(0,1)$ & $(3/32,1/32)$ & $(1/8,1/32)$\\
3 & $(1,1)$ & $(0,0)$ & $(1/32,0)$ & $(5/128,0)$\\
4 & $(2,0)$ & $(1,1)$ & $(5/512,5/512)$ & $(5/256,5/512)$\\
\bottomrule
\end{tabular}
\end{center}
The key entry is $3/32$ in the first row of the table. Its ceiling is $1/8$, but the smaller payment is exactly the first price on date two. The other positive payments are at their ceilings. For $R_5$ first apply $P=I/2$, $B=I/4$ and pay $(1/8,1/8)^\top$. Then use the table at half scale. The extra payment already occurs on the next date. Both words use four positive prices.

\topic{Exact readout.} Write $u=(1,1/2)^\top$ and $v=(1,3)^\top$. Each cycle sends $zu$ to $\rho_i zu$, where $\rho_4=5/256$, $\rho_5=5/512$. Its product of continuation matrices is $\rho_i u v^\top/(v^\top u)$. Direct substitution gives, for arbitrary incoming rewards,
\[
 v^\top W_{\rm out}=\rho_i(v^\top W_{\rm in}+g_i z\,v^\top u),
 \qquad g_4=31/10,\qquad g_5=7/2.
\]
For example, on $R_4$ the coefficients of the first two payments in the weighted output are $5/64$ and $5/32$. The extra date of $R_5$ contributes $(1+3)/8$ before the four-date product, increasing gain by $2/5$. The weighted ratio thus increases by $g_i$ at each cycle in any order. Some coordinate achieves at least this accumulated ratio.

\newpage
\sect{15.3 \quad A LINEAR LOWER BOUND}{A common exchange rate for two cycles}
Let $L_4=\ln(256/5)$ and $L_5=\ln(512/5)$. Define
\[
 a_*=\frac{2}{5\ln2},\qquad
 b_*=\frac{31/10-a_* L_4}{4}.
\]
Thus $g_i=a_* L_i+4b_*$ for $i=4,5$. Both coefficients are positive.

\begin{cor}[Price reuse]
For $4/L_5\le A/s\le4/L_4$,
\begin{equation}
 V(s,A)\ge a_*s+b_* A .
\end{equation}
\end{cor}
\proof Solve $t_4L_4+t_5L_5=s$ and $4(t_4+t_5)=A$ for nonnegative $t_i$. For each $i$ use the word consisting of $n$ copies of $R_i$, scaling each by the incoming capital. By Section 15.2 its gain is at least $ng_i$ at an output with shared value at least $\rho_i^n/2$. Its count is at most $4n$ and its cost at most $nL_i+\ln4$. Give it weight $t_iL_i/(nL_i+\ln4)$ in (19). Both constraints hold. Let $n$ grow to obtain (28).\done

\topic{At the original caps.} The benchmark satisfies $4/L_5<1/\ln3<4/L_4$. At $A=c$ and $s=p_*=c\ln3$, the lower expression in (28) is $c(a_*\ln3+b_*)=0.6972710275\ldots$. The table compares constructions at these same budgets, including the fractional rows developed in Section 16. Each entry is rounded.
\begin{center}
\begin{tabular}{lr}
\toprule
Allocation & Attainable coefficient\\
\midrule
Single active state and three-date cycle, (18)& 0.6726981518\\
Single active state and Fibonacci matrix, (27)& 0.6919547325\\
Single active state and $R_4$& 0.6955717043\\
$R_4$ and $R_5$, (28)& 0.6972710276\\
$E_6$ and $E_4$, (32)& 0.7128208678\\
$F_7$ and $E_4$, (33)& 0.7133785691\\
\bottomrule
\end{tabular}
\end{center}
Each improvement in the table exploits a different way to reuse a price. To test a proposed upper bound it suffices to examine one finite sequence at a time.

\newpage
\sect{16 \quad A TEST FOR SHARPNESS}{Can a single word beat the line?}
Theorem 7 turns the problem at the benchmark into a question about a single finite sequence. A successful test must price both the scale lost during a sequence and the number of distinct payments it uses.

\begin{prop}[One-word test]
For any $4/L_5<A/s<4/L_4$, equality holds in (28) if and only if every admissible finite word of Section 13 satisfies
\begin{equation}
             G_w\le a_*\ell_w+b_* m_w .
\end{equation}
A single strict violation improves (28) at every interior budget ratio.
\end{prop}
\proof Summing (29) against the weights in (19) gives $V(s,A)\le a_*s+b_*A$. Conversely suppose a word violates (29). Give it a small positive weight $a$ such that the remaining budgets $s'=s-a\ell_w$, $A'=A-am_w$ are positive and $4/L_5<A'/s'<4/L_4$. Apply the two constructions to these budgets. Adding the word to each approximating list gives
\[
 V(s,A)\ge a_*s+b_* A+
       a(G_w-a_*\ell_w-b_*m_w).
\]
The added term is strictly positive.\done

\topic{Two failed candidates.} The line through the single-state and Fibonacci rates has coefficients $\alpha,\beta$ solving $\alpha\ln4+\beta=1$, $\alpha\ln(4/\varphi)+\beta=\gamma$. For $R_4$, $g_4-\alpha L_4-4\beta=0.0244114\ldots>0$. Repetition overwhelms any fixed loading cost. Indeed 32 copies give a finite word with gain $497/5$, output $\rho_4^{32}/2$ and 128 prices, beating that line by more than $0.18$. The revised line through the single-state and $R_4$ rates also fails. On $R_5$ its per-cycle deficit is $0.0123910\ldots$.

\topic{Why test continuous rows?} A floating-point search through period seven used pairs drawn from six rows with live entries in quarters, namely $(2,0),(1,1),(0,2),(1,0),(0,1),(0,0)$ divided by four. It allowed price reuse across the period boundary and excluded singular readouts. None of the retained cases violated the proposed line. Section 16.1 shows what a periodic test must cover. Section 16.2 gives a three-date counterexample using a row outside this list.

\newpage
\sect{16.1 \quad PERIODIC TESTS}{Optimizing price reuse at fixed rows}
Consider a period of length $d$ with the same matrix constraints as Section 13, input $u\in[0,1]^2$ of maximum one, and product $D$ satisfying $Du=\rho u$, $0<\rho<1$. Require a nonnegative row $v$ with $vD=\rho v$ and $vu>0$. Let $W$ be the reward column after one period from zero. Identify two positive prices when their ratio is an integer power of $\rho$. Let $m_\circ$ count these classes.
\begin{prop}[Periodic form]
Equation (29) holds for all words if and only if every such period satisfies
\begin{equation}
       \frac{vW}{\rho vu}\le a_*\ln(1/\rho)+b_*m_\circ .
\end{equation}
\end{prop}
\proof Repeat a period $n$ times, scaling payments by $\rho$ each time. The weighted ratio is $nvW/(\rho vu)$ by induction. Some positive coordinate reaches at least that ratio, since a zero shared coordinate carries zero reward. Its log cost is $n\ln(1/\rho)+O(1)$. Each class contributes at most $n+O(1)$ prices because its finite set of integer exponents is shifted by $0,\ldots,n-1$. Apply (29) and divide by $n$.

Conversely normalize the initial vector of any word to maximum one, scaling payments with it. This preserves gain and count and can only lower cost. Prepend the zero-price loading matrix $u e_i^\top/2$ to the normalized word, starting the period at the normalized output column $Du/\|Du\|_\infty$, where here $D$ denotes the original product and $i$ the chosen output. The new product is $(Du)e_i^\top/2$ with left row $e_i^\top$ and eigenvalue $x/2$. Scale the word payments by half the starting $i$th coordinate. The left ratio is exactly $G_w$, and $m_\circ\le m_w$. This proves the converse.\done

\topic{Finite price choices.} At fixed rows, each payment has a ceiling $BX$. In each occupied class raise all its payments by a common factor until one hits its ceiling. The reward cannot decrease and the class count cannot increase. For each chosen class pay the largest feasible representative at any position assigned to it. Thus each class can be anchored at a positive ceiling. Enumerating subsets of ceilings and taking the highest available feasible payment at every position suffices. The same reasoning without geometric copies applies to a finite word. Proposition 13 avoids this enumeration for finite words.

\newpage
\sect{16.2 \quad A FINITE COUNTEREXAMPLE}{Three dates beat the proposed bound}
The choice that breaks (29) is a transition of mass $3/16$. On the second date it makes an entire shared coordinate equal to the largest payment the other coordinate can support one date later. Both dates can then pay the same price at their respective ceilings.

\begin{theorem}[Finite violation]\label{thm:breach}
An admissible word of 180 dates has output $x=(15/256)^{60}$, gain $G_w=136$ and $m_w=180$ distinct positive prices. Its excess in (29) is
\begin{equation}
 G_w-a_*\ell_w-b_*m_w
 =\frac{3}{10}\log_2\!\left(\frac{405^{20}}{2^{173}}\right)
 =0.0706685866\ldots>0 .
\end{equation}
\end{theorem}
\proof Start a cycle $E_3$ with $X=(0,z)^\top$, $W=(0,w)^\top$ and $z>0$. The entries under $4P$ and $4B$ below list the two rows in order. Only the matrices are multiplied by four. The remaining columns are in units of $z$.
\begin{center}\small
\begin{tabular}{ccccc}
\toprule
Date & $4P$ & $4B$ & $h^\top/z$ & $(X')^\top/z$\\
\midrule
1 & $(0,1),(0,2)$ & $(0,1),(0,1)$ & $(1/4,1/4)$ & $(1/4,1/2)$\\
2 & $(1,1),(3/4,0)$ & $(0,1),(3/4,0)$ & $(1/8,3/64)$ & $(3/16,3/64)$\\
3 & $(0,0),(1,1)$ & $(0,0),(1,0)$ & $(0,3/64)$ & $(0,15/256)$\\
\bottomrule
\end{tabular}
\end{center}
Every row satisfies the constraints of Section 13 and $h=BX$ throughout. In particular $(3/16)(z/4)=(1/4)(3z/16)$. The reward updates are
\begin{align*}
 W_1^\top&=(w/4+z/4,\ w/2+z/4),\\
 W_2^\top&=(3w/16+z/4,\ 3w/64+3z/32),\\
 W_3^\top&=(0,\ 15w/256+17z/128).
\end{align*}
Thus each cycle multiplies capital by $\xi_3=15/256$ and adds $\gamma_3=34/15$ to the second ratio. Starting at $z=1,w=0$, $n$ cycles give $x=\xi_3^n$ and $G_w=n\gamma_3$. The next largest price $\xi_3 z/4$ is below $3z/64$, so $m_w=3n$.

Substitution using $15^4/5^3=405$ yields
\[
 \gamma_3-a_*\ln(1/\xi_3)-3b_*=-7/120+\tfrac1{10}\log_2(405/256).
\]
For $n=60$ subtract the loading charge $a_*\ln2=2/5$ from sixty times this excess to obtain (31). Strictness follows from $405^5>(6/5)2^{43}$ and $(6/5)^4>2$.\done

\newpage
\sect{16.3 \quad IMPROVING THE CONSTRUCTION}{Two more ways to reuse a price}
For $E_3$ the period product is $\xi_3 e_2e_2^\top$. Both eigenvectors can be taken as $e_2$. The three payments represent distinct classes modulo powers of $\xi_3$, so the positive per-cycle excess in Section 16.2 also disproves (30). Proposition 2 now gives strict improvement over (28) at every interior budget ratio. To reach the endpoints and improve the benchmark further, we exhibit two other cycles.

Like $E_3$, the cycles $E_4$ and $E_6$ start from $(0,1)^\top$ and return to its ray. They are distinct from the cycles $R_4,R_5$ of Section 15.2. At each date take $B$ from each row of $P$ by removing up to $1/4$ of its mass, starting with the column of greater incoming shared value. Use the first column first at a tie. The table gives the removed mass's value $BX$ beside the chosen payments.
\begin{center}\small
\begin{tabular}{ccccc}
\toprule
 & $4P$ & $(X')^\top$ & $h^\top$ & $(BX)^\top$\\
\midrule
$E_4$ & $(0,2),(0,1)$ & $(1/2,1/4)$ & $(1/4,1/4)$ & $(1/4,1/4)$\\
& $(0,3/4),(1,1)$ & $(3/64,3/16)$ & $(3/64,1/8)$ & $(3/64,1/8)$\\
& $(1,1),(11/12,1/12)$ & $(15/256,15/1024)$ & $(3/64,15/1024)$ & $(3/64,15/1024)$\\
& $(0,0),(1,1)$ & $(0,75/4096)$ & $(0,15/1024)$ & $(0,15/1024)$\\
\midrule
$E_6$ & $(0,2),(0,1)$ & $(1/2,1/4)$ & $(1/4,1/4)$ & $(1/4,1/4)$\\
& $(2,0),(0,4/3)$ & $(1/4,1/12)$ & $(1/16,1/16)$ & $(1/8,1/16)$\\
& $(1,1),(0,4/3)$ & $(1/12,1/36)$ & $(1/16,1/48)$ & $(1/16,1/48)$\\
& $(1,1),(0,1)$ & $(1/36,1/144)$ & $(1/48,1/144)$ & $(1/48,1/144)$\\
& $(1,1),(1/12,11/12)$ & $(5/576,5/2304)$ & $(1/144,5/2304)$ & $(1/144,5/2304)$\\
& $(0,0),(1,1)$ & $(0,25/9216)$ & $(0,5/2304)$ & $(0,5/2304)$\\
\bottomrule
\end{tabular}
\end{center}
Only the first payment on date two of $E_6$ is below its ceiling. Choosing $1/16$ there makes it identical to two other payments. On later repetitions scale every payment by the incoming second coordinate.

Write $\xi_i$ for the multiplier, $\gamma_i$ for the gain, $m_i$ for the count and $K_i=\ln(1/\xi_i)$. From zero reward the recursion gives
\begin{center}
\begin{tabular}{cccccc}
\toprule
Cycle & $\xi_i$ & $W_2$ at exit & $\gamma_i$ & $m_i$ & $m_i/K_i$\\
\midrule
$E_3$ & $15/256$ & $17/128$ & $34/15$ & 3 & $1.057408$\\
$E_4$ & $75/4096$ & $715/12288$ & $143/45$ & 4 & $0.999930$\\
$E_6$ & $25/9216$ & $1373/110592$ & $1373/300$ & 5 & $0.846049$\\
\bottomrule
\end{tabular}
\end{center}
For incoming second entries $z,w$ the outgoing reward is $\xi_i(w+\gamma_i z)$ by linearity. The first entry is zero. The per-cycle excesses $\gamma_i-a_*K_i-b_*m_i$ exceed $0.0078$, $0.0405$ and $0.1302$, respectively, by direct substitution.

\newpage
\sect{16.4 \quad THE TWO BUDGETS}{Strict improvement on the closed interval}
A cycle uses $m_i$ prices to traverse $K_i$ units of log range. Its price density $d_i=m_i/K_i$ tells us which budget it will exhaust first. Where a low-density cycle would leave prices unused, a higher-density cycle can spend them to increase the gain. The relevant weight is the fraction of log range assigned to each cycle.

\begin{theorem}[Interpolation with fractional transition rows]\label{thm:closed}
Let $s=\min(p,1)>0$, $q=A/s$ and $r_i=\gamma_i/K_i$ for $i\in\{3,4,6\}$. Choose any two of these indices with $d_i<d_j$ and $d_i\le q\le d_j$. Put $\theta=(q-d_i)/(d_j-d_i)$. Then
\begin{equation}
 V(s,A)\ge s[(1-\theta)r_i+\theta r_j]>a_*s+b_* A .
\end{equation}
In particular (28) is strictly below the optimum throughout $[4/L_5,4/L_4]$ in the variable $q$, including both endpoints.
\end{theorem}
\proof A word of $n$ repetitions of $E_i$ has gain $n\gamma_i$, log cost $nK_i+\ln2$ and at most $nm_i$ prices. In (19) give it weight $s(1-\theta)/(nK_i+\ln2)$ and give the corresponding word for $E_j$ weight $s\theta/(nK_j+\ln2)$. These weights spend exactly $s$ in log range. Their combined count is at most $s[(1-\theta)d_i+\theta d_j]=A$. Theorem 7 and passage to the limit in $n$ give the first inequality. The second follows because each $r_i-a_*-b_*d_i$ is strictly positive by Section 16.3. Finally,
\[
 d_6<4/L_5<1/\ln3<d_4<4/L_4<d_3 .
\]
Use $E_6,E_4$ up to $d_4$ and $E_4,E_3$ above it.\done

\topic{At the benchmark.} With $s=p_*=c\ln3$ and $A=c$, the share of log range allocated to $E_4$ is $(1/\ln3-d_6)/(d_4-d_6)=0.4171392308\ldots$. The resulting coefficient is $0.71282086782185\ldots$. This leaves a more demanding test. Could any sequence improve on the line joining $E_6$ and $E_4$? Its coefficients $a,b$ solve
\[
 aK_6+5b=1373/300,\qquad aK_4+4b=143/45.
\]
A strict violation of $G_w\le a\ell_w+bm_w$ has the same implication as in Proposition 2. The next construction gives one.

\newpage
\sect{16.5 \quad THE COUNTEREXAMPLE}{Seven dates break the price bound}
\begin{theorem}[Seven dates and six prices] The line through $E_6$ and $E_4$ fails. A word of 350 dates has
\[
 x=(125/196608)^{50},\qquad m_w=300,\qquad
 G_w=\frac{281159}{990}>a\ln(2/x)+300b .
\]
The excess lies strictly between $0.00367989$ and $0.00367990$.
\end{theorem}

\proof
Put the larger capital first. Start $F_7$ at $X=(1,0)^\top$. The rows of $4P$ are shown in order. Payments and capitals are unscaled. Form $B$ by taking up to a quarter of each row's mass, starting with the higher-capital input.
\begin{center}\small
\renewcommand{\arraystretch}{1.22}
\begin{tabular}{@{}cccc@{}}
\toprule
Date & Rows of $4P$ & $h^\top$ & $(X')^\top$\\\midrule
1 & $(2,0),(1,0)$ & $(1/4,1/4)$ & $(1/2,1/4)$\\
2 & $(2,0),(0,1)$ & $(1/16,1/16)$ & $(1/4,1/16)$\\
3 & $(1,1),(0,4/3)$ & $(1/16,1/64)$ & $(5/64,1/48)$\\
4 & $(8/11,14/11),(0,1)$ & $(1/64,1/192)$ & $(1/48,1/192)$\\
5 & $(1,1),(1/12,11/12)$ & $(1/192,5/3072)$ & $(5/768,5/3072)$\\
6 & $(1,1),(1/12,11/12)$ & $(5/3072,25/49152)$ & $(25/12288,25/49152)$\\
7 & $(1,1),(0,0)$ & $(25/49152,0)$ & $(125/196608,0)$\\
\bottomrule
\end{tabular}
\end{center}
Every payment equals its ceiling except the first on date two, which is half its ceiling. On date four the removed first row is $(2/11,3/44)$. It gives
\[
 \frac2{11}\frac5{64}+\frac3{44}\frac1{48}=\frac1{64}.
\]
Thus a payment made by the second coordinate on date three can be paid again by the first coordinate on date four. The same handoff continues through the exit.

\topic{Iteration.}
The reward column after date four is $(251/4224,5/256)^\top$. The final first reward is $281159/77856768$ and the second vanishes. Write $\rho_F=125/196608$ and $G_F=281159/49500$. Linearity and scaling send initial first entries $(z,w)$, with the other entries zero, to
\[
 (\rho_F z,\ \rho_F(w+G_Fz)).
\]
The largest price in the next copy, $\rho_F/4$, is strictly less than $25/49152$, the smallest price in this one. Consequently $N$ copies give exactly $6N$ prices and gain $NG_F$. It remains to compare this gain with the cost of loading.

\newpage
\sect{16.6 \quad EXACT SIGN}{Why fifty repetitions suffice}
Set $Z=4K_6-5K_4$ and $C=4G_6-5G_4$. The reference equations give
\[
 Z=\ln\frac{39858075}{1048576},\quad C=\frac{544}{225},
 \qquad a=C/Z,\qquad b=(143/45-aK_4)/4 .
\]
Here $Z>0$. Both coefficients are positive. For instance, the lower bound for $Z$ below and $K_4<6\ln2$ give $aK_4<143/45$.

For a cycle with six prices put $U=4(G-G_6)-G_4$ and $J=4(K-K_6)-K_4$. Subtracting the two calibration equations yields
\[
 4(G-aK-6b)=U-aJ.
\]
Thus $N$ copies violate the proposed bound, including the one loading cost, exactly when
\begin{equation*}\tag{S}
 N U Z>C(NJ+4\ln2).
\end{equation*}
For $F_7$, $U=15289/12375$ and $J=\ln(4096/675)$. Two integer comparisons suffice to establish the sign,
\[
 2^{614}\,1048576^{117}<39858075^{117},\qquad
 4096^{123}<2^{320}\,675^{123}.
\]
Hence $Z>(614/117)\ln2$ and $J<(320/123)\ln2$. Substitution of the rational inequality
\[
 50\frac{15289}{12375}\frac{614}{117}>
 \frac{544}{225}\left(50\frac{320}{123}+4\right)
\]
proves (S). The numerical interval in Theorem 10 follows from the logarithm bounds in Section 16.11. With 49 copies the excess including loading is still negative, about $-0.00560715$.\done

\topic{A simpler witness.}
Insert one more copy of the fifth date of $E_6$ immediately before its last date, scaling the payments to the new input. Denote the result by $E_7$. Section 16.8 gives $\rho=125/147456$ and $G=24679/4500$. This gives $U=509/1125$, $J=\ln(48/25)$. Using $48^{17}<2^{16}25^{17}$ in (S) proves a second violation with 98 copies, 686 dates and 588 prices. Its excess after loading is $0.00244855\ldots$. The modification of the first four dates in $F_7$ nearly doubles the per-period excess, from $0.00472572\ldots$ to $0.00928704\ldots$.

\newpage
\sect{16.7 \quad CONSEQUENCES}{A higher rate across the original interval}
Use $K_F=\ln(196608/125)$, $d_F=6/K_F$ and $r_F=G_F/K_F$. The price density of $F_7$ is $0.81514502\ldots$, smaller than that of $E_6$. Its larger gain relative to the old line therefore matters at every interior density, even when the new cycle alone would leave prices unspent.

\topic{Corollary to Theorem 10.}
Let $\alpha K_i+\beta m_i=\gamma_i$ for $i=F,4$, with $\gamma_F=G_F$ and $m_F=6$. Then
\[
 \alpha=0.67143708093759\ldots,\qquad \beta=0.12296068970245\ldots .
\]
For $d_F\le q=A/s\le d_4$ one has $V(s,A)\ge \alpha s+\beta A$. This improves the $E_6$--$E_4$ construction strictly for $d_6\le q<d_4$.

\topic{Proof.}
Put $\theta=(q-d_F)/(d_4-d_F)$. Give the $N$-copy words of $F_7$ and $E_4$ weights $s(1-\theta)/(NK_F+\ln2)$ and $s\theta/(NK_4+\ln2)$, respectively. They spend $s$ in range and at most $A$ in count. Sending $N$ to infinity gives $s[(1-\theta)r_F+\theta r_4]$. The new line is strictly above the extension of the old one at $d_F$ by Theorem 10, and they agree at $d_4$. Use $d_F<d_6<1/\ln3<d_4$.\done

\begin{center}
\begin{tikzpicture}[x=11.5cm,y=1.55cm]
\fill[sea!8] (0,0)--(0,1.05070)--(1,0)--cycle;
\draw[rulegray] (0,1.05070)--(1,1.05070);
\draw[ink] (0,1.18)--(0,0)--(1,0);
\draw[sea,line width=1.45pt] (0,1.05070)--(1,0);
\draw[gold,densely dashed] (.417139,0)--(.417139,.61241);
\foreach \x/\y in {0/1.05070,.417139/.61241,1/0}\fill[sea] (\x,\y) circle(1.8pt);
\node[anchor=east] at (0,1.05){\small $1.051$};
\node[anchor=east] at (0,0){\small $0$};
\node[anchor=south west,text=gold] at (.423,.61){\small $0.6124$ at the benchmark};
\foreach \x/\t in {0/d_6,.417139/{1/\ln3},1/d_4}\node[below] at (\x,0){\small $\t$};
\end{tikzpicture}
\end{center}
\noindent{\small\textbf{Figure 4.} Improvement per unit of log range, multiplied by $1{,}000$, as price density increases from $d_6=0.846049\ldots$ to $d_4=0.999930\ldots$.}

\topic{The benchmark.}
Let $\lambda=\ln(80-16\sqrt{17})$, $c=(153-\sqrt{17})/(68\lambda)$ and $p_*=c\ln3$. At $s=p_*$ and $A=c$, the share $\theta$ assigned to $E_4$ is $0.51461949\ldots$. Retaining the upper bound from Theorem C gives
\begin{equation}
 \boxed{0.71337856913337<V(p_*,c)<0.754868296598.}
\end{equation}
The improvement over the $E_6$--$E_4$ coefficient is $0.00055770131151\ldots$.

\newpage
\sect{16.8 \quad THE REPEATED UPDATE}{When should the cycle end?}
In the last part of the cycle the two active capitals have proportions $1$ and $1/4$. Write them as $(x,x/4)$, with reward-to-capital ratios $r$ and $r+d$. Use the following updates in quarter units, with all payments at their ceilings,
\[
 4M=\begin{pmatrix}1&1\\1/12&11/12\end{pmatrix},
 \qquad 4T=\begin{pmatrix}1&1\\0&0\end{pmatrix}.
\]
The update $M$ preserves the proportions, multiplies $x$ by $5/16$ and changes the two ratio parameters by
\[
 r'=r+4/5+d/5,\qquad d'=1/5+(8/15)d.
\]
The first payment reuses $x/4$ while the second pays the next first payment in advance. The terminal update $T$ gives the same first coordinate and clears the second.

\topic{Complete periods.}
From $(1,0)^\top$ use a prefix, then $n\ge0$ copies of $M$ and one $T$. In each prefix $x/4$ is its last and smallest price. List the higher coordinate first. In quarter units the common first pair is $(2,0),(1,0)$. The $E_4$ prefix then uses $(1,1),(0,3/4)$. For $E_6$ use dates two through four of Section 16.9 at $y=1/3,z=4/3$. The short prefix $D$ uses just $(2,0),(1/2,0)$ with both payments $1/8$. Use maximal payments except for stated exceptions. Direct substitution gives
\begin{center}\small
\begin{tabular}{@{}lccccc@{}}\toprule
Prefix & $x$ & $d$ & $m_0$ & $G_0$ & $C_0$\\\midrule
$D$ & $1/2$ & $3/4$ & 1 & $6/5$ & $18/245$\\
$A$ from $E_4$ & $3/16$ & $2/3$ & 3 & $34/15$ & $8/147$\\
$B$ from $E_6$ & $1/36$ & $13/16$ & 4 & $73/20$ & $43/490$\\
$F$ from $F_7$ & $1/48$ & $79/88$ & 4 & $843/220$ & $289/2695$\\\bottomrule
\end{tabular}
\end{center}
Here $G_0$ includes the terminal date. With $t=8/15$, the fixed difference is $3/7$ and summation gives
\[
 \rho_n=x(5/16)^{n+1},\quad m_n=m_0+n,\qquad
 G_n=G_0+\frac{31n}{35}+C_0(1-t^n),\quad C_0=\frac8{35}(d-3/7).
\]
The pairs (prefix, $n$) for $E_4$, $E_6$, $E_7$ and $F_7$ are respectively $(A,1)$, $(B,1)$, $(B,2)$ and $(F,2)$.

\newpage
\sect{16.9 \quad CONTINUOUS ROWS}{A family that contains both witnesses}
\begin{theorem}[Sharpness for complete periods] For $d_F\le A/s\le d_4$ the coefficient $\alpha s+\beta A$ is exact for nonnegative mixtures of the complete periods in Section 16.8, their continuous extension below and the one-price scalar knots of Section 2.5. The same bound holds for any choice of rows preserving the stated sequence of capitals and payments. \end{theorem}

\proof
Write $L=\ln(16/5)$ and $\tau=\alpha L+\beta=0.90394327412858\ldots$. The successive increments of $G_n$ are $31/35+(1-t)C_0t^n$. They strictly decrease. Comparing with $\tau$ identifies the maximum of $G_n-\alpha K_n-\beta m_n$ in each family. The table gives strict lower bounds on the two neighboring differences and on the slack at that maximum. Exact zeros follow from the definition of $\alpha,\beta$.
\begin{center}\small
\begin{tabular}{@{}lcccc@{}}\toprule
Prefix & Maximizing $n$ & $\Delta G_{n-1}-\tau$ & $\tau-\Delta G_n$ & Slack\\\midrule
$D$ & 2 & $>.00005$ & $>.00847$ & $>.1532$\\
$A$ & 1 & $>.00716$ & $>.00468$ & $0$\\
$B$ & 2 & $>.00361$ & $>.00658$ & $>.00259$\\
$F$ & 2 & $>.00846$ & $>.00399$ & $0$\\\bottomrule
\end{tabular}
\end{center}
The scalar periods have cost $(j+1)\ln2$, gain $3/2-2^{-j}$ and one price, $j\ge1$. The first has slack above $.0537$ and all later increments are at most $1/4<\alpha\ln2$.

\topic{The extension.}
Keep date one of $F_7$. Choose $1/4\le y\le1/3$, $1\le z\le2$, and use the three updates below. Set $v=yz/(1+y)$,
\[
 Q=\min\left\{4-\frac{4/z-1}{1-v},\,4-\frac2{1-v}\right\}.
\]
\begin{center}\small
\begin{tabular}{@{}cccc@{}}\toprule
Date & Rows of $4P$ & $h^\top$ & $(X')^\top$\\\midrule
2 & $(2,0),(0,4y)$ & $(1/16,1/16)$ & $(1/4,y/4)$\\
3 & $(1,1),(0,z)$ & $(1/16,y/16)$ & $((1+y)/16,yz/16)$\\
4 & $((4-Q)v,Q),(0,1)$ & $(y/16,yz/64)$ & $(yz/16,yz/64)$\\\bottomrule
\end{tabular}
\end{center}
Append $M^n,T$ as before. This gives $m=4+n$ and $K=\ln(16/(yz))+(n+1)L$. On date four $Q\ge0$ since $4(1-v)\ge 4-z\ge 4/z-1$ and $v\le 1/2$. The high payment may be below its ceiling.

\newpage
\sect{16.10 \quad PROOF OF THEOREM 11}{Why the largest excess is at an endpoint}
Normalize an input to $(1,v)$ and write $(p,q)$ for a row of $4P$. For output $u=p+vq$ and payment $H$, both in units of the high input divided by four, feasibility is equivalent to $p,q\ge0$, $p+q\le2$ and $0\le H\le\min(1,u,v+(1-v)p)$. For $0<v<1$ and nonnegative ratio difference, the positive-output ratio is nondecreasing in $q$ at fixed $u,H$. The largest feasible $q$ is
\[
 \min\left\{\frac{2-u}{1-v},\frac{u-\max(0,(H-v)/(1-v))}{v}\right\}.
\]
Substitution gives the rows in Section 16.9, including $Q$ on date four. The input ratio differences are nonnegative throughout. Thus these choices maximize rewards coordinatewise, which suffices by monotonicity of all later updates. At the initial zero coordinate the allocation to that coordinate has no effect.

\topic{Optimization in $z$.}
Put $g_3=(5+y)/(4(1+y))$, $d_3=(1-3y)/(4y(1+y))+1/z$, $g_4=1/z+Qd_3/4$, $d_4'=1+d_3-g_4$. These are the high ratio increments and subsequent differences on dates three and four. Both differences are nonnegative. With $T_0=t^{n+1}$ and $e=3(1-T_0)/7$,
\[
 G=3/4+g_3+g_4+31(n+1)/35+e(d_4'-3/7).
\]
Let a dot mean $z\partial_z$. The excess $H_*=G-\alpha K-\beta m$ satisfies
\[
 \dot H_*=\alpha-1/z+(1-e)(\dot Q d_3-Q/z)/4 .
\]
Below $z=4/3$ the first branch of $Q$ applies. Here $\dot Q\ge0$ and
\[
 \dot Q-Q=-4+\frac{8/z-1-(12/z-2)v}{(1-v)^2}\ge8/z-5.
\]
Indeed the fraction is increasing in $v$ up to $1/3$, since its derivative has numerator $4/z-(12/z-2)v$. As $d_3\ge1/z$ and $1-e\ge4/7$, we obtain
$\dot H_*\ge\alpha+(8/z^2-12/z)/7\ge\alpha-9/14>0$.

Above $4/3$ the second branch gives $\dot Q\le0$ and $Q-\dot Q=4+2(2v-1)/(1-v)^2\ge2$. Up to $z=1.9$ this gives $\dot H_*\le\alpha-9/(7z)<0$. For larger $z$, $v\ge.38$, so $Q-\dot Q>11/4$ and $\dot H_*\le\alpha-(1+11/28)/2<0$. The maximum is therefore at $4/3$.

\newpage
\sect{16.11 \quad PROOF AND VERIFICATION}{Reduction to the two end families}
At $z=4/3$, substitution into Section 16.10 gives, up to a term independent of $y$,
\[
 G=\frac{10-3T_0}{56y}-\frac{3T_0+4}{2(3-y)}+\text{constant}.
\]
The second derivative with respect to $\ln y$ of $H_*$ equals
\[
 \frac{10-3T_0}{56y}-\frac{3T_0+4}{2}\frac{y(3+y)}{(3-y)^3}>0 .
\]
Indeed $T_0\le8/15$ and $y\le1/3$ give a lower bound of
$3(3/20)-(14/5)(1/3)(10/3)/(8/3)^3>0$.
Strict convexity leaves the endpoints $y=1/4$ and $y=1/3$, exactly the families $F$ and $B$. Section 16.9 bounds both.

Summing the supporting inequality over any feasible nonnegative mixture proves the upper bound for this class. The mixture of Section 16.7 supplies equality. Complete cycles can also be concatenated from a common axis. Their prices cannot overlap across boundaries, since the smallest payment in each is at least $4/5$ of its output capital, and the largest payment in the next is at most $1/4$ of that capital. The same separation holds for the one-price scalar periods. This completes the proof.\done

\topic{Verification.}
For $x\ge1$ write $x=2^k u$ with $1\le u\le2$. Put $r=(u-1)/(u+1)$. Approximate $\ln u$ by $2\sum_{j=0}^{55}r^{2j+1}/(2j+1)$ with remainder between zero and $2r^{113}/(113(1-r^2))$. The same formula bounds $\ln2$. Outward rational arithmetic and an integer square-root enclosure of $\sqrt{17}$ give the numerical bounds. The two strict finite violations also follow directly from integer comparisons.

\topic{A boundary that still matters.} Clearing the second coordinate made the calculation additive. If that coordinate remains positive, it can bring both a reward and a previously paid price into the next period. The next section shows how to account for both effects, beginning with a simplification that holds without a restriction on the rows.

\newpage
\sect{17 \quad A SHARPER TEST}{The first transition can absorb the seed}
We now ask whether $V(s,A)=\alpha s+\beta A$ throughout the interval $d_F\le A/s\le d_4$. In Section 13 each word paid an extra $\ln2$ to load the next word. Removing this cost gives an equivalent test and a second formula for the limiting coefficient.

\begin{prop}[Composition without a loading date]
Put $K_w=\ln(1/x)$ for the selected output in Section 13. Then
\[
 V(s,A)=\sup_{w:\,m_w>0} G_w\min\{s/K_w,A/m_w\}.
\]
For any $a,b\ge0$, the bound $G_w\le a\ell_w+bm_w$ for all words is equivalent to $G_w\le aK_w+bm_w$ for all words.
\end{prop}
\proof A word with seed $u$ uses matrices $P,B$ on its first date. Suppose coordinate $i$ of the preceding word ends with capital $z>0$ and reward $w_0$. Replace just the first matrices by
\[
 (Pu)e_i^\top,\qquad (Bu)e_i^\top .
\]
Their row sums satisfy the same upper bounds since $0\le u\le\one$. Multiply all payments by $z$. From the first update onward the new columns are $zX$ and $zW+w_0 X$. In particular, log costs $K$ and gains add, and the total count is at most the sum of counts. The other entering coordinate is immaterial.

Repeat any word $n$ times. Its total cost in (19) is $nK_w+\ln2$ and its count is at most $nm_w$. Passage to the limit gives the lower bound and the asserted equivalence. Conversely, for any finite feasible list in (19), concatenate $\lfloor n a_w\rfloor$ copies of each word. The totals satisfy $K\le ns$, $m\le nA$ and $G/n\to\sum a_wG_w$. Zero-count words earn nothing. This proves the upper bound.\done

By Proposition 2's mixing argument, one strict violation with $a=\alpha,b=\beta$ would improve the new line at \emph{every} interior density. No minimum excess is required. For example, one copy of $F_7$ already disproves the previous support under this test. The 50 copies in Theorem 10 give a direct witness under the original convention.
\newpage
\sect{17.1 \quad A REDUCTION FOR ALL LENGTHS}{Which fractional rows must be tested?}
\begin{prop}
If a finite word beats a proposed line with $\alpha,\beta>0$, there is a violating period from $(1,0)^\top$ to $(x,0)^\top$ with $G>\alpha\ln(1/x)+\beta m$, using the actual price count. Every row can simultaneously be required to be a vertex of a triangle cut by at most two half-planes, as described below.
\end{prop}
\proof By Proposition 4 take the seed to be the first unit vector and absorb the original seed into the first matrices. Keep only the selected final row and put it first. This gives the required strict excess, even if a price disappears.

Fix these payments. Keep the final zero row, but allow all other live matrices to vary. On this compact feasible set maximize
\[
 W_1+\alpha x\ln x-\beta mx,
\]
with $x\ln x=0$ at zero. Among maximizers choose one maximizing the sum of squared live entries. At $x=0$ also $W_1=0$, so the optimum has $x>0$.

Freeze all live rows except one, allowing the removed masses to be chosen anew. Order its input capitals as $a\ge b$. Write $(p,q)$ for its entries multiplied by four and $h$ for its payment. The largest removable cost is obtained by taking high mass first. Hence besides $p,q\ge0$, $p+q\le2$ one needs exactly
\[
 4h\le a,\qquad 4h\le b+(a-b)p,\qquad ap+bq\ge4h .
\]
All later capital vectors depend affinely and monotonically on $ap+bq$. Every later payment ceiling is continuous and nondecreasing in that scalar, being a maximum over fixed nonnegative removal rows. Thus later feasibility only raises the lower bound on $ap+bq$. Both final values $x,W_1$ are affine in the free row. Convexity of the objective and strict convexity of the tie breaker force a vertex.\done

The second cut accounts for future uses of a price. Enumerating only the vertices of the uncut triangle omits this constraint.

\topic{What this rules out.} A strict violation always has a representative that passes through an axis. Both coordinates can still be positive on every internal date. The two local cuts depend on the entire word, so this observation alone does not give a fixed finite list of rows.
\newpage
\sect{17.2 \quad ONE DATE}{The least charge for one date}
\begin{prop}
Fix the range coefficient $\alpha$ of the $F_7$--$E_4$ line. Over all one-date periods of Section 16.1 the least $b$ for which $G\le\alpha\ln(1/\rho)+bm_\circ$ is
\[
 b_1=\gamma-\alpha\ln(4/\varphi)=0.11590082\ldots .
\]
The slack against the proposed bound is at least $(\beta-b_1)m_\circ>0.00705m_\circ$ for positive count.
\end{prop}
\proof The Fibonacci matrix in Section 15.1 attains equality. Write $u=4\rho\le2$, take the capital column $(1,y)^\top$ with $0\le y\le1$, and denote four times the payments by $H,h$. Let $D_j(u)=u(\alpha\ln(4/u)+jb_1)-1$. Both $D_1,D_2$ are strictly concave and positive on $[1,2]$ by their endpoint values. We may assume $m_\circ>0$ and $u>1$, since $G\le1$ and $D_1(1)>0$.

The gain is a weighted average of $H/u$ and $h/(yu)$ over positive coordinates. We need only consider $uG>1$, so $0<y<h\le\min(1,yu)$. Write $p$ for the off-diagonal entry of $4P$ in the high row, $q$ for the other. The eigenvector equations and payment ceilings give
\[
 y(1-y)p\le C=\min\{y(2-u),(u-1)(1-y)+1-H\},
 \qquad (1-y)q\ge h-y.
\]
Indeed the diagonal entries are $u-yp,u-q/y$, and a removed row of mass at most one in these units can collect at most $y$ plus $1-y$ times its high entry. The left eigenvector is proportional to $(q,yp)$. Consequently, with $\ell=h-y$,
\[
 0<uG-1=\frac{yp\ell-q(1-H)}{q+y^2p}
 \le \frac{\ell(C-1+H)}{\ell+yC}.
\]
For any upper bound $h\le z$, replacing $H$ by one in the numerator and $C$ by $y(2-u)$ then maximizing in $y$ gives
\[
 uG-1\le f(z(2-u)),\qquad f(t)=t/(1+2\sqrt t).
\]
The relaxed maximum occurs at $y=z/(1+\sqrt{z(2-u)})$ when $u<2$.
\newpage
\sect{17.3 \quad PRICE CLASSES}{What reuse across periods can achieve}
Put $r=u-1$. For two classes, since $\ell\le ry$ and $C-1+H\le\min\{y(2-u),r(1-y)\}\le r(1-r)$, we have
\[
 uG-1\le r(1-r)/(2-r)\le3-2\sqrt2 .
\]
This is below $D_2$ on $[9/8,2]$ by concavity. Below $9/8$ use $uG-1\le r<1/8<D_2$.

For one class, either $H=0$ or $h=H(u/4)^n$ for an integer $n$. Replacing $C$ by $r(1-y)+1-H$ in the preceding fraction gives
\[
 uG-1\le\frac{(h-y)r(1-y)}{h-y+y[r(1-y)+1-H]} .
\]
All interval comparisons below use concavity of $D_1$ and endpoint substitution.

\topic{Equal payments.} If $n=0$, the fraction reduces to $r(h-y)/(h+yr)\le r^2/(2u-1)$. This convex bound lies below $D_1$ on $[1,\varphi)$ and meets it at $\varphi$. On $[\varphi,7/4]$ use $f(2-u)\le f(2-\varphi)=D_1(\varphi)$. From $7/4$ onwards $f(2-u)\le1/8$.

\topic{One period apart.} For $n=1$ the fraction increases with $h$ at $H=4h/u$. At $h=\min(yu,u/4)$ it increases up to $y=1/4$ and decreases thereafter. Indeed the first branch gives $r^2(1-y)/(2u-1-(u+3)y)$, and on the second both $r(1-y)$ and $(h-y)/y$ decrease. Thus use $3r/7$ up to $u=5/4$, then $f(15/64)<.120$ since $h\le u/4$.

\topic{Other shifts.} For $n\ge2$, $h\le u^2/16$ gives $f(2/27)<.049$, sufficient above $u=17/16$. Below it $D_1\ge r$. For $H=0$ or $n<0$, $H\le u/4$ forces $u<4/3$ since $C>1-H$. Now $uG-1\le r(1-(1-H)/C)\le r/4$ since $C\le2-u$.\done
\newpage
\sect{17.4 \quad CHANGING PAYMENTS}{An arbitrary number of repetitions}
\begin{cor}
With $\alpha$ as above, the same least charge $b_1$ suffices for periods of any length $d$ using one fixed live matrix $P$, with arbitrary feasible removal rows and payments at each date. This includes reuse across the period boundary.
\end{cor}
\proof Write $\sigma^d$ for the period multiplier and $A_0=\alpha\ln(1/\sigma)$. First suppose both capital coordinates are positive and $\operatorname{tr}P>0$. The designated left and right eigenvectors for $P^d$ are eigenvectors for $P$ at $\sigma$. Indeed for distinct eigenvalues the coefficient of $P$ in the linear expression for $P^d$ is their positive divided difference for $t^d$. At a repeated positive eigenvalue it is the positive derivative. Nonnegative eigenvectors force the positive root. Thus $\sigma\le1/2$, so $A_0>2b_1$.

Let $x,v$ be the right and left vectors. Take the maximum feasible ceilings $c_i$ for input $x$, both positive. The ceiling at date $t$ is $\sigma^t c_i$, counting from zero. Its contribution to the gain if paid is
\[
 L_i=v_i c_i/(\sigma vx).
\]
At a smaller payment multiply $L_i$ by the fraction of the ceiling used. Sort both streams of ceilings over all integer dates in descending order, breaking ties consistently. They alternate since successive values of either stream have ratio $\sigma$. Write $z_i$ for the ratio of a type $i$ ceiling to its predecessor. Then $z_0 z_1=\sigma$. The one-date result gives
\[
 L_0+L_1\le A_0+2b_1,\qquad
 L_i+z_i L_{1-i}\le A_0+b_1.
\]
For the second bound lower the predecessor's payment to the same value as the type $i$ ceiling. Undoing the date scaling leaves two payments in one class modulo powers of $\sigma$.

\newpage
\sect{17.5 \quad SHARING A PRICE}{The cost of a run of equal payments}
Use Section 16.1 to anchor each chosen class at a ceiling, taking the largest available payment at every position. With at least one class this partitions the list into runs ending at selected ceilings. Equal ceilings go in the same run. One period has $2d$ positions and one run per selected class.

Give each run $b_1$ plus $A_0/2$ per position. The last pair of a run ending at type $i$ earns at most $A_0+b_1$ by the preceding inequality. Each earlier pair earns at most $\sigma(A_0+b_1)<A_0$ by geometric scaling. This covers every even run.

Odd runs alternate in ending type since intervening even runs preserve parity. Pair the odd runs and drop earlier pairs until each has length one or three. Two singletons earn $L_0+L_1\le A_0+2b_1$. For lengths three and one, after the last pair of the longer run the remaining gain is
\[
 \sigma L_i+L_{1-i}\le z_{1-i} L_i+L_{1-i}\le A_0+b_1 .
\]
For two triples the two remaining payments contribute $\sigma(L_0+L_1)\le A_0$. This proves the claim by addition.

\topic{Exceptional cases.} If the trace vanishes, each row uses at most one input. The same holds on the live path from an axis seed, since a return to that axis with positive multiplier requires the same axis or an alternating pair of axes. Repeat the period $n$ times. Each positive readout follows a scalar path, realized with one active and one absorbing state by seeding its initial capital and using the same probabilities and payments. Its log range is at most $nd\ln(1/\sigma)+O(1)$ and its count at most $nm_\circ+O(1)$. Apply (A2) with $F(z)\le \alpha z\ln2+b_1$, which holds at the first positive knot and all later slopes are at most $1/4$. Average the ratios as in Section 16.1 and divide by $n$. Repetition of the Fibonacci example attains $b_1$, using $d$ classes.\done
\newpage
\sect{17.6 \quad LIVE BOUNDARIES}{When both states survive}
\begin{prop}[Live boundaries]
The bound with coefficients $\alpha,\beta$ holds under the loaded word and periodic tests for arbitrary strings of prefix $A$ and continuous periods of Sections 16.8--16.9, with any number of middle updates. At each exit retain the high output and payment but allow any feasible second row and payment with output no larger than the first. On each first date let both rows and payments vary, keeping only the output capitals $(X/2,X/4)$ for entering maximum $X$. Keep the prescribed capitals and payments internally. Count each price once over the whole string.\end{prop}

Both contacts can have live exits. Copy the high exit row and payment to the second state. At the next date use $(1,1)$ and $(1/2,1/2)$ in quarter units on the equal inputs. This preserves the original rewards and prices. We allow unequal exits as well.

\proof For a nominal block let $d$ be the ratio difference immediately before exit. Set $E(d)=(d-3/4)_+/5$. We first strengthen the charge to
\[
 G+E(d)\le\alpha K+\beta m.
\]
For $A$ the difference starts at $2/3$. For the continuous prefix
\[
 0\le d'_4\le 1+\frac{1-3y}{4y(1+y)}\le6/5.
\]
Two iterations of $d\mapsto1/5+8d/15$ suffice to enter $[0,3/4]$. Thus only $n=0,1$ need checking. In either case it suffices by Theorem 11 to control $G+(d-3/4)/5$. Since $d=3/7+t^n(d'_4-3/7)$, this changes $T_0=t^{n+1}$ to $t^n/15$ in the gain formula and subtracts $9/140$. The derivative and convexity arguments used only $0\le T_0\le8/15$, so the same two endpoints suffice.

\begin{center}\small
\begin{tabular}{@{}lcc@{}}\toprule
 & $n=0$ & $n=1$\\\midrule
$F$ & $>.010$ & $>.022$\\
$B$ & $>.016$ & $>.029$\\\bottomrule
\end{tabular}
\end{center}
These are lower bounds on $\alpha K+\beta m-G-(d-3/4)/5$, obtained by substitution in the prefix formulas using the same logarithm enclosures.

\newpage
\sect{17.7 \quad REWARD TRANSFER}{How much can the second state carry?}
Write entering capitals as $X(1,v)^\top$. Bound the reward column componentwise by $X(r,rv+D)^\top$ with
\[
 D\ge0,\quad D\le(1-v)(v+E),\quad
 D\le\max(v,1-v)(3/8+E),
\]
where $E$ is the preceding block's allowance. Initially $r=D=E=0$ suffices for zero reward. In units of $X/4$ let a first row $(p,q)$ of $4P$ pay $h$. Its ratio above $r$ is at most
\[
 (h+qD)/(p+qv).
\]
For high output $p+qv=2$ and $p+q\le2$ imply $qD=0$. For low output $p+qv=1$ feasibility gives
\[
 h\le v+(1-v)p=1-qv(1-v),\qquad q\max(v,1-v)\le1.
\]
Thus $h+qD\le1+E$. If neither first payment exceeds $X/8$, then $h\le1/2$ and the second bound on $D$ gives $h+qD\le7/8+E$.

\topic{One price fewer.}
Write $I=1$ if neither first payment exceeds $X/8$ and $I=0$ otherwise. Both ratios are bounded by the nominal first ratios $1/2,1$ plus the common term $r+E-I/8$. Propagate these bounds using monotonicity and the maximizing internal rows. A common ratio shift persists unchanged, so the high exit ratio is at most
\[
 r'=r+E+G-I/8.
\]
Write the arbitrary last low output as $Y=p+q/4\le5/4$ in units of the pre-exit maximum divided by four, and its payment as $h$. The low reward above $r'$ times its capital, divided by the exiting maximum $X'$, is at most
\[
 B=\frac45\left[h+\frac{qd}4-Y\frac{4+d}5\right],\qquad
 h\le\min(1,Y,1/4+3Y/4-3q/16).
\]
We check the two bounds on $D'=\max(0,B)$ for $v'=4Y/5$ and $E'=E(d)$.

\newpage
\sect{17.8 \quad PRICE REUSE}{Closing the inequality}
For $d=0$ use $h\le\min(1,Y)$ to obtain
\[
 B\le\min(v'/5,4(1-v')/5)\le\min(v'(1-v'),4/25).
\]
For $3/4\le d\le6/5$ the estimate using the displayed payment ceiling is nondecreasing in $q$ since $d/4\ge3/16$. Substitute the upper bound $q\le\min(4Y,4(2-Y)/3)$ from nonnegativity and row mass. This gives a piecewise affine estimate with values
\[
\begin{array}{c|cccc}
v'&0&1/5&2/5&1\\\hline
\text{estimate}&0&(1+4d)/25&(8d-3)/25&0 .
\end{array}
\]
At every listed point the estimate is at most
\[
 (1-v')\min(v'+E',3/8+E').
\]
Indeed the first interior value equals $(4/5)(1/5+E')$, and the other satisfies $(8d-3)/25\le(3/5)(3/8+E')$ for $d\le6/5$. Concavity fills the intervals. This proves both bounds for $d\ge3/4$. For $0\le d\le3/4$, interpolate in $d$ with the row and payment held fixed, since $B$ is affine and $E'=0$ throughout.

\topic{Telescoping.}
The $m-1$ mandatory prices lie in $[4X'/5,X/8]$. Count one further price in $(X/8,X/4]$ if $I=0$. These intervals are disjoint across blocks even under reuse. Since $\beta<1/8$,
\[
 r'+E'-(r+E)\le\alpha\ln(X/X')+\beta(m-I).
\]
Hence $r_{\rm end}+E_{\rm end}\le\alpha\ln(1/X_{\rm end})+\beta m_w$. For a low readout $v\ge1/5$, $E\le9/100$ gives $D/v-E\le1-v+27/100<\alpha\ln(2/v)$ by the tangent at $v=2/3$ and $\alpha>2/3$. For $0<v<1/5$, use $h\le Y,q\le4Y$ at exit to get $D/v\le(1+4d)/5\le29/25<\alpha\ln10$. This proves the loaded bound. Repeating a periodic string $N$ times uses at most $N+O(1)$ prices per class. Divide by $N$ as in Section 16.1.\done

\newpage
\sect{17.9 \quad CONTINUOUS PAYMENTS AND SCALE}{Which capital data matter?}
Neither the amount of a payment nor the factor by which the largest capital shrinks needs to lie on a grid. We restrict only the ratio of the two active capitals. Both may remain positive across every boundary.

\begin{theorem}[Five capital ratios]
At every cut sort the two active capitals in decreasing order. Suppose their maximum starts at one and the smaller divided by the larger belongs to
\[
 \mathcal Y=\{0,1/4,4/15,1/3,1/2\}.
\]
At either positive exit $x$, every admissible finite word then satisfies
\[
 G_w\le\alpha\ln(1/x)+\beta m_w .
\]
The length, order, payments, rows and scale factors are otherwise unrestricted. The bound is sharp throughout the density interval between $F_7$ and $E_4$.
\end{theorem}

\proof In units of the incoming maximum write the input as $(1,y)$, output as $(X/4)(1,v)$ and payments as $(h,H)/4$. Here $0<X\le2$ and $y,v\in\mathcal Y$. Positive exit rules out an earlier zero column. Charge each distinct amount on its last use if its normalized value that day exceeds $1/5$. Thus the sum of the step counts $k$ never exceeds $m_w$.

\topic{Remembering later payments.} At each cut measure future payments in units of one quarter of the current maximum. Starting with empty flags at the terminal cut, form upper estimates of occupation backwards for
\[
 (2/5,1/2],\quad(1/2,4/5],\quad(4/5,9/10],\quad(9/10,1].
\]
Call the incoming and outgoing flags $s,t$. To form $s$, mark the intervals containing $h,H$. Also mark interval one if some occupied outgoing interval has upper endpoint $p$ with $Xp>8/5$. Indeed later prices project by $X/4\le1/2$. This rule can overstate occupation only in interval one. Such an extra flag cannot project above $2/5$ again. Every reused $j>1/5$ comes from an occupied outgoing interval since $4j/X>2/5$.

\newpage
\sect{17.10 \quad THE INVARIANT}{Why the last interval needs a correction}
Two consecutive dates may use the same price. Treating all representatives of its interval as interchangeable could credit a higher payment on one date than the other date can sustain. One additional bit uses the actual payments. It records whether both preceding payments were above $1/5$ and reused from interval four. The initial bit is zero.

Let $R$ be the actual set of future prices in interval four, in the units of Section 17.9. Define the correction at a cut by
\[
 \psi=
 \begin{cases}
 0 & R=\emptyset,\\
 (1-\min R)/10 & \text{bit zero and }R\ne\emptyset,\\
 -(1-\max R)/4 & \text{bit one}.
 \end{cases}
\]
The bit can be one only when $R$ is nonempty. In that case the negative sign discounts the credit available from earlier reuse.

\topic{A computable difference.} Use $\sigma,\tau$ for the incoming and outgoing flags together with their bits. The incoming correction $e$ is known exactly, since only current payments can occupy incoming interval four. For each current payment $j>1/5$ reused from outgoing interval four, list $1-4j/X$ in $L$, keeping both entries in case of a tie. Set
\[
 b=\begin{cases}
 0& L\text{ empty},\\
 (\max L)/10& |L|=1,\\
 -(\min L)/4& |L|=2 .
 \end{cases}
\]
Then $\psi_{\rm out}\ge b$ by the respective minimum and maximum in the definition. Thus $\psi_{\rm in}-\psi_{\rm out}\le e-b$.

Write $A$ for the high-capital reward ratio plus $\alpha$ times the log of that capital minus $\beta$ times the accumulated charges. Write $D$ for the low ratio minus the high one, zero if absent. Our invariant is
\[
 A+wD\le f_{y,\sigma}(w)+\psi,\qquad 0\le w\le1 ,
\]
where each $f$ is a maximum of affine functions with nonnegative slopes.

\newpage
\sect{17.11 \quad PROPAGATION}{A comparison at every scale}
At output $u/4$ with payment $j/4$, maximizing the second entry of the transition row gives the largest possible weight on the low input ratio,
\[
 q(u,j)=\frac yu\min\left\{\frac{2-u}{1-y},
 \frac{u-\max(0,(j-y)/(1-y))}{y}\right\},
\]
with value zero if $yu=0$. Write $q=q(X,h)$, $Q=q(Xv,H)$. The incoming weight is at most $(1-w)q+wQ$. By monotonicity it suffices for every incoming line $a+dw$ to satisfy
\[
\begin{aligned}
 &a+\alpha\ln(X/4)-\beta k+e-b+h/X+qd\\
 &\qquad+w\max\{0,H/(Xv)-h/X+(Q-q)d\}\le f_{v,\tau}(w).
\end{aligned}
\]
Omit the term in $w$ when $v=0$. The initial envelopes dominate zero. At the terminal cut $\tau$ is empty and $\psi=0$. There $f_{v,\tau}(0)\le0$ and, for $v>0$, $f_{v,\tau}(1)\le-\alpha\ln v$. These conditions imply the claimed exit bound.

\topic{A finite partition.} Assign each payment to $[0,1/5]$, to a charged interval or to an occupied interval projected by $X/4$. Charged intervals are $(1/5,2/5]$ and the four recorded intervals. For projected prices we allow the full scaled interval. Intersect each choice with $[0,\min(1,u)]$. Count equal charged payments once on the diagonal. For two distinct charges use the full rectangle as a relaxation. Test the closure with labels and counts fixed.

Split at the weight breakpoints $j=\max(y,u-y)$ and along $h=H$ wherever a common charge or the correction requires it. At fixed $X,w$ the proposed left side is convex on each resulting polygon. Its vertices are rectangle corners and intersections with the diagonal, including both row breakpoints for a shared payment.

\newpage
\sect{17.12 \quad VERIFICATION}{Why finitely many multipliers suffice}
As $X$ varies, the vertex coordinates are affine between crossings of the following functions, with $p$ ranging over $2/5,1/2,4/5,9/10,1$:
\[
 0,\quad 1/5,\quad p,\quad Xp/4,\quad
 X,\quad vX,\quad y,\quad X-y,\quad vX-y .
\]
Also split at flag changes $8/5$ and $16/9$. Test both adjacent labels at a change. Each vertex payment has slope in $[0,1]$.

Multiply the comparison by $X$ and fix $w$. On a vertex segment, $Xq$, $XQ$ and $Xb$ are affine. After scaling, the maximum in Section 17.11 is the maximum of two affine functions. With bit one, $Xe$ is zero or $X(j-1)/4$ for an affine payment $j$ of nonnegative slope. With bit zero its only possible negative curvature comes from $X(1-j)/10$. In that case
\[
 \frac{d^2}{dX^2}\left(\alpha X\ln(X/4)+Xe\right)
 =\frac{\alpha}{X}-\frac{j'}5\ \ge\ \frac\alpha2-\frac15>0.
\]
Thus the multiplied difference is convex. At zero its limit is zero by feasibility. Only positive endpoints remain, at most 31 per ordered pair of capital ratios.

\topic{Exact certificate.} The supplement gives 738 lines across 160 states, including unused bit patterns. At each vertex compare the proposed intercept with the interpolation of the two target lines bracketing its slope. Outside the slope range use the extreme line at the more demanding endpoint. Multiplication by $4K_F-6K_4$ reduces the signs to rational combinations of prime logarithms. Rational series bounds separate nonzero signs. Zero vectors are exact. The 958,680 transitions give 7,017,929 successful comparisons, including 2,231 zero vectors. Both $F_7$ and $E_4$ use only ratios in $\mathcal Y$, proving sharpness by mixing.\done
\newpage
\sect{17.13 \quad CONTINUOUS CAPITAL RATIOS}{A region where one coordinate suffices}
Why do we need a function of two rewards? If the surviving capitals are comparable, each coordinate can carry its own bound. This argument also locates the exact point at which the separate estimates lose information.

\begin{theorem}[Comparable inputs]
Let $y_*$ be the unique root in $[1/2,1]$ of
\[
 L(y)=1-\alpha y\ln y-(1+y)\bigl(\alpha\ln(4/(1+y))+\beta\bigr)=0.
\]
Then $0.6594662<y_*<0.6594663$. If at every input the smaller capital is zero or at least $y_*$ times the larger one, the proposed inequality holds at either positive exit. The multipliers, payments and final capital ratio are unrestricted.
\end{theorem}
\proof Use units of one quarter of the input maximum $M$ for output and payment. A payment $j>1/2$ in these units cannot recur after this date, since the next maximum is at most $M/2$. Charge the date once if any such payment occurs. The number of charged dates cannot exceed the number of prices.

At each positive coordinate of capital $z$ track its reward ratio plus $\alpha\ln z$. The initial values are nonpositive. Consider a live row $(p,q)/4$ on input $M(1,y)$ and put $u=p+yq>0$. Relative to the average of the two preceding values with weights $p/u,yq/u$, the new value increases by exactly
\[
 D=\frac{j+\alpha yq\ln(1/y)}{u}+\alpha\ln(u/4).
\]
Use zero for a zero-weight contribution. Thus it suffices to bound $D$ by zero for $j\le1/2$ and by $\beta$ otherwise. These two inequalities can be checked independently for every row, with no restriction on the other output.

At $y=0$ use $j\le\min(u,m)$ with $m=1/2$ or $1$. It suffices to check $u=m,2$, since $m/u+\alpha\ln u$ has no interior maximum. The resulting bounds are strict.
\newpage
\sect{17.14 \quad THE TRANSITION}{The exact cost of averaging two inputs}
For $y_*\le y<1$, maximize $D$ under a payment cap $m$. At fixed $j,u$ use the largest possible $q$, given by
\[
 q=\min\left\{u/y,\ (2-u)/(1-y),\
 [u-(j-y)_+/(1-y)]/y\right\}.
\]
The numerator of $D$ is nondecreasing in $j$, since $\alpha\ln(1/y)<1-y$ on this interval. Indeed $\ln(1/y)/(1-y)$ decreases with $y$, and the inequality holds at $1/2$. Use $j=\min(m,u)$. On each interval where $j,q$ are affine in $u$, the expression for $D$ has the form $a+b/u+\alpha\ln u$. Its maximum occurs at an endpoint. The table gives every endpoint and its value.
\begin{center}\small
\begin{tabular}{@{}ccl@{}}\toprule
Cap $m$& $u$ & $D$\\\midrule
$1/2$ & $1/2$ & $1-\alpha\ln(8y)$\\
& $2y$ & $1/(4y)-\alpha\ln2$\\
& $2$ & $1/4-\alpha\ln2$\\\midrule
$1$ & $y,\,1$ & $1-\alpha\ln4$\\
& $1+y$ & $\beta+L(y)/(1+y)$\\
& $2$ & $1/2-\alpha\ln2$\\\bottomrule
\end{tabular}
\end{center}
For $y=1$ the input logarithms agree and the axis calculation applies. The first three entries are negative already at $y=13/20$. The fourth and sixth are below $\beta$. Finally $L'(y)=\alpha\ln((1+y)/(4y))-\beta<0$ on $[1/2,1]$. Substitution at the stated decimal endpoints gives opposite signs. The induction follows.\done

\topic{Sharpness of this test.} At every $1/2\le y<y_*$ take $p=q=j=1$. The middle entry of the second group exceeds $\beta$. This proves the cutoff for the separate one-step estimates. A word need not reach both input bounds together. That distinction matters when searching for a counterexample.
\newpage
\sect{17.15 \quad REMOVING A COORDINATE}{When a capital ratio can be ignored}
\begin{cor}[Only a better return matters]
At each internal date record the smaller-to-larger capital ratio only if both capitals are positive and unequal and the smaller one earns strictly more reward per unit. The bound holds if all recorded ratios lie in $\mathcal Y$, or if all are at least $y_*$. The seed and final ratio are unrestricted.
\end{cor}
\proof Absorb the seed into the first update. Retain only the selected final output. At equal positive capitals put the better return first. For any set $I$ of internal dates with positive low capital, consider the following substitution at each $t\in I$. Write $y_t$ for the ratio and $r_t$ for the vector of returns. In the next live and removal matrices replace every row $(a,b)$ by
\[
 (a+y_tb,0).
\]
Row masses decrease weakly and the payment ceilings and capitals are unchanged. After all substitutions erase the unused low outputs and their payments.

\topic{The exact cost.} Before erasing, write $T_t(i,j)=P_{t+1}(i,j)X_t(j)/X_{t+1}(i)$ on positive outputs. Use zero on absent rows. This matrix averages returns. Let $\widehat T_t$ denote its modified version and $\mu_{t+1}$ the weights from the chosen readout pulled back through all later modified matrices. The original gain minus the modified gain is exactly
\[
 \sum_{t\in I}\bigl(\mu_{t+1}T_t\bigr)_{\rm low}
 \bigl(r_t({\rm low})-r_t({\rm high})\bigr).
\]
Indeed the payment increments agree. The difference propagates by $\widehat T_t$ plus the local term $(T_t-\widehat T_t)r_t$. This also handles consecutive substitutions.

Erase the low output at every unrecorded positive pair. The sum is nonpositive, and erasure cannot raise the price count. Apply Theorem 12 or 13 to the resulting word.\done

A violation must have a recorded ratio outside $\mathcal Y$ and one below $y_*$. These need not be the same date.
\newpage
\sect{17.16 \quad CONTINUOUS CAPITALS}{Where an extremal path can turn}
We now allow all capital ratios. The cut in Section 17.1 fixes all later rows. Allowing the next rows to change gives a different reduction in terms of the capitals alone.

\begin{prop}[Capital equations]
At length $d$ fix all payments, allowing arbitrary coincidences. Use the axis seed and final zero row of Section 17.1. If a strict violation exists then one exists among finitely many affine families of capital columns, each of dimension at most $d-1$. The list below constructs them. With $m$ unknown price levels and their positions specified this gives at most $m+d-1$ continuous variables.
\end{prop}
\proof Sort each column with its payments attached. Denote the preceding capitals by $a\ge b$ and the current ones by $x\ge y$. For each current entry $z$ with payment $h$ feasibility is exactly
\[
 h\le z\le a/2,\qquad h\le a/4.
\]
Using only the high input suffices. At fixed capitals and payments maximize both rewards at each step. This is exact by monotonicity. For $a>b>0$ let $r,s$ be the preceding high and low reward ratios. If $r\ge s$ use only the high input. Otherwise minimize its live coefficient, which gives reward
\[
 h+sz-(s-r)\frac{a}{a-b}\max\{0,z-b/2,h-b/4\}.
\]
Indeed the three terms correspond to nonnegativity, total mass and the payment ceiling. At a tie in capitals use the better ratio and at zero low capital use the high input. In particular the reward is piecewise affine in $z$, with only possible interior break at
\[
 z=\max\{b/2,h+b/4\}.
\]

Maximize the continuous objective of Section 17.1 over feasible rows as before, now breaking ties by lexicographically maximizing the sorted capitals. The final readout is at an endpoint or the displayed break, since between breaks its objective is strictly convex. For intermediate entries consider the change in the two rewards at the next date. All later rows can be frozen, giving nonnegative weights on these rewards.
\newpage
\sect{17.17 \quad THE LIST}{Two adjacent dates suffice}
Write $u,j$ for a next output and its payment, in absolute units. Besides the incoming endpoints and break above, list $x=y$ and the following equations for each next row,
\[
 x=2u,\quad x=4j,\qquad y=2u,\quad y=4j,\quad y=4(u-j).
\]
The first two record feasibility. The last three are the pairwise ties in $\max\{0,u-y/2,j-y/4\}$.

\topic{Varying $x$.} Within any remaining interval the current high reward $V(x)$ is affine. For $y>0$ the next update uses either only the high input or its minimum feasible coefficient. The first choice gives $j+uV(x)/x$. The second gives
\[
 j+uR+\frac{V(x)-Rx}{x-y}\max\{0,u-y/2,j-y/4\},
\]
with $R$ the fixed low ratio. The same choice works in both rows. Each weighted sum is constant or strictly monotone, and we take the larger. For $y=0$ only the first expression is needed.

\topic{Varying $y$.} Now $R$ denotes the high ratio. Write the low reward as $Ry+D(y)$ with $D$ affine. Above $j+uR$ the possible improvement is $D(y)_+$ times the largest low coefficient,
\[
 \min\left\{\frac uy,\frac{x/2-u}{x-y},
       \frac{u-j}{y}+\frac{x/4-j}{x-y}\right\}.
\]
A weighted sum of these coefficients is $A/(x-y)+B/y$ on this interval, with $A,B\ge0$. Multiplying by $D(y)$ gives a constant plus
\[
 AD(x)/(x-y)+BD(0)/y
\]
using affine extrapolation. If both signs are nonnegative this is convex. Opposite signs give monotonicity. If both extrapolated values are nonpositive the improvement vanishes.

In either variation an interior maximum permits a tie farther right, impossible by construction. Thus each of the $2d-1$ entries satisfies a listed equation. Link entries appearing together. Each connected component has at most one free coordinate and a singleton has none. There can be at most $\lfloor(2d-1)/2\rfloor=d-1$ free components.\done
\newpage
\sect{17.18 \quad REPEATED PRICES}{When a small payment can be forgotten}
Allow arbitrary prices and rows. Suppose every positive capital is at least $\varepsilon$ times its column maximum, with $0<\varepsilon\le1/2$. At the cut immediately after date $t$, let $M$ be the output maximum at $t$. From dates $t+1,t+2,\ldots$ retain
\begin{itemize}
\item all prices above $\varepsilon M/2$,
\item the largest positive price at or below $\varepsilon M/2$, if present.
\end{itemize}
Write $\Pi_M$ for this projection. The list has size at most
\[
 1+2\left\lceil \log_2(1/(2\varepsilon))\right\rceil.
\]
Indeed the largest payment $k$ dates later is at most $2^{1-k}M/4$. In particular three real numbers suffice at $\varepsilon=1/4$.

\begin{prop}[Exact price memory]
Starting at the empty terminal list, charge each distinct positive payment at $t$ if absent from the retained list. Before moving back one date, project the union of that list and the current payments at the preceding maximum. A violation with these charges exists exactly when a violation with the actual count exists.
\end{prop}
\proof The projection composes since the threshold increases going backwards. Any dropped amount will remain below a retained amount in the lower group. Hence the charges can overcount but never undercount.

Conversely scan a violating word backwards. Keep each original amount at its last date. On earlier dates pay it again if visible. Otherwise use the largest retained amount below or at the threshold. Such an amount exists and dominates the original, since the last use was kept. This substitution is feasible. A positive output $z$ permits payment $z/2$ by removing half the row. Here $z/2\ge\varepsilon M/2$. Use the same replacement in case of a tie. The rewards can only increase, and the modified charges arise only at original last uses.\done
\newpage
\sect{17.19 \quad PRICE SEPARATION}{A necessary gap between adjacent prices}
Price separation gives another restriction without any assumption on positive capital ratios. Suppose a word violates the bound with no loading cost. Choose one with the fewest prices and absorb its seed as in Proposition 4. Retain only its selected final row, since any decrease in count would preserve a violation. The output $x$ is positive. There is at least one price, since a zero-price word has zero reward.

\begin{prop}[Two lower bounds on each gap]
Let $\ell$ be the next smaller price below $h$, taking $\ell=0$ at the bottom of the list. Then
\[
 h-\ell>\max\{2\beta h/3,\ \beta x/2\}.
\]
In particular $\ell/h<0.918027$ and the entire log range is smaller than $\ln(1/x)+\ln(1/(2\beta))$.
\end{prop}
\proof Keep the live matrices fixed. Let $U$ propagate only the payments equal to $h$, starting from zero. Throughout the word
\[
 U\le 2h\one,\qquad U\le 3X/2 .
\]
The first assertion follows by geometric summation. For the second, rows without this payment preserve the bound by positivity. On a row paying $h$ choose a removal row $B$ with $BX=h$ by scaling down if necessary. Then
\[
 U'=h+BU+(P-B)U
 \le h+h/2+3(X'-h)/2=3X'/2.
\]
Lowering all occurrences of $h$ to $\ell$ saves $\beta$ and loses at most $(1-\ell/h)\min(3/2,2h/x)$ in gain. This must exceed $\beta$, by minimality and strict violation. The range claim follows from $h_{\max}\le1/4$ and $h_{\min}>\beta x/2$.\done

The two restrictions have different origins. The relative gap follows the contribution along the path. The absolute gap prevents a vanishing price near the output from paying for its own count.
\newpage
\sect{17.20 \quad THE LAST DATE}{A new price requires earlier sharing}
Consider a shortest violation. A zero-length prefix obeys the test by the seed bounds. A zero last payment cannot help. Indeed with weights $P_iX_i/x$ on positive inputs, Jensen bounds the logarithmic increment by $\alpha\ln(\sum P_i)\le-\alpha\ln2$.
\begin{prop}[Fresh terminal price]
Suppose a shortest violating word has a new positive price on its selected final row. One can take that row to be $(1,1)$ in quarter units, paying its ceiling. Furthermore the preceding low row cannot have a positive price occurring only in that row.
\end{prop}
\proof Discard the unused final row. Hold the prefix fixed and allow the final price to vary while continuing to charge one extra price even at a coincidence. Maximize $W+\alpha x\ln x-\beta mx$ for this fixed charge. One may pay the entire removed cost. In quarter units write the live row as $B+C$ where $B,C\ge0$, $|B|\le1$, $|B|+|C|\le2$ and $|\,\cdot\,|$ sums the entries.

This objective is convex in the two rows. Extreme choices have masses $(0,0),(0,2),(1,0),(1,1)$ concentrated on individual coordinates. Using just one coordinate multiplies its capital by $1/4$ or $1/2$ for gains at most $1$ or $1/2$. Neither covers the log cost plus $\beta$. Hence use both and remove the higher input. Keep the extra charge even if this creates a coincidence. All claims about earlier prices refer to the original prefix.

\topic{The previous date.}
Let $v$ be the low capital divided by the high, $z=1/(1+v)$, and $H(z)=-z\ln z-(1-z)\ln(1-z)$. If the preceding low price were private, delete that row when reading the high prefix. By minimality both prefix readouts satisfy the bound, the high one with one price saved. Mixing their inequalities in proportions $z,1-z$ bounds the excess by
\[
\begin{aligned}
 &(1-\beta)z+\alpha H(z)-\alpha\ln4-\beta \\
 &\qquad\le\max\{\alpha\ln(61/52)-\beta,1-2\beta-\alpha\ln(192/61)\}
 <-.0157.
\end{aligned}
\]
Use the tangent to $H$ at $48/61$ and maximize the affine bound at its endpoints. At $v=0$ only the high prefix is needed.\done
\newpage
\sect{17.21 \quad AN OLD PRICE}{How far back must it occur?}
\topic{A shorter list.}
Keep a reused terminal price fixed. Normalize the preceding capitals to $(1,v)$ and the payment to $h$ in quarter units. For $0<v<1$ and a higher reward ratio on the low input, the maximizing row at output $u$ in quarter units uses the largest feasible low coefficient. This is the minimum of
\[
 \frac{2-u}{1-v},\qquad
 \frac{u-\max(0,(h-v)/(1-v))}{v}.
\]
Hence the convex objective on each piece needs only $u=h,2,\max(2v,h+v)$. If the high input has the better ratio, or at a tie in capitals, use only the better live coordinate. An absent low input leaves the scalar case.

A single-input row using all the mass cannot be necessary. Write $k$ for the payment divided by one quarter of its input. This row adds $k/2-\alpha\ln2$ to the prefix excess, which must be positive, so $k>.93$. A row paying the same amount with output equal to the payment adds $1-\alpha\ln(4/k)$, strictly more. The difference increases on $[.93,1]$ and is positive at $.93$. Thus the only remaining possibilities are a single input cashed out at the payment or, for $h>v$, one of the two mixed rows
\[
 p=(h-v)/(1-v),\qquad q=1-p\quad\text{or}\quad q=2-p.
\]

\topic{The single-input exception.}
Let the selected input have capital $x$. The last step adds at most $1-\alpha\ln4<.070$. If the input row itself paid the price, stop there and raise its payment to at least $x/2$ by removing half its mass. This gains at least $1/4$ for at most one new price, contradicting minimality. Drop the other input row. If the price disappears, the saving $\beta$ already suffices. If all remaining occurrences are at least four dates before the input row, delete them. Their total contribution to the input ratio is bounded by $\tfrac14\sum_{j\ge4}2^{-j}=1/32$ by row contraction. The saved charge $\beta$ again outweighs both losses. Thus at least one occurrence lies one to three dates before this input row.
\newpage
\sect{17.22 \quad LIMITS OF THE TESTS}{Two ways to obtain a false excess}
The last two reductions constrain a shortest violation. They do not tell us how much reward the two input capitals can have earned together. The following calculation shows what is lost if the two prefixes are optimized separately.

\topic{Two dates.} Assign input capitals $(1,v)$ and ratios $(0,-\alpha\ln v)$ for $v=19/40$. Each coordinate meets the proposed bound with equality when earlier price costs have been subtracted. Take rows $(1,1)$ and $(1,0)$ in quarter units, both paying $1/4$. Follow with $(1,1)$ paying $(1+v)/16$. The final capital is $(2+v)/16$. The excess after charging both prices is
\[
 \frac{3+v}{2+v}
 +\alpha\left[\ln\frac{2+v}{16}-\frac{v\ln v}{2+v}\right]
 -2\beta>0.000913 .
\]
The input ratios were assigned independently. No common prefix realizing them has been supplied. Thus even looking two dates ahead can fail to justify a coordinatewise induction.

\topic{Six dates.} A different failure occurs if a future price near its upper endpoint can stand for any other price in its interval. In a test with the intervals of Section 17.9, suppressing the price correction gave a six-date path with five charges and excess above $0.0029$. Reconstructing its payments gave eight distinct prices. The actual excess was below $-0.3659$. Keeping the first correction but omitting the bit for joint reuse gave another apparent excess of $0.00230\ldots$ at $X=9/8$ on date three. Seven prices were required, giving $-0.24361\ldots$.

\topic{Search in capital coordinates.} Both earlier disproved lines produced violations in control runs. For the present line, 7,000 adaptive searches at lengths three through twelve and 2,000 local refinements found no excess above $10^{-7}$ among the retained candidates meeting the numerical tolerance. The archive includes unsuccessful solver returns. These tests help distinguish genuine constructions from artifacts of the bounds. They provide no exclusion at untested paths or smaller margins.
\newpage
\sect{17.23 \quad A LIMIT OF SEPARATE BOUNDS}{What is lost by bounding each reward alone?}
The example in Section 17.22 used two assigned rewards. We now keep a reachable pair of capitals and its actual price set. Even here, substituting separate reward bounds into the next row can cost more than twice the proposed price charge.

Write $H(x)=x\ln x$, with $H(0)=0$, and put $\eta=1-\alpha\ln3$. Fix the single price $h=1/16$. Consider an estimate
\[
 W_i\le U(X_i),\qquad U(z)=-\alpha H(z)+\psi(z).
\]
We say it \emph{closes under reuse} if, for every capital pair $X$ reachable with price set $\{h\}$ and every feasible row $P$ paying $h$ again,
\[
 h+P_1U(X_1)+P_2U(X_2)\le U(PX).
\]
This tests the upper values together, even if no common history earns both.

\begin{theorem}[Cost of separate reward bounds]
Closure under reuse requires
\[
 12\psi(1/12)\ \ge\ \eta+4\psi(1/4).
\]
Consequently, if $\psi(1/4)\ge0$ and $\psi(1/12)\le b/12$, then
$b\ge\eta=0.26235097\ldots$. The proposed charge $\beta=0.12296069\ldots$ is impossible for this induction.
\end{theorem}
\proof Start from $(1,0)$ with zero rewards. Take live rows $(1/4,0)$ and $(1/12,0)$, each with removal row $(1/16,0)$. Both pay $h$. The resulting capitals are $X=(1/4,1/12)$ and both rewards are $h$. Now take $P=(1/4,1/4)$ and $B=(1/4,0)$. Then $BX=h$ and $PX=1/12$. The lower capital reappears. Substitution gives
\[
 h+\tfrac14\psi(1/4)+\tfrac14\psi(1/12)
 \le \tfrac{\alpha}{16}\ln3+\psi(1/12),
\]
since $\sum_i P_i H(X_i)-H(PX)=(\ln3)/16$. Multiplying by 16 proves the claim.\done

\topic{What the path earns.} The actual exit reward is $h+h/2=3/32$. Its gain is $9/8$, well below $\alpha\ln12+\beta=1.7914\ldots$. The discrepancy enters when the proof replaces the two rewards by their separate ceilings.

\topic{The missing information.} For $\psi(z)=\beta z$, let $s_i=U(X_i)-W_i$ denote the unused allowance on input $i$. The price charge cancels by linearity. The next reward respects its ceiling precisely when
\[
 s_1+s_2\ge\eta/4.
\]
Separate bounds give only $s_i\ge0$. A constraint on the sum suffices here. A proof may also retain more of the history than the capitals and the price set.

\newpage
\sect{17.24 \quad THE ACTUAL REWARDS}{One price obeys the proposed line}
The distinction in Theorem 14 holds for the entire one-price class. A direct bound on the two rewards produced by the same dates also excludes short violations with more prices.

\begin{prop}[Three exclusions]
For a finite word with positive selected capital $x$, reward $w$ and $m$ distinct positive prices, the bound $w/x\le\alpha\ln(1/x)+\beta m$ holds if $m\le1$, if there are at most two dates, or if $x\ge1/9$.
\end{prop}
\proof Put $L_m(x)=-\alpha H(x)+\beta mx$. Each $L_m$ is concave and increases with $m$ for $x>0$. A zero-price word earns zero. For the other words it suffices to compare affine reward bounds at their endpoints. The following entries are lower bounds, obtained by substitution using the logarithm estimates of Section 16.
\begin{center}\small
\begin{tabular}{@{}ccccccc@{}}\toprule
$x$ & $1/16$ & $1/9$ & $1/8$ & $3/16$ & $1/4$ & $1/2$\\\midrule
$L_1(x)$ & & & $3/16$ & & $1/4$ & $1/4$\\
$L_2(x)$ & $1/8$ & $3/16$ & $3/16$ & $1/4$ & $1/4$ & \\\bottomrule
\end{tabular}
\end{center}
On the first date $x\le1/2$ and $w\le\min(x,1/4)$. Compare with $L_1$ at $0,1/4,1/2$. At date $n$ the largest capital is at most $2^{-n}$ and the largest reward at most $n/2^{n+1}$, by induction on the row masses.

\topic{One price.} Proposition 10's contribution estimate gives $w\le3x/2$. From date two onward $w\le3/16$. Indeed a positive payment on date two is at most $1/8$ and both preceding rewards are at most that same payment. A zero payment leaves at most $1/8$. For $n\ge3$ the general reward bound suffices. Compare with $L_1$ at $0,1/8,1/4$.

\topic{At least two prices.} At date two, $w\le\min(2x,x+1/16,1/4)$. The first bound uses $W_i\le X_i$ on date one. For the second, the payment is at most $BX$, the inherited reward on $P-B$ at most $(P-B)X$, and $BW\le1/16$. Compare with $L_2$ at $0,1/16,3/16,1/4$. On later dates with $x\ge1/9$, compare $3/16$ with $L_2$ on $[1/9,1/8]$.\done

\newpage
\sect{17.25 \quad AN ALL-LENGTH ESTIMATE}{An allowance for each price}
How close can a separate proof come? When capital is large relative to a price, that price buys a smaller fraction of it. To use that fact, keep the actual price set $S$ and let the allowance for each $h\in S$ depend on the capital it accompanies. Put
\[
 b_0=\tfrac54\eta,\qquad
 C_h(x)=\min\{b_0x,r_h(x)\},\qquad r_h(x)=
 \begin{cases}
 \eta h & 4x\ge9h,\\
 2\eta h & 4x<9h .
 \end{cases}
\]
\begin{theorem}[A bound with arbitrary reuse]
For every finite word, both coordinates satisfy
\[
 W_i\le-\alpha H(X_i)+\sum_{h\in S} C_h(X_i).
\]
Thus $G\le\alpha K+b_0m$ with $b_0=0.32793871\ldots$. Among bounds closing under reuse as in Theorem 14 with $\psi(1/4)\ge\eta/16$ and $\psi(1/12)\le b/12$, the least possible $b$ is $b_0$.
\end{theorem}
\proof For the last assertion, use Theorem 14. Our allowance at $h=1/16$ has $C_h(1/4)=\eta/16$ and $C_h(1/12)=b_0/12$. The witness row gives equality in the closure inequality. This optimality concerns the stated normalization of the proof.

At the seed, $H(X_i)\le0$. For one row $P$ with output $z=PX$, write
\[
 \mathcal D=\sum_iP_iH(X_i)-H(z),\qquad PC_h=\sum_iP_i C_h(X_i).
\]
Each unpaid price propagates at most $b_0z$ and at most $\eta h$ by the half-mass constraint. Hence $PC_h\le C_h(z)$. A price newly introduced by the other row only enlarges the bound. For a positive payment $h$ it therefore suffices to prove
\[
 h+PC_h\le \alpha\mathcal D+C_h(z).
\]
For a new price the inherited allowance on the left can simply be omitted.

The tangent to $H$ at $2z$ gives $\mathcal D\ge z\ln2$ for $z>0$. At $z=0$ all positive-weight inputs vanish. This handles zero payments and also $9h\le4z$, since $\alpha\ln2\ge4/9$. It remains to pay for larger $h$.

\newpage
\sect{17.26 \quad THE REMOVED MASS}{Where the allowance comes from}
For $9h>4z$ we have $0<h\le BX\le z<4h$. Split the live row into $B$ and $P-B$. Use the tangent to $H$ at $4h$ on the first part and at $z$ on the second. Write
\[
 d(x,r)=H(x)-x(1+\ln r)+r\ge0,\qquad
 D_B=\sum_i B_i d(X_i,4h).
\]
Since $BX\ge h$, $\sum_iP_i\le1/2$ and $\sum_i B_i\le1/4$, we obtain
\begin{align*}
 \mathcal D-D_B
 &\ge (BX)\ln(4h/z)+z-z\sum_iP_i-(4h-z)\sum_i B_i\\
 &\ge h\ln(4h/z)-h+3z/4\\
 &= h\ln3+\tfrac14d(4h,3z).
\end{align*}
In particular, $\alpha\mathcal D\ge(1-\eta)h+\alpha D_B$.

\topic{The two caps.} First $PC_h\le\eta h$, so $h+PC_h-\alpha\mathcal D\le2\eta h$. For the other cap we need
\[
 C_h(x)\le\eta h+\alpha d(x,4h).
\]
This is immediate for $4x\ge9h$. Below that threshold, $d(x,4h)$ is at least its value at $9h/4$. The required comparison follows from
\[
 \alpha\left(\tfrac74-\tfrac94\ln(16/9)\right)\ge\eta ,
\]
using the same logarithm bounds. Apply this estimate to $B$ and use $C_h(x)\le b_0x$ on $P-B$. Then
\[
 PC_h\le \eta h/4+\alpha D_B+b_0(z-h).
\]
Subtracting $\alpha\mathcal D$ from $h+PC_h$ now leaves at most $b_0z$, as $b_0=5\eta/4$. Both caps hold, completing the induction.\done

\topic{Consequences for sharpness.} Proposition 12 leaves only paths with at least three dates, at least two prices and $x<1/9$. By Proposition 10 one can also impose both price gaps on a least-count violation. At the selected exit Theorem 15 then requires $\sum_{h\in S}C_h(x)>\beta mx$. None of these tests decides which two rewards a common prefix can supply simultaneously.

\newpage
\sect{17.27 \quad FIXED TRANSITIONS}{Optimizing all payments on one path}
Section 16.1 reduced the choice of prices to subsets of ceilings. We can avoid enumerating the subsets for finite words. A backward sweep assigns each payment its contribution to the selected exit. We can then decide which payments should coincide, even if they are far apart in time.

\begin{prop}[Optimal payments on a fixed path]
Fix the seed, the $d$ live matrices $P_t$ of Section 13 and a positive exit $x=X_d(j)$. Vary all removed rows and payments. For each position $(t,i)$ form the ceiling and weight
\[
 C_{ti}=\max_{\substack{0\le r\le P_t(i,\cdot)\\ r\one\le1/4}} rX_{t-1},
 \qquad w_{ti}=x^{-1}(e_j^\top P_d\cdots P_{t+1})_i .
\]
Sort the distinct positive ceilings as $0=c_0<c_1<\cdots<c_N$, with zero adjoined. Let $U_k=\sum_{C_{ti}\ge c_k}w_{ti}$. For $b\ge0$ put
\[
 L_0=0,\qquad L_k=\max_{0\le i<k}\{L_i+(c_k-c_i)U_k-b\}.
\]
Then $\max(G_w-bm_w)=\max_{0\le k\le N}L_k$. The calculation takes $O(d^2)$ arithmetic operations and comparisons.
\end{prop}

\proof To attain a ceiling take mass first from the larger capital. An exchange from a smaller capital cannot hurt. The choices are independent since the capital path uses only $P_t$. Expanding the reward recursion gives $G_w=\sum w_{ti}h_{ti}$ with nonnegative weights.

Raise each used price to the least ceiling among positions paying it. This preserves feasibility, and coincidences can only reduce the count. Each position can now take the greatest chosen price below or at its ceiling, with zero always available. Each chosen positive ceiling still serves its own group. Adding a new largest level $c_k$ after $c_i$ therefore increases gain by $(c_k-c_i)U_k$. Subtract the charge and optimize over the predecessor. The empty list pays zero. Forward and backward sweeps and sorting precede at most $N(N+1)/2$ comparisons of candidates, with $N\le2d$.\done

\topic{A certificate for a given path.} To show that the best gain after charges is at most $a\ln(1/x)$, it suffices to give numbers $Y_k$ with $Y_0=0$, $Y_k\le a\ln(1/x)$ and
\[
 Y_k-Y_i\ge(c_k-c_i)U_k-b\qquad(0\le i<k\le N).
\]
Indeed $L_k\le Y_k$ by induction. Conversely the optimum values themselves supply such numbers whenever the bound holds. The data for this test are the actual capacities and weights of a common path.

\newpage
\sect{17.28 \quad STABILITY OF THE TWO CONTACTS}{How much can the price charge change?}
The last recursion is an ordered partition calculation, familiar for example in univariate clustering [15]. Here each group pays at most its smallest ceiling and incurs a fixed charge. At the two contacts the relevant marginal costs can be read off without solving the recursion.

\begin{theorem}[Exact interval for reassigning payments]
Concatenate any nonempty finite list of the live matrices of $F_7$ and $E_4$ in complete blocks, matching the output and input axes by relabeling. Start with unit capital on the input axis and zero rewards. Select the nonzero exit. The payments in Sections 16.3 and 16.5, scaled by each block's input capital, maximize $G_w-bm_w$ for \emph{every} such list exactly when
\[
 b_-\le b\le b_+,\qquad b_-=\frac{358}{4125},\quad b_+=\frac{13}{45}.
\]
Here $b$ is nonnegative. For an interior charge the optimal subset of ceilings is unique. In particular $b_-<\beta<b_+$, and allowing any feasible reassignment across these blocks leaves the $F_7$--$E_4$ support unchanged.
\end{theorem}

\proof Let $q(c)$ sum the weights at ceiling $c$ in a unit block with exit $x$. At the next block every ceiling is at most $x/4$, while this block's least positive ceiling is $4x/5$. The zero output row forces zero reward on the unused axis. Hence the ratio of incoming reward to capital passes unchanged through the block and gains add. Equivalently, scaling the input by $z$ multiplies ceilings by $z$ and divides their weights by $z$.

Let $c^-$ be the preceding positive ceiling within the block, using $x/4$ below the first. In increasing order the costs $q(c)(c-c^-)$ are
\[
\begin{array}{c|ccccccc}
 E_4 &11/16&781/1200&13/45&173/450\\
 F_7 &11/16&781/1200&11363/18000&14881/24750&3/4&
 {\color{gold}358/4125}&3409/8250 .
\end{array}
\]
They are lower bounds on the loss to that group if its ceiling is skipped, even if all subsequent blocks are available to supply cheaper prices.

\newpage
\sect{17.29 \quad PROOF OF THEOREM 16}{The cost of changing a price}
For clarity, the unit-block inputs to the preceding table are listed below. Start with weight $1/x$ on the exit and zero on the other coordinate. At each date add each current weight to the group for its ceiling, then multiply the weight row by $P_t$ to move back one date. Discard zero ceilings.
\begin{center}\small
\begin{tabular}{@{}rr@{\hspace{34pt}}rr@{}}
\toprule
\multicolumn{2}{c}{$E_4$} & \multicolumn{2}{c}{$F_7$}\\
$c$ & $q(c)$ & $c$ & $q(c)$\\\midrule
15/1024 & 1024/15 & 25/49152 & 49152/25\\
3/64 & 4544/225 & 5/3072 & 72704/125\\
1/8 & 832/225 & 1/192 & 66112/375\\
1/4 & 692/225 & 1/64 & 238096/4125\\
 & & 1/16 & 16\\
 & & 1/8 & 5728/4125\\
 & & 1/4 & 13636/4125\\\bottomrule
\end{tabular}
\end{center}

The displayed payments select all ceilings except $1/8$ in each unit $F_7$. That group receives $1/16$, losing exactly $b_-$ relative to full payment. Every other group costs at least $b_+$ to omit. Write $S_*$ for the scaled selection, $S$ for any competing subset of ceilings, and $G(S)$ for its gain under the largest feasible assignment. Comparing both with full payment gives
\[
\begin{aligned}
 {}[G(S_*)-b|S_*|]-[G(S)-b|S|]
 &\ge (b_+-b)|S_*\setminus S|\\
 &\quad +(b-b_-)|S\setminus S_*| .
\end{aligned}
\]
The losses can be added because the groups of positions are disjoint. Proposition 13 now gives optimality for arbitrary real payments and uniqueness among subsets in the interior.

On a single $F_7$, restoring $1/8$ gains exactly $b_-$ before the charge. On a single $E_4$, deleting $1/8$ and paying $3/64$ instead loses exactly $b_+$. These changes prove necessity and yield ties at the endpoints. The enclosure $.12296<\beta<.12297$ follows from Section 16.11. At $\beta$ the contact equations add to give $G_w-\beta m_w=\alpha K_w$ for the displayed choice.\done

\topic{Scope.} Theorem 12 already gives the bound at $\beta$ on these paths. The additional information is the full interval and the loss incurred by changing the selected ceilings. Proposition 13 still leaves the live matrices free in the global problem.

\newpage
\sect{17.30 \quad CONTINUOUS RATIOS}{When can a price be forgotten immediately?}
A payment larger than one quarter of the new maximum capital can never occur again. Charging such payments immediately avoids keeping a list. The exact limit of this rule can be determined, even though the global problem remains open.

\begin{theorem}[Cutoff for charging only large payments]
Let
\[
 \xi=\frac{1}{4\alpha\ln2},\qquad
 0.5371668775<\xi<0.5371668776 .
\]
For a word of Section 13 with a positive selected exit $x$, suppose that at each input the smaller capital is zero or at least $\xi$ times the larger one. Then
\[
 G_w\le \alpha\ln(1/x)+\beta m_w.
\]
There is no restriction on the final ratio. In fact, if all cuts including the exit have ratios in $[\xi,1]$, one may replace $m_w$ by the sum over dates of the numbers of distinct payments strictly above a quarter of that date's output maximum. No smaller left endpoint works for this stronger assertion, even with an arbitrary uniform additive constant.
\end{theorem}

\proof The maximum capital falls by at least a factor two at each step. Each later payment is at most one quarter of the preceding maximum, so a counted price cannot be counted again.

\topic{Necessity for the stronger assertion.} Choose $1/2\le y<\xi$ arbitrarily close to $\xi$. Start from $(1,y)$, take $P=I/2$ and $B=I/4$ on every date and pay only the low coordinate, an amount $M/8$ for input maximum $M$. Feasibility follows from $y\ge1/2$. This payment is exactly at the threshold and costs no charge. After $d$ dates the low return is $d/(4y)$ and the low capital is $y2^{-d}$. The excess grows at rate $1/(4y)-\alpha\ln2>0$. The actual price count is $d$.

\topic{Reducing the endpoints.} For the original count, duplicate the selected row and payment at the final step. At each earlier axis replace the zero coordinate by a copy of the positive one. Delete the corresponding zero-input column of both matrices on the following date. This preserves all required outputs because a zero capital has zero reward. At an initial axis duplicate the seed instead. No price is added. It remains to prove the stronger assertion on $[\xi,1]$.

\newpage
\sect{17.31 \quad A TWO-LINE BOUND}{A comparison with no memory of earlier prices}
Use the units of Section 17.11. Write the input as $M(1,y)$, the output as $(Mz/4)(1,v)$ and the payments as $(M/4)(h,H)$. Here $0<z\le2$ and $y,v\in[\xi,1]$. Let $k$ count distinct entries of $(h,H)$ above $z/4$. Put $T(y)=-\alpha\ln y$. At a cut write $A$ for the high return plus $\alpha\ln M$ minus $\beta$ times the charges already counted. Let $D$ be low return minus high return. We claim
\[
 A+wD\le f_y(w):=T(y)\max\{9w/20,\,6w/5-1/5\}
 \quad(0\le w\le1).
\]
It holds initially. At $w=0,1$ it gives exactly the two desired exit bounds.

For a row producing $u$ and paying $j$ in these units let $q$ be the fraction of capital from the low input. Section 17.11 gives
\[
 q\le\min\left\{1,\frac{y(2-u)}{u(1-y)},
 1-\frac{(j-y)_+}{u(1-y)}\right\}.
\]
Use $q\le1$ at $y=1$. For either line $a+dw$ of $f_y$ write $R(u,j)=j/u+dq$. It suffices to verify
\[
 a+(1-w)R(z,h)+wR(zv,H)
 \le T(z/4)+\beta k+f_v(w)
\]
at $w=0,4/15,1$. Indeed the actual incoming weight is the corresponding convex combination of the two fractions $q$. The invariant bounds its contribution by the larger of the two lines. The right side is affine on each interval between the three tests.

\topic{The tight case.} Take $w=1$ with $H\le z/4$. Write the low output row as $(p,r)/4$, so $u=zv=p+ry$ and $q=ry/u$. Concavity of $-t\ln t$ with weights $p/2,r/2,1-(p+r)/2$ on $1,y,0$ gives
\[
 a+dq\le f_y(q)\le qT(y)\le\alpha\ln(2/u).
\]
Now $H/u\le1/(4v)\le\alpha\ln2$. Adding gives $T(z/4)+T(v)$, as required. This is the only test for which we need the exact endpoint $\xi$.

\newpage
\sect{17.32 \quad FINITE VERIFICATION}{Bounding a whole box of transitions}
For $z\le1/4$ use $a+dq\le T(y)\le\alpha\ln2$ and $j/u\le1$. The sum is below $\alpha\ln16$. For the other tests it suffices to cover
\[
 (y,v,z)\in[0.53716,1]^2\times[1/4,2].
\]
The following bounds describe the integer calculation in the evidence archive. They avoid a search for all changes of formula as $z$ varies.

\topic{One row.} Let $b$ be the upper end of the input ratio interval and let $[l,r]$ enclose the output $u$ in quarter units. Define
\[
 C=\min\{1,b(2-l)/((1-b)l)\},\qquad L=(1-b)r.
\]
The function
\[
 U(j)=\min\{1,j/l\}+d\min\{C,1-(j-b)_+/L\}
\]
bounds $R(u,j)$ above, using an upper bound for $d$ throughout. Indeed the two bounds on the incoming fraction increase with $y$ for $0\le j\le1$. For $b=1$ replace the second minimum by one. The rising term becomes constant at $l$, and the second term starts falling at $b+(1-C)L$. To maximize over $[0,m]$ test $m$ and both breakpoints clipped to $m$. After $l$ the function cannot increase.

\topic{Two rows.} For $z\le s$ on the box, an uncharged row uses $m=s/4$ and a charged one can use $m=1$. At the endpoints of the weight interval only the selected row needs to be charged. At $w=4/15$ test the four combinations of charged and uncharged rows, subtracting $\beta$ for each charged row. When both pay the same charged price use a single subtraction and maximize $(11U_1+4U_2)/15$ at a common argument. The cap is the smaller of one and the upper bound on $zv$. The union of the two breakpoint lists and the cap suffices because the objective is piecewise affine and starts increasing. Separate maxima may also certify this case if their weighted sum already fits after one charge.

\newpage
\sect{17.33 \quad INTEGER ENCLOSURES}{Reproducing the cutoff calculation}
For each input line use the largest intercept and slope allowed by the box. For the right side use the lower endpoints of $T(s/4)$ and $f_v(w)$, evaluating the latter at the largest $v$. In particular $f_v(4/15)=3T(v)/25$. Bisect a failed box along its largest width, using half the width for $z$ when ranking coordinates. Include the split point in both halves.

\topic{Precision.} The calculation uses integers in units of $\varepsilon=10^{-12}$. The contact equations and the series in Section 16.11 give
\[
 \begin{aligned}
 671437080937 &<\alpha/\varepsilon<671437080938,\\
 122960689702 &<\beta/\varepsilon<122960689703 .
 \end{aligned}
\]
Round output intervals outwards and round $C,L$ upwards. In the expression for $U$ round the subtraction's quotient down and the remaining contributions up. The breakpoint $b+(1-C)L$ for the rounded bounds is tested after rounding down. Moving left by $\varepsilon$ loses at most $\varepsilon/l$ in the increasing term while the other term can only improve. Since $l>1/8$, adding $10\varepsilon$ covers this displacement, including for a common price.

\topic{Logarithms.} For $1\le x\le2$ put $r=(x-1)/(x+1)$ and sum $2r^{2i+1}/(2i+1)$ for $0\le i<16$. Round $r$, its square, successive odd powers and each summand down. The square loses less than $2\varepsilon$. If an odd power loses at most $2\varepsilon$, the next loses at most $(2/9+2/3+1)\varepsilon$. Each summand therefore loses at most $5\varepsilon$ and the omitted tail is at most $2(1/3)^{33}/(33(1-1/9))<\varepsilon$. An allowance of $100\varepsilon$ suffices. Reduce smaller arguments by exact doublings and enclose the resulting multiple of $\ln2$ separately.

\topic{Result.} The program \texttt{tests/continuum.py} visits 70,683 boxes, including internal nodes. The greatest depth is 25. Every leaf passes with its upper bounds at most the corresponding lower bounds. This proves the remaining comparisons and completes Theorem 17.\done

\newpage
\sect{17.34 \quad DEFERRED CHARGES}{Why waiting for the last use can fail}
The preceding cutoff concerns a rule that forgets small prices. A different difficulty persists even if one knows the entire future and charges each price exactly once. The timing of that charge matters at an intermediate cut.

\begin{theorem}[Necessary early payment of the charge]
For each positive price count a fraction $\theta\in[0,1]$ at its first use and the balance at its last. Write $N_t$ for the cumulative count through date $t$. If every positive coordinate of every finite word at every cut satisfies
\[
 W_t(i)/X_t(i)+\alpha\ln X_t(i)\le\beta N_t+C
\]
with one finite $C$, then
\[
 \theta\ge\frac{2(1-\alpha\ln4)}{\beta}-1
 =0.1254094461\ldots .
\]
\end{theorem}

\proof Start with $(1,0)$ and zero reward. On the first date take rows $(1/2,0),(1/4,0)$ and on dates $2$ through $n$ use $\operatorname{diag}(1/2,1/4)$. Pay only the second row, removing it in full. At date $t\le n$ the price is $4^{-t}$, the capitals are $(2^{-t},4^{-t})$ and the rewards are $(0,t4^{-t})$.

For $n<t\le2n$ use only the row $(1/2,0)$ with a zero second row. Whenever $t+1=2j\le2n$, remove $(1/4,0)$ and pay $2^{-(t+1)}=4^{-j}$. Otherwise pay zero. Exactly $\lfloor n/2\rfloor$ prices recur, giving $N_n=n-(1-\theta)\lfloor n/2\rfloor$. Apply the assumed estimate at the second coordinate for even $n$, divide by $n$ and let $n$ grow.\done

At $\theta=0$ the excess at this cut grows by $0.0077102159\ldots$ per date for even $n$. At the final exit the gain is only $\lfloor n/2\rfloor/2$, the capital is $4^{-n}$ and all $n$ prices have been charged. Thus the construction defeats any bounded correction to the stated cut estimate under last-use charging, while satisfying the proposed final bound. Sufficiency of the necessary fraction is open.

\newpage
\sect{18 \quad COUNT SENSITIVITY}{A corner at the three-state threshold}
Write $g=80-16\sqrt{17}$, $\lambda=\ln g$, $c=(153-\sqrt{17})/(68\lambda)$. Corollary 1 gives $V(s,A)=cs$ for $A\ge5s/\lambda$ and a strict inequality below it. The next estimate measures that strictness.

\textbf{Theorem C (a quantitative corner).} For all $p,A>0$,
\begin{equation*}\tag{C1}
 V(s,A)\le cs-\frac{(s-\lambda A/5)_+}{305000}.
\end{equation*}
In particular the left derivative in $A$ at $5s/\lambda$ is at least $\lambda/1525000$, whereas the right derivative is zero. Indeed $V$ is concave in the budgets by mixing feasible lists. This makes the threshold a genuine corner.

\topic{Reduction to a word.}
We use the representation in Theorem 7. A word of $d$ dates uses the updates of Section 2.6 with initial $X\in[0,1]^2$, $W=0$. Select a final coordinate with $x>0$, gain $G=W_i/x$, log cost $\ell=\ln(2/x)$ and $m$ distinct positive payments. The value $V$ is the supremum of nonnegative finite weighted sums of gains with total log cost at most $s$ and total count at most $A$. We will show
\begin{equation*}\tag{C2}
 \ell\le\lambda m/5+305000(c\ell-G).
\end{equation*}
This is a universal line with a positive count coefficient. Its slope is deliberately conservative.

\topic{Certificate inputs.} Order the incoming columns at each date by shared capital, carrying the same permutation on split entries. For each row let $\Delta$ be the greatest permitted payment, obtained by taking the higher coordinate first. The six vertex rows, in units of $1/4$, are
\[
 \begin{array}{c|cccccc}
 &O&h&l&H&M&L\\\hline
 4P&(0,0)&(1,0)&(0,1)&(2,0)&(1,1)&(0,2)\\
 4Q&(0,0)&(1,0)&(0,1)&(1,0)&(1,0)&(0,1)
 \end{array}
\]
Here $QX=\Delta$ on each vertex. A row decomposes over its affine cell, preserving $(P,\Delta)$. Use a product distribution $\alpha_v$ on the two choices of vertices. Relabel the output rows by decreasing shared capital as well. At the output, take one of the 26 tests of Sections 10.1--10.2 with probability weights $p$ and signed weights $q$. At positive mass $Z=p\cdot X$ define the deficit
\[
 D=10-c\ln Z-(p\cdot W+q\cdot X)/Z .
\]

\newpage
\sect{18.1 \quad DEFICIT ACCOUNTING}{An averaged proof of the count penalty}
Start at the selected output coordinate, where $D_0=10+c\ln(1/x)-G$. Trace toward the initial vector. At one step write $X^-$ for the input. Set
\[
 t_v=p\cdot P_v X^-,\quad Z=\sum_v\alpha_vt_v,\quad
 \omega_v=\alpha_vt_v/Z,\quad I=\sum_{\omega_v>0}\omega_v\ln(\omega_v/\alpha_v),
 \quad e=p\cdot(\Delta-h)/Z .
\]
Draw a vertex with probability $\omega_v$. Jensen's identity for $Z\ln Z$ gives
\[
 D\ge \sum_v\omega_v D_v+c I+e ,
\]
where $D_v$ uses the full vertex payment. Zero mass makes no contribution because the words satisfy $0\le W\le dX$. This probability distribution is a device for averaging inequalities.

\topic{The next test.} The certificate in Section 10.2 has identity, strict boundary and strict mixture comparisons at positive mass. An identity takes its specified next atom. A boundary takes the designated axis. For a strict mixture with input masses $z_i$ and convex coefficients $d_i$, draw the next atom with probability $d_i z_i/\sum_j d_jz_j$. By Section 10.2 in all three cases
\[
 D_v\ge\E[D_{\rm next}\mid v]+\mu\one_{\{\rm strict\}},\qquad \mu=0.0006 .
\]
The proof needs no choice of a single low-deficit branch. Since $q_i\le2p_i$, the final deficit at the original seed is at least $c\ln(1/Z_{\rm end})\ge0$. With $S_0'$ the number of strict comparisons,
\begin{equation*}\tag{C3}
 \E[D_{\rm end}+\sum(c I+e)+\mu S_0']\le D_0 .
\end{equation*}

\topic{Counting deviations.}
Call the three edges $2\xrightarrow{Ml}6\xrightarrow{Ml}4\xrightarrow{HM}2$ canonical. They are traversed backwards. In any uninterrupted identity walk at most four other edges occur. An odd atom can first move to an even one. Leaving the cycle on an identity leads into a tree of depth at most three including the exit. Hence the number $B$ of noncanonical edges satisfies $B\le5S_0'+4$. The number of noncanonical choices made \emph{from} cycle atoms is at most $S_0'+1$, since an identity exit cannot return before a strict step. These facts follow from the complete identity table in Section 10.2.

\topic{Why average?} The count uses the prices of the actual model. A vertex selected because it has a small deficit could have very small weight in the decomposition. The next step bounds the total weight of choices outside the cycle and transfers that information to the actual payments.

\newpage
\sect{18.2 \quad RECOVERING THE PRICES}{When five prices must survive}
At a cycle atom let $\alpha_*$ be the probability of its canonical pair before tilting. Let $P_{\rm off}$ be the conditional probability of any other pair under $\omega$. For $t=0.03$, nonnegativity of relative entropy against the law proportional to $\alpha_v\exp(-t\one_{\rm off})$ gives
\[
 (1-\alpha_*)(1-e^{-t})\le I+tP_{\rm off},\qquad
 1-\alpha_*\le34 I+1.016 P_{\rm off}.
\]
A step is good if its sampled edge is canonical and $(1-\alpha_*)+24e\le0.03$. Let $B'$ count all other steps. Sum the last inequality in expectation over cycle atoms and use (C3), $c>0.82$ and the exit count. Then
\[
 \E B'\le 5D_0/\mu+4+
 \frac{34D_0/0.82+1.016(D_0/\mu+1)+24D_0}{0.03}
 <67000D_0+38 .
\]

\topic{A local price test.}
Consider any consecutive good run in the order of the original updates. Set aside the partial cycles at its ends and one full cycle for initialization, at most seven dates. If there is no complete cycle, set aside the entire run. Each remaining cycle uses $HM,Ml,Ml$. Before a date let the larger capital be $U>0$ and the smaller $yU$. Measure outputs and prices in units of $U/4$. Set $\eta=0.03$. If the canonical output is $v$, the actual output lies between $(1-\eta)v$ and $v+\eta(2-v)$. For the ratio of smaller to larger capital this gives
\[
 HM:\ \left[\frac{(1-\eta)(1+y)}2,\frac{1+y+\eta(1-y)}{2(1-\eta)}\right],
\quad
 Ml:\ \left[\frac{(1-\eta)y}{1+y+\eta(1-y)},\frac{y+\eta(2-y)}{(1-\eta)(1+y)}\right].
\]
Intersect with $[0,1]$. Starting anywhere, one complete cycle gives a ratio in $[.227,.388]$. In the following cycle the inputs of the two $Ml$ dates lie in $[.595,.725]$ and $[.359,.457]$, respectively, using the unrounded bounds. In particular both belong to $[.35,.73]$.

Both atom weights on a canonical step exceed $.28$. Since $Z\le U/2$, the payment shortfall in either row, in the same units, is at most $2e/.28$. Thus for a canonical payment $w=1$ or $w=y\ge.35$ the actual payment lies in $[(1-\eta)w,w+\eta(1-w)]$. Here $24(.35)>2/.28$ pays for any slack.

\newpage
\sect{18.3 \quad THE SUPPORTING LINE}{Turning the trace into a uniform bound}
Every good date supplies at least one price, even during initialization. Its first row has canonical payment one in the units of Section 18.2. The actual payment is at least $1-\eta$ in those units, while the new maximum capital is at most half the old one in original units. Thus this price lies in $(U_{\rm out}/4,U_{\rm in}/4]$. These windows are disjoint across dates because the maximum contracts by at least a factor of two. On an $Ml$ date of a retained cycle the second price differs from the first since $y+\eta(1-y)<1-\eta$. It lies in the same window since
\[
 4(1-\eta)y>1+y+\eta(1-y)\qquad (.35\le y\le .73).
\]
A good run of $3q+u$ dates with $q$ retained cycles and $0\le u\le7$ other dates therefore supplies at least $5q+u$ distinct prices. Its length exceeds three fifths of this count by at most $2u/5\le14/5$. Add the $B'$ bad dates separately. Since there are at most $B'+1$ good runs,
\[
 d\le3m/5+(14/5)(B'+1)+B'\le3m/5+4(B'+1).
\]

\topic{Log cost.}
A step changes log mass by $\ln(t_v/Z)+\ln(Z_{\rm next}/t_v)$. The first term has conditional mean $I$. For a canonical edge the second is $-\ln s_v$ with $s_v=\one^\top P_v^\top p\ge1/4$. Three consecutive canonical edges give exactly $\lambda$ in total. At every other step $Z_{\rm next}/t_v\le100$. Indeed each positive weight of $p$ exceeds $.04$, each positive vertex coefficient is at least $1/4$, and the next atom only uses input coordinates supported by $P_v^\top p$. In a mixture this follows from the nonnegative decomposition of the normalized input weights.

Split at the $B$ noncanonical edges. Each remaining run contributes at most its length times $\lambda/3$ plus $2\ln4$. Since $2\ln4+\ln100<8$, summing gives
\begin{align*}
 \ln(1/x)
 &\le (\lambda/3)\E d+8\E B+3
       +\E\left[\sum I+D_{\rm end}/c\right]\\
 &\le \lambda m/5+305000D_0+300 .
\end{align*}
Here $\lambda<2.65$, and the coefficient before rounding is at most
$4(2.65)(67000)/3+8(5)/.0006+1/.82$.

\topic{Removing the additive constant.}
Repeat the word $N$ times. Between copies load its initial column $u$ from the selected coordinate using row masses $u_i/2$ and zero loss. The log cost including loading is $N\ell$, the gain $NG$ and the count at most $Nm$. Divide the estimate by $N$ and pass to the limit. This gives (C2). Rearrange (C2) as $G\le(c-1/305000)\ell+\lambda m/1525000$. Both coefficients are positive. Sum with feasible weights and use $V\le cs$ from Theorem 3 to obtain (C1).\done

\newpage
\sect{19 \quad CONCLUSION}{Why a fractional row changes the answer}
A third state makes it possible to pay the next cycle's price early. Theorem A shows the benefit at every positive budget pair. Theorems B and C describe what happens when the range bound is nearly attainable. At the minimum density the ordered prices become rigid. Below that density the shortfall grows at least linearly with the missing allowance.

\begin{center}
\begin{tikzpicture}[x=1cm,y=1cm]
\node[anchor=west] at (-.1,5.83) {\small Coefficient of $\ln T$ at $p=p_*$};
\draw[rulegray,thin] (0.00000,0.00000) -- (11.89000,0.00000) ;
\node[anchor=east] at (0.00000,0.00000) {\small $0.68$};
\draw[rulegray,thin] (0.00000,1.30000) -- (11.89000,1.30000) ;
\node[anchor=east] at (0.00000,1.30000) {\small $0.70$};
\draw[rulegray,thin] (0.00000,2.60000) -- (11.89000,2.60000) ;
\node[anchor=east] at (0.00000,2.60000) {\small $0.72$};
\draw[rulegray,thin] (0.00000,3.90000) -- (11.89000,3.90000) ;
\node[anchor=east] at (0.00000,3.90000) {\small $0.74$};
\draw[rulegray,thin] (0.00000,5.20000) -- (11.89000,5.20000) ;
\node[anchor=east] at (0.00000,5.20000) {\small $0.76$};
\draw[ink] (0.41000,0.00000) -- ++(0,-.10) node[below]{\small $0.80$};
\draw[ink] (2.05000,0.00000) -- ++(0,-.10) node[below]{\small $0.84$};
\draw[ink] (3.69000,0.00000) -- ++(0,-.10) node[below]{\small $0.88$};
\draw[ink] (5.33000,0.00000) -- ++(0,-.10) node[below]{\small $0.92$};
\draw[ink] (6.97000,0.00000) -- ++(0,-.10) node[below]{\small $0.96$};
\draw[ink] (8.61000,0.00000) -- ++(0,-.10) node[below]{\small $1.00$};
\draw[ink] (10.25000,0.00000) -- ++(0,-.10) node[below]{\small $1.04$};
\draw[ink] (11.89000,0.00000) -- ++(0,-.10) node[below]{\small $1.08$};
\draw[ink] (0,5.2)--(0,0)--(11.89,0);
\node at (5.945,-.92) {\small Price density budget $q=A/s$};
\draw[ink,dashed] (0.00000,4.86654) -- (11.89000,4.86654) ;
\node[anchor=west] at (0.1,4.51) {\small Range bound $cp_*$};
\draw[rulegray,densely dashed] (4.92981,0.00000) -- (4.92981,4.03000) node[above,text=ink] {\small $1/\ln3$};
\draw[sea,line width=1.4pt] (1.03095,1.47747) -- (8.60715,2.82242) -- (10.96371,3.09121) ;
\draw[gold,line width=1.3pt] (3.03969,0.55722) -- (9.27942,2.42372) ;
\fill[sea] (1.03095,1.47747) circle(1.8pt) node[above] {\small $F_7$};
\fill[sea] (8.60715,2.82242) circle(1.8pt) node[above] {\small $E_4$};
\fill[sea] (10.96371,3.09121) circle(1.8pt) node[above] {\small $E_3$};
\fill[gold] (3.03969,0.55722) circle(1.7pt);
\fill[gold] (9.27942,2.42372) circle(1.7pt);
\draw[sea,fill=white,line width=1pt] (4.92981,2.16961) circle(2.6pt) node[above left] {\small $0.71338$};
\draw[gold,fill=white,line width=1pt] (4.92981,1.12262) circle(2.6pt) node[below right] {\small $0.69727$};
\node[text=gold,anchor=west] at (8.5,1.86) {\small Bound (28)};
\end{tikzpicture}

\begin{minipage}{.95\linewidth}\small
\textbf{Figure 5.} Attainable coefficients for three states. The upper segments join $F_7,E_4,E_3$ by Section 16.7 and (32). The lower segment uses $R_5,R_4$ in (28). The circles show the two constructions at $A=c$. The dashed horizontal line is the rate available without a price-count restriction. The unrestricted optimum is unknown here.
\end{minipage}
\end{center}

\topic{What changes the answer?} A fractional row can preserve equality of payments across dates. That explains the seven-date improvement. Theorem 13 permits separate reward estimates on comparable inputs. Theorem 14 locates their failure under unrestricted reuse. Theorem 16 settles repricing on complete contact blocks. Theorems 17 and 18 show how the timing of charges can limit a proof even when a final bound survives.

\topic{The remaining question.} Write each candidate line through consecutive points $F_7,E_4,E_3$ as $G\le aK+bm$. Both have $a>.66$ and $b>0$. In Section 2.6, $1/\rho\ge63/4$ and $L_n\le9/8$, so $G_n<3/2<.66\ln(63/4)$. The auxiliary cycle gives $1937/800<.66\ln(1024/25)$. Even free prices would not suffice for those constructions. Proposition 4 leaves a precise test at the benchmark. Can a path through other capital ratios, with two jointly attainable rewards, earn more than $\alpha\ln(1/x)+\beta m$?

\newpage
\sect{20 \quad PROOF COVERAGE}{What the verification establishes}
The evidence archive separates formal statements from arithmetic checks and from arguments given in the text. Its proof map names the relevant declarations and records the software versions used to replay them.

\topic{Two states.} Lean checks the residual inequalities (A3), the deterministic record argument, the charge for an ordered list of visits at one price and the affine supports of $F$. For finite menus Lean proves (A2) directly from paired Bellman updates starting at zero. It also gives a fixed positive gap between a feasible mixture and all such two-state rates up to an additive constant, under the effective budgets. For general attained maxima one can retain the three maximizing forecasts per menu in (1) at each update. This preserves the costs and prices by induction. The finite construction is checked for a list of arbitrary block lengths, including reset, replication and padding. The asymptotic allocation, truncation and passage to the limit are written proofs.

\topic{The strict comparison.} The formal construction counts the actual positive payments in the two-coordinate updates. It covers every integer $n\ge3$ and the two short cycles. To avoid depending on rounded logarithms, one can bound the cost and gain per price by the pairs
\[
 (1.71,.915),\qquad(2.68,1.21),\qquad(4,1.384)
\]
in order of increasing cost. Each cost is an upper bound in doublings and each gain a strict lower bound, after sufficiently many repetitions. At $b=2$ use weights $(.71,.29,0)$. At $b=3$ use $(0,.76,.24)$. The Lean result gives a finite feasible mixture above $AF(s/(A\ln2))$ for every positive pair $p,A$. Theorem 7 connects mixtures to the original limit by a written argument.

\topic{Sharpness tests.} Lean verifies a witness to Theorem 8 with at most 180 prices, and verifies both seven-date counterexamples with exact counts. For Proposition 4 it checks seed compression, composition, repetition and removal of the loading term for a selected coordinate. The mixture formula is a written argument. Theorem 12 uses an exact finite certificate. Lean checks the price gaps in Proposition 10, Theorems 14 and 15 and Proposition 12. Proposition 13 and Theorems 16--18 use written proofs. Theorem 17 includes an integer certificate. Theorems 4--7, 9, 11, 13, B and C and the stationary and boundary estimates use written arguments.

\topic{Research process.} Google Co-Scientist contributed to [2] and suggested the fixed-path optimizer, two-line bound and deferred-charge example. OpenAI GPT-6 in Codex assisted with mathematical development, Lean proofs, computation and writing.

\newpage
\sect{REFERENCES}{Works cited}
{\small\setlength{\parindent}{0pt}\setlength{\parskip}{10pt}
[1] J. Candler (2026). \href{https://doi.org/10.5281/zenodo.25465200}{How Much Can Separating Forecast Laws Cost?} Preprint. See Theorem 5.\par
[2] J. Candler (2026). \textit{When Two States Are Too Few}. Working paper, version 6.1. See Theorem 5 and Sections 6--7.\par
[3] H. Xu and S. Mannor (2010). \href{https://proceedings.neurips.cc/paper_files/paper/2010/file/19f3cd308f1455b3fa09a282e0d496f4-Paper.pdf}{Distributionally Robust Markov Decision Processes}. Advances in Neural Information Processing Systems 23.\par
[4] J. Grand-Clément, N. Si and S. Wang (2026). \href{https://arxiv.org/abs/2411.08435v2}{Dynamic Programming-Compatible Uncertainty Sets in Robust Markov Decision Processes}. arXiv 2411.08435, version 2. \href{https://doi.org/10.1287/moor.2024.0760}{Journal article}.\par
[5] D. Bertsimas, L. Na, B. Stellato and I. Wang (2024). \href{https://arxiv.org/abs/2302.10369v2}{The Benefit of Uncertainty Coupling in Robust and Adaptive Robust Optimization}. arXiv 2302.10369, version 2. \href{https://doi.org/10.1287/ijoo.2023.0007}{Journal article}.\par
[6] S. Gaubert and Z. Qu (2014). \href{https://arxiv.org/abs/1307.4649v3}{Dobrushin's ergodicity coefficient for Markov operators on cones}. arXiv 1307.4649, version 3.\par
[7] R. Kleinberg and Y. Yuan (2013). \href{https://arxiv.org/abs/1305.0534}{On the Ratio of Revenue to Welfare in Single-Parameter Mechanism Design}. arXiv 1305.0534, p. 2.\par
[8] B. L. Gorissen and D. den Hertog (2013). \href{https://doi.org/10.1016/j.ejor.2012.10.007}{Robust counterparts of inequalities containing sums of maxima of linear functions}. \emph{European Journal of Operational Research} 227(1), 30--43.\par
[9] Y. Li and A. Shapiro (2026). \href{https://doi.org/10.1007/s10107-025-02297-y}{Rectangularity and duality of distributionally robust Markov decision processes}. \emph{Mathematical Programming} 220, 685--726. First published online 3 November 2025.\par}
\newpage
\sect{REFERENCES}{Works cited, continued}
{\small\setlength{\parindent}{0pt}\setlength{\parskip}{11pt}
[10] W. Wiesemann, D. Kuhn and B. Rustem (2013). \href{https://doi.org/10.1287/moor.1120.0566}{Robust Markov Decision Processes}. \emph{Mathematics of Operations Research} 38(1), 153--183.\par
[11] V. Goyal and J. Grand-Clément (2023). \href{https://doi.org/10.1287/moor.2022.1259}{Robust Markov Decision Processes: Beyond Rectangularity}. \emph{Mathematics of Operations Research} 48(1), 203--226. \href{https://arxiv.org/abs/1811.00215}{Preprint}.\par
[12] L. Xin and D. A. Goldberg (2021). \href{https://doi.org/10.1016/j.ejor.2020.07.041}{Time (in)consistency of multistage distributionally robust inventory models with moment constraints}. \emph{European Journal of Operational Research} 289(3), 1127--1141. \href{https://arxiv.org/abs/1304.3074}{Preprint}, Theorem 7.\par
[13] S. Mannor, O. Mebel and H. Xu (2012). \href{https://icml.cc/2012/papers/215.pdf}{Lightning Does Not Strike Twice: Robust MDPs with Coupled Uncertainty}. Proceedings of the 29th International Conference on Machine Learning. \href{https://arxiv.org/abs/1206.4643}{Preprint}.\par
[14] A. A. Ahmadi, R. M. Jungers, P. A. Parrilo and M. Roozbehani (2014). \href{https://doi.org/10.1137/110855272}{Joint Spectral Radius and Path-Complete Graph Lyapunov Functions}. \emph{SIAM Journal on Control and Optimization} 52(1), 687--717. \href{https://arxiv.org/abs/1111.3427}{Preprint}.\par
[15] H. Wang and M. Song (2011). \href{https://doi.org/10.32614/RJ-2011-015}{Ckmeans.1d.dp: Optimal $k$-means Clustering in One Dimension by Dynamic Programming}. \emph{The R Journal} 3(2), 29--33.\par}

\clearpage

\newgeometry{margin=1.06in,headheight=15pt,headsep=19pt,footskip=25pt}
\definecolor{ink}{HTML}{172635}\definecolor{sea}{HTML}{006660}
\definecolor{gold}{HTML}{A65319}\definecolor{line}{HTML}{AABABD}
\fancyhead[CO]{\small\itshape How Many States Really Matter?}
\linespread{1.09}\selectfont
\setlength{\parindent}{1.25em}\setlength{\emergencystretch}{1.75em}
\newcommand{\R}{\mathbf R}
\newtheorem{thm}{Theorem}\newtheorem{lem}{Lemma}
\setcounter{prop}{0}\setcounter{cor}{0}\setcounter{equation}{0}
\setcounter{page}{1}\renewcommand{\thepage}{A-\arabic{page}}
\renewcommand{\theHequation}{A.\arabic{equation}}
\renewcommand{\theHprop}{A.\arabic{prop}}\renewcommand{\theHcor}{A.\arabic{cor}}
\color{ink}
\thispagestyle{empty}
\begin{center}
{\small\color{sea}\bfseries APPENDIX A}\par
\vspace{16pt}
{\fontsize{25}{29}\selectfont\bfseries How Many States Really Matter?\par}
\vspace{9pt}
{\large State geometry and the cost of splitting forecast laws\par}
\vspace{16pt}
Justin Candler\quad $\cdot$ \quad Nous Enterprises LLC\par
\vspace{3pt}
{\small Projection, exposure and price counts}
\end{center}
\vspace{4pt}
\begin{quotation}\small
\noindent\textbf{Abstract.}
How many states does it take to reproduce the cost of using different forecasts for immediate and future loss?
At each date plot the shared and split costs of every state. If the upper convex hull has at most $k$ vertices at each continuation date, every attainable cost pair at a chosen start and horizon is realized by a model with at most $k$ states and two choices per menu. The loss cap and both total variation bounds survive. An approximate version bounds the gain from a larger model by the sum of the vertical errors of these hulls. At the benchmark diameters, attaining the three-state asymptotic rate requires a third vertex on at least $(0.10757-o(1))\ln T$ dates at unit exposure floor. We also determine the exact limiting ratio for any fixed number and range of positive maximum losses. The bound holds in every finite state space and is approached using one live state per loss level and a zero-loss absorbing state within each block.
\end{quotation}
\medskip
\sect{1 \quad THE QUESTION}{Which distinctions between states have a price?}
An evaluator who uses one forecast must pay its immediate loss and accept its continuation law together. A split evaluator can take the largest loss from one forecast and the worst continuation from another. Over many dates the difference can compound. The benchmark in [3] shows that three states can sustain a larger leading coefficient than two. It leaves a practical question for a model with hundreds of states. Which of those states help generate the difference?

For example, suppose a state has shared cost halfway between two others. A fair draw between those two states preserves the shared cost. If it also raises the split cost, the draw can replace that state in an upper bound. Doing this to every incoming forecast at once keeps the transition restrictions intact. The difficulty is that the replacement can overshoot the split cost. The second half of the proof removes precisely that overshoot.

The same model can have many distinct states but only a few different loss amounts. Sections 8--11 show how this second restriction changes the answer. Even an unlimited supply of states cannot produce logarithmic growth if the range of positive maximum losses stays bounded.

\topic{Scope.} The model may change with the chosen start and horizon. We compare sets of attainable pairs across models. The construction need not reproduce every start simultaneously, preserve a fixed physical menu or retain stationarity. In particular, the number of hull vertices certifies a sufficient model size. It can overstate the minimum size for a particular pair.

\newpage
\sect{2 \quad STATEMENT}{A geometric condition on the continuation values}
Let $E$ be nonempty and finite. At date $n$ and state $i$, the menu $\mathcal M_{n,i}$ consists of pairs $(\ell,p)$, with $0\le\ell\le L$ and $p$ a probability row on $E$. At each date the total variation distance $\tv(p,q)=\frac12\sum_i|p_i-q_i|$ is at most $\alpha$ within a menu and $\beta$ across all rows, where $0\le\alpha\le\beta<1$. Take nonempty compact menus, or assume maxima are attained for immediate loss, continuation and joint evaluations for every continuation vector. Write $pf=\sum_i p_i f(i)$. From $J_0=S_0=0$, count dates backwards and put
\begin{align}
J_{n+1}(i)&=\max_{(\ell,p)\in\mathcal M_{n,i}}(\ell+pJ_n), \nonumber\\
S_{n+1}(i)&=\max_{(\ell,p)\in\mathcal M_{n,i}}\ell+
              \max_{(\ell,p)\in\mathcal M_{n,i}}pS_n . 
\end{align}
Induction gives $0\le J_n\le S_n\le nL$. Fix $k\ge1$. At date $n$, take a nonempty set $A_n\subset E$ of at most $k$ representatives. For $\varepsilon_n\ge0$ require
\begin{equation}
 \max_{i\in E}\{S_n(i)-rJ_n(i)\}
 \le \max_{a\in A_n}\{S_n(a)-rJ_n(a)\}+\varepsilon_n
 \quad(\text{every real } r). 
\end{equation}
Write $w_n$ for the smallest size with zero error. Equivalently, keep the highest point at each abscissa and count the vertices on the upper hull, including the two ends when distinct. A straight segment contributes only its endpoints. At $n=0$ all points agree and $w_0=1$. We impose (2) for $0\le n<T$ because only those vectors feed into a later update.

\begin{thm}[Exact reduction]\label{th:main}
Fix $L,\alpha,\beta,T$. The following classes give exactly the same set of pairs $(J_T(i),S_T(i))$ as the model and start vary.
\begin{enumerate}\itemsep1pt
\item Any finite number of states, with $w_n\le k$ for every $n<T$.
\item At most $k$ states and two labelled choices per menu. One choice has zero loss. The other attains the shared maximum in (1).
\end{enumerate}
For every pair $(x,y)$ in this set, all $(x,s)$ with $x\le s\le y$ belong to it.
\end{thm}

\begin{thm}[Approximate reduction]\label{th:near}
Under (2), a model of at most $k$ states with the same bounds attains $(x,y')$ with $x=J_T(i)$ and $y'\ge S_T(i)-\sum_{n<T}\varepsilon_n$. For $L=1$ let $D_k(T,j)$ be the supremum of $S_T/J_T$ over at most $k$ states with $J_T\ge j$, holding $\alpha,\beta$ fixed. If $x\ge j>0$, then
\begin{equation}
 \frac{S_T(i)}x\le D_k(T,j)+\frac{\sum_{n<T}\varepsilon_n}{x}. 
\end{equation}
\end{thm}

\newpage
\sect{3 \quad PROJECTION}{The same replacement for every incoming forecast}
\begin{lem}[Two representatives suffice for each draw]
For a fixed $n$ and $i$, inequality (2) with the left maximum replaced by $S_n(i)-rJ_n(i)$ is equivalent to a distribution on $A_n$ supported on at most two states whose average $J_n$ equals $J_n(i)$ and whose average $S_n$ is at least $S_n(i)-\varepsilon_n$.
\end{lem}
\proof Write $(x,y)=(J_n(i),S_n(i)-\varepsilon_n)$ and $(x_a,y_a)=(J_n(a),S_n(a))$. A draw with the stated properties proves the inequality by averaging. Conversely suppose no draw works. Every representative at $x$ lies strictly below $y$. For all $x_b<x<x_a$,
\[
 \frac{y_a-y}{x_a-x}<\frac{y-y_b}{x-x_b},
\]
since the reverse weak inequality places the chord at or above $y$ at $x$. Choose $r$ larger than all left fractions and smaller than all right fractions, ignoring an empty side. Finiteness makes this possible even at the boundary. Then $y-rx>y_a-rx_a$ for every $a$, a contradiction.\done

\topic{Proof of Theorem \ref{th:near}.}
Use the same $k$ labels at all dates, repeating representatives when necessary. Let $a_n$ map these labels to the chosen states and set $a_T(b)=i$ for all $b$. The lemma supplies a stochastic matrix $K_n$ from the original states to labels. Use bars for restriction along $a_n$. Then
\[
 K_n\bar J_n=J_n,\qquad K_n\bar S_n\ge S_n-\varepsilon_n\mathrm{1}.
\]
At label $b$ and update $n+1$ copy the menu of $a_{n+1}(b)$, replacing $(\ell,p)$ by $(\ell,pK_n)$. Every test vector $v$ on the smaller model pulls back to $K_nv$, so attainment survives. The triangle inequality gives $\tv(pK_n,qK_n)\le\tv(p,q)$ for every pair. Using a different map for each forecast would fail even for two identical rows sent to different point masses.

Write $J',S'$ for the smaller recursion. Exact preservation of every shared candidate gives $J'_n=\bar J_n$ by induction. For a finer split estimate define $\delta_n=S_n-K_n\bar S_n$ and take a row $p_{n,b}$ attaining the original split continuation at $a_{n+1}(b)$. Set
\begin{equation}
 d_0=0,\qquad d_{n+1}(b)=p_{n,b}(\delta_n+K_nd_n). 
\end{equation}
Using that row in the new split maximum gives $\bar S_{n+1}-S'_{n+1}\le d_{n+1}$ whenever $\bar S_n-S'_n\le d_n$. Since $\delta_n\le\varepsilon_n\mathrm{1}$, induction gives $d_T(b)\le\sum_{n<T}\varepsilon_n$. Divide the resulting bound by $x>0$ for (3).\done

\topic{Interpretation.} Equation (4) weights the actual signed discrepancies by transition probabilities. A poorly represented state can cost little when the maximizing rows seldom reach it. A negative discrepancy can repay a positive one.

\newpage
\sect{4 \quad EXACT ATTAINMENT}{Removing the overshoot without moving the shared cost}
Fix any model and its full trajectory. At each state and date let $H$ be the largest immediate loss. Write $U$ for a row paired with $H$, $P$ for a row maximizing the split continuation, and $(\ell_*,V)$ for a shared maximizer. Suppress indices on the incoming vectors and denote the two outgoing values by $j',s'$. Then
\[
 UJ\le j'-H\le VJ,\qquad PJ\le j',\qquad s'=H+PS .
\]
The bound on $PJ$ uses nonnegative losses. The first two endpoints give a row $Q$ between $U$ and $V$ with $H+QJ=j'$. Also $QS\le PS$. This interpolation is the menu reduction in [3]. The next step makes its second choice adjustable.

\begin{lem}[Continuous adjustment]\label{lem:damp}
For any fixed state and horizon, one can attain every split cost between the shared and split costs while preserving the entire shared trajectory and the original bounds.
\end{lem}
\proof Use one parameter $0\le t\le1$ for all dates and states. Replace each menu by
\[
       (H,Q),\qquad (0,(1-t)Q+tP).
\]
The rows are convex combinations from their original menus. Convexity of total variation preserves both diameters. The first choice is shared-optimal throughout because $QJ\le j'$ and $PJ\le j'$. Induction preserves the whole shared trajectory. The new split vector $W_n(t)$ starts at zero, and satisfies, entry by entry,
\[
 W_{n+1}(t)=H+\max\{QW_n(t),\,((1-t)Q+tP)W_n(t)\}.
\]
Each entry is continuous as a finite maximum of continuous functions. At $t=0$ the recursion yields $J$ and at $t=1$ it yields $S$. The intermediate value theorem at the prescribed state and date proves the claim.\done

\topic{Proof of Theorem \ref{th:main}.}
With zero error the projected model of Section 3 has the required shared cost and at least the desired split cost. Apply Lemma \ref{lem:damp} to that model. The same argument attains every lower split cost down to the shared cost. Conversely an at-most-$k$-state model satisfies (2) with all states as representatives.\done

\topic{Finding the parameter.} The split update at fixed input $v$ is $H+Qv+t\max\{0,(P-Q)v\}$. It is nondecreasing in $t$ and order preserving in $v$. Hence $W_T(t)$ is nondecreasing entrywise, so bisection works even if ties create flat intervals. Each step is nonexpansive in the maximum norm. The span estimate of Section 6 then bounds the effect of changing $t$ to $u$ by $T\alpha L|t-u|/(1-\beta)$ over the whole recursion.

\topic{Why all real slopes matter.} Seed $J_1=S_1=(1,0)$ with common transition and losses $(1,0)$. At the next date give state one only $(3/8,e_2)$ and state two the choices $(1/4,e_2)$ and $(0,e_1/4+3e_2/4)$, where $e_i$ denotes a point mass. The resulting pairs are $(3/8,3/8)$ and $(1/4,1/2)$. The second wins for every $r\ge0$, yet no draw from it alone reproduces the first shared cost. The negative slopes in (2) protect the right endpoint.

\newpage
\sect{5 \quad AN EXACT EXAMPLE}{Five states, three vertices and a two-state alternative}
Use the bounds $L=1$, $\alpha=1/4$ and $\beta=1/2$. Start with a common row $e_1$ and loss one at state five, zero elsewhere. At the second update give each state $i$ a choice $((i-1)/8,e_1)$. Give state three a second choice $(0,3e_1/4+e_5/4)$. The incoming seed makes its shared cost $1/4$ and its split cost $1/2$. All other states stay on the diagonal.
\begin{center}
\begin{tikzpicture}[x=1.25cm,y=.95cm,font=\normalsize]
\draw[->,ink] (0,0)--(4.64,0) node[right] {$J_2$};
\draw[->,ink] (0,0)--(0,4.70) node[above] {$S_2$};
\foreach \x/\z in {1/{$1/8$},2/{$1/4$},3/{$3/8$},4/{$1/2$}} {
\draw[line,dotted] (\x,0)--(\x,4);\draw[line,dotted] (0,\x)--(4,\x);
\node[below] at (\x,-.05) {\z};\node[left] at (-.04,\x) {\z};}
\node[below left] at (0,0){$0$};
\draw[gold,dashed,thick] (0,0)--(4,4);
\draw[sea,line width=1.5pt] (0,0)--(2,4)--(4,4);
\foreach \x/\y in {1/1,3/3}{
\draw[->,ink,thick] (\x,\y+.11)--(\x,\y+.93);
\fill[ink] (\x,\y) circle (2.7pt);}
\foreach \x/\y in {0/0,2/4,4/4} \fill[sea] (\x,\y) circle (3pt);
\draw[sea,line width=1.5pt] (5.1,3.65)--(5.7,3.65) node[right,ink]{Three representatives};
\draw[gold,thick,dashed] (5.1,2.95)--(5.7,2.95) node[right,ink]{Two endpoints};
\node[anchor=north west,align=left,text width=4.8cm] at (5.04,2.43) {Each arrow raises split cost by $1/8$ while keeping shared cost fixed. Under a uniform draw the total increase is $1/20$.};
\end{tikzpicture}
\end{center}
\noindent\textbf{Figure 1.} The upper boundary and the endpoint chord after two updates. The five abscissas are distinct. States two and four can each be replaced by a fair draw between their neighbors.

\topic{One more date.} Give every state a single zero-loss choice with the uniform row. The resulting pair is $(1/4,3/10)$. The three-vertex projection changes the split coordinate to $7/20$. In Lemma \ref{lem:damp} the parameter $t=1/2$ restores $3/10$ exactly. With only the two endpoints, the projection gives $1/4$ in both coordinates. If the last row is instead concentrated on state three, its split shortfall equals the full vertical defect $1/4$. Thus the uniform coefficient in the projection estimate can be attained for this specified map.

\topic{A different realization.} Seed two states with $(1,0)$ in both vectors. Then use the same menu in both states, $(1/4,e_2)$ and $(0,e_1/20+19e_2/20)$. A final common zero-loss readout gives $(1/4,3/10)$. The original third vertex did not force a third state for this output.

\topic{Arbitrarily large examples.} Enlarge any model by adding states with menus formed from fixed convex weights on its original states. A new choice consists of an independent selection in each original menu, averaged with those weights and supported on the old states. Every maximum separates across the selections. Each new value pair is therefore the corresponding convex combination at every date. Comparing matched components gives the within-menu bound, and comparing all pairs gives the cross-menu bound. This produces arbitrarily many distinct points on any nontrivial segment without enlarging the upper hull.

\newpage
\sect{6 \quad A NECESSARY CONDITION}{How often must the additional state matter?}
Write $\Delta_n=S_n-J_n$ for the premium and $\spn(f)=\max f-\min f$. Put
\[
 B=\frac{\alpha L}{(1-\beta)^2},\qquad
 N_k(T)=\#\{0\le n<T:w_n>k\}.
\]
\begin{prop}[Frequency bound]\label{pr:freq}
For every finite state space, $\spn(\Delta_n)\le B$ at all dates. If $L=1$, $k\ge2$ and $x=J_T(i)\ge j>0$, then
\begin{equation}
 \frac{S_T(i)}{x}\le D_k(T,j)+\frac{B\,N_k(T)}x . 
\end{equation}
\end{prop}
\proof Centering $f$ at its midrange gives $(p-q)f\le\tv(p,q)\spn(f)$. Equation (1) yields $\spn(S_{n+1})\le L+\beta\spn(S_n)$, hence $\spn(S_n)\le L/(1-\beta)$. At one state, use a largest-loss row $U$ in the shared maximum and a largest-continuation row $P$ in the split maximum. At another state take a shared maximizer with row $V$ and use its loss and row in the split maximum. Thus
\[
 \Delta_{n+1}(i)\le (P-U)S_n+U\Delta_n,\qquad
 \Delta_{n+1}(j')\ge V\Delta_n .
\]
Subtracting gives $\spn(\Delta_{n+1})\le\alpha L/(1-\beta)+\beta\spn(\Delta_n)$, proving the first assertion. On any date with $w_n>k$, interpolate between a smallest and largest shared cost. The draw preserves $J_n$ and can lose at most the span of $\Delta_n$ in $S_n$. All other dates cost zero. Apply (3).\done

\begin{cor}[Recurrence at the benchmark]
Set $(L,\alpha,\beta,j)=(1,1/4,1/2,1)$. For any sequence of models and starts with $x_T=J_T(i_T)\ge1$ and
$\liminf S_T(i_T)/(x_T\ln T)\ge c_3$, one has
\[
 \liminf_{T\to\infty}\frac{N_2(T)}{x_T\ln T}
 \ \ge\ c_3-\frac{1}{\ln4}=0.1075747590\ldots,\qquad
 c_3=\frac{153-\sqrt{17}}{68\ln(80-16\sqrt{17})}.
\]
\end{cor}
\proof Here $B=1$. Divide (5) by $\ln T$ and use the two-state upper estimate of [3] $D_2(T,1)\le(\ln T-\ln\ln T)/\ln4+O(1)$. The same lower bound holds for $\sum_{n<T}\varepsilon_n/(x_T\ln T)$ for any two-representative approximations, by (3).\done

\topic{Finite separation.} At $T=1{,}546{,}907{,}599{,}446$ the bounds in [3] give $D_2<21.968$ and $D_3>21.973$. Thus some three-state trajectory forces $\sum_{n<T}\varepsilon_n>x/200$ for every two-representative approximation. This is one certified horizon. The earliest separation remains a separate question.

\newpage
\sect{7 \quad THE ATTAINABLE REGION}{A whole interval at the exact exposure floor}
Let $F_k(x)$ be the largest split cost at shared cost $x$ with at most $k$ states, for fixed $T\ge1$, $L>0$ and diameters. Theorem \ref{th:main} gives the same boundary if the nominal state count is unrestricted and every continuation hull has at most $k$ vertices.
\begin{prop}
The attainable set is compact and equals
\[
 \{(x,y): 0\le x\le TL,\quad x\le y\le F_k(x)\}.
\]
The function $F_k$ is nondecreasing and $T$-Lipschitz. For $0<x<y\le TL$,
\begin{equation}
 TL-\frac{TL-y}{TL-x}\big(TL-F_k(x)\big)
 \le F_k(y)\le \frac yx F_k(x). 
\end{equation}
With $L=1$ and $0<j\le T$, the attainable ratios under $J_T\ge j$ are exactly $[1,D_k(T,j)]$. Every one is attained at $J_T=j$.
\end{prop}
\proof Consider all two-choice models on each labelled space of size $1$ through $k$. Only the first $T$ updates matter. Their probability simplices and loss intervals are compact and the diameter constraints are closed. These finite menus give continuous values by (1), and arbitrary unused dates can have zero loss and a common row. Taking a finite union over starts and sizes gives a compact set. Theorem \ref{th:main} identifies this set with the full region. Constant losses $x/T$ supply the diagonal. Lemma \ref{lem:damp} fills every vertical interval.

Replacing all losses by $a\ell+(1-a)L$ sends each terminal cost $z$ to $az+(1-a)TL$ by induction. Choose $a=(TL-y)/(TL-x)$ to obtain the lower bound in (6), also valid at $x=0$. Conversely multiply losses at an optimizer for $y$ by $x/y$ to get the upper bound.

Finally $S_n\le nJ_n$ follows by induction. The largest immediate loss is bounded by the new shared value, as is each row's expectation of the preceding shared vector. Thus $F_k(0)=0$ and
\[
 0\le F_k(y)-F_k(x)\le (y-x)F_k(x)/x\le T(y-x)
\]
for $x>0$, with the origin covered directly. Since $F_k(x)/x$ is nonincreasing, the ratio maximum occurs at $j$. The interval assertion follows.\done

\topic{What carries over.}
With fixed floor $j>0$, unit loss cap, at most two vertices per date and fixed $0<\alpha\le\beta<1$, the expansion in [3] gives $D_2(T,j)=(\ln T-\ln\ln T)/\lambda_2+O(1)$ with $\lambda_2=\ln(1/\max\{\alpha,\beta^{\beta/\alpha}\})$. At the benchmark, at most three vertices per date give the sharp leading coefficient $c_3$ even with arbitrarily many states. In the approximate case the finite inequality becomes
\[
 \frac{S_T(i)}x\le c_3\ln(T/x)+4.0241+\frac{\sum_{n<T}\varepsilon_n}{x}
 \qquad (L\le1,\ \alpha\le1/4,\ \beta\le1/2,\ x>0).
\]

\newpage
\newpage
\sect{8 \quad A SECOND RESTRICTION}{How much variation in losses does splitting need?}
Theorem 5 of [4] bounds the ratio by counting recurring vectors of maximum losses. The visit argument behind that result can count a different object. A loss of one dollar tomorrow and a loss of one dollar today belong to the same level even if they occur in different states and every other menu entry has changed.

Let $H_n(i)=\max_{(\ell,p)\in\mathcal M_{n,i}}\ell$. Across all $n<T$ and states, let $h_1<\cdots<h_s$ be the distinct \emph{strictly positive} values of $H_n(i)$. Only maxima enter this list. A model can have infinitely many choices per menu and still use two such levels. Assume $0<\alpha\le\beta<1$ and abbreviate
\[
 \tau=1-\beta,\quad d=\tau+\alpha,\quad
 \kappa=\alpha/\tau,\quad \nu=1+\kappa,\quad
 \gamma=\alpha/d,\quad \lambda=\ln(1/\gamma).
\]
When $\alpha=0$ the two recursions agree. If $s=0$ both vanish.

Fix $m\ge1$, $R\ge1$, $L>0$ and $j>0$. Allow arbitrarily many finite states and require $s\le m$ and $h_s/h_1\le R$ whenever $s>0$. Write $D(T;m,R,j)$ for the corresponding supremum of $S_T/J_T$ over starts with $J_T\ge j$. Horizons with $TL\ge j$ admit constant-loss models.
\begin{thm}[Sharp bound for a prescribed number and range of loss levels]\label{th:levels}
Put $q=\lfloor\ln R/\lambda\rfloor$. For every $T$ and every admissible start with $J_T>0$ the ratio is at most
\begin{equation}
 C(m,R)=
 \begin{cases}
 \nu, &m=1,\\[2pt]
 q+1+\kappa R\gamma^q,& m\ge2,\quad 1\le R<\gamma^{-(m-1)},\\[2pt]
 \nu\big[1+(m-1)(1-R^{-1/(m-1)})\big],
       & m\ge2,\quad R\ge\gamma^{-(m-1)} .
 \end{cases}
\end{equation}
For each fixed choice of the parameters,
$\lim_{T\to\infty}D(T;m,R,j)=C(m,R)$. At most $m+1$ states and at most two choices per menu suffice for the lower bound.
\end{thm}
\noindent At $R=\gamma^{-(m-1)}$ both expressions give $m+\kappa$. For smaller ranges, the optimal construction uses successive ratios $\gamma$ and at most one shorter step. For larger ranges, it spreads the available levels evenly on a logarithmic scale. With only a count constraint the sharp limiting supremum is $\nu m$, obtained by letting $R$ grow after taking the fixed-parameter limit.

\begin{center}\small
\begin{tabular}{@{}lrrrrrr@{}}
\toprule
Range bound $R$ & 1 & 2 & 3 & 6 & 9 & 36\\
\midrule
$C(3,R)$ at the benchmark & 1.5 & 2 & 2.5 & 3 & 3.5 & 4\\
\bottomrule
\end{tabular}
\end{center}
\noindent Here the first argument of $C$ counts loss levels. The state count in the theorem is unrestricted. At $R=9$ the construction uses three live states and one absorbing state.

\begin{cor}[Growing loss ranges]
Hold the two diameters, loss cap and floor fixed. If $R_T\ln(1+R_T)=o(T)$, then for any sequence of positive integers $m_T$,
\[
 0\le C(m_T,R_T)-D(T;m_T,R_T,j)=o(1).
\]
\end{cor}
\noindent The convergence is additive, even when the sharp bound itself diverges. The state budget in this corollary may grow with $m_T$.

\newpage
\sect{9 \quad TWO UPPER BOUNDS}{What can one feasible forecast plan pay for?}
Fix rows $P_n$ attaining the split continuation at each state. For a function $f$ of the loss level let $W_0(f)=0$ and
\[
 W_{n+1}(f)(i)=f(H_n(i))+P_n(i)W_n(f).
\]
This is a positive linear map in $f$ and $W_T(\mathrm{id})=S_T$. Write $W(f)$ for its value at the chosen start and $J,S$ for the corresponding terminal costs.

\begin{lem}[A charge under the split rows]\label{lem:charge}
Suppose $0\le f(H)\le B$ at every realized maximum and
$f(H)>0$ implies $f(H)+\kappa B\le H$. Then $W(f)\le J$.
\end{lem}
\proof The across-menu diameter gives $\spn W_n(f)\le B/\tau$ by induction. Where the charge vanishes, use the forecast supplying $P_n(i)$, retaining its continuation and a nonnegative loss. Where it is positive, choose a loss-maximizing forecast. This change costs at most $\alpha B/\tau$ in expected continuation of $W_n(f)$. The immediate loss covers the charge and that possible shortfall. Inducting from zero gives $W_n(f)\le J_n$.\done

\topic{Counting the levels.} For each threshold $a>0$ charge $a/\nu$ when $H\ge a$ and zero elsewhere. The lemma gives $aW(\mathrm{1}_{H\ge a})\le\nu J$. With $h_0=0$ write $H=\sum_{r=1}^s(h_r-h_{r-1})\mathrm{1}_{H\ge h_r}$. Thus
\begin{equation}
 S\le\nu J\left(1+\sum_{r=2}^s (1-h_{r-1}/h_r)\right)
 \le\nu J\left(1+(m-1)(1-R^{-1/(m-1)})\right).
\end{equation}
For $m=1$ use just $\nu J$. Otherwise pad the $s-1$ consecutive ratios by ones to length $m-1$ and apply the arithmetic--geometric mean inequality. Their product is at least $1/R$. This proves the last branch of (7).

\topic{Using the range.} For $b>0$ set $f_b(H)=\min(H,b)-\min(H,\gamma b)$. Its cap is $(1-\gamma)b$ and $\kappa(1-\gamma)b=\gamma b$. Wherever the slice is positive, $f_b(H)+\gamma b\le H$. The lemma pays for the entire slice with one $J$. Starting at $b=h_s$ and repeating $r$ times leaves at most $h_s\gamma^r$ on each positive visit. Use the threshold $h_1$ for that remainder to obtain
\begin{equation}
 S\le \big(r+\nu R\gamma^r\big)J,\qquad r=0,1,2,\ldots .
\end{equation}
The forward difference of the parenthesis is $1-R\gamma^r$. Taking $r=q+1$ gives the middle branch of (7), including ties. In fact the remainder also costs at most $Th_s\gamma^r$. Thus for $J>0$ we obtain
\[
 \frac SJ\le \inf_{r=0,1,\ldots}\left[r+\gamma^r\min\{Th_s/J,\nu R\}\right].
\]
This recovers the horizon bound in \texttt{GCS01.Master} and adds a second control from observed loss levels.

\newpage
\sect{10 \quad MATCHING MODELS}{Two choices at each rung}
Choose increasing positive losses $h_1,\ldots,h_s$ with $h_s=L$. In addition to the $s$ live states take an absorbing zero-loss state. Display only the live mass of a row, sending the balance to that state. At live state $i<s$ use
\[
 (h_i,Q_i),\quad (0,P_i),\qquad
 Q_i=(\beta-\alpha)e_i,\qquad P_i=(\beta-p_i)e_i+p_i e_{i+1}.
\]
At the last state use the same $Q_s$ and $P_s=\beta e_s$. Every row gives at least $\tau$ to the absorbing state. For $0\le p_i\le\alpha$ the within-menu distance is exactly $\alpha$. Thus both restrictions hold. Let $u_i=h_i/h_{i+1}$ and choose
\[
 p_i=\min\{\alpha,\tau u_i/(1-u_i)\}.
\]
On the live states each Bellman map contracts the maximum norm by at most $\beta$ because the absorbing coordinate stays zero. Iteration from zero therefore converges to its unique fixed point. The shared solution is $J_i^\infty=h_i/d$. Indeed the collecting choice gives equality, while $P_iJ^\infty\le J_i^\infty$ is exactly $p_i(1-u_i)\le\tau u_i$. In the split recursion $P_i$ dominates $Q_i$ on nonnegative live vectors. For $z_i=S_i^\infty/J_i^\infty$ this gives
\begin{equation}
 z_s=\nu,\qquad z_i=\frac{d}{\tau+p_i}+
                    \frac{p_i}{(\tau+p_i)u_i}\,z_{i+1}.
\end{equation}
\topic{Widely spaced losses.} For $m\ge2$ and $R\ge\gamma^{-(m-1)}$ use $s=m$ and all $u_i=R^{-1/(m-1)}\le\gamma$. Each step adds $\nu(1-u_i)$ to $z_{i+1}$, giving the last branch of (7). A single live state gives the first branch.

\topic{Narrower ranges.} Put $u=1/(R\gamma^q)\in(\gamma,1]$. Use $q$ successive ratios $\gamma$ and then one ratio $u$ directly below the top, omitting it if $u=1$. This uses at most $q+2\le m$ live states. Each $\gamma$ step adds one. The top step gives $1+\gamma\nu/u=1+\kappa/u$, which equals $\nu$ when omitted. Thus $z_1=q+1+\kappa R\gamma^q$.

\topic{Exposure and convergence.} Use $b=\lceil 2jdR/L\rceil$ blocks of $n=\lfloor T/b\rfloor-1$ active dates for sufficiently large $T$. After each block in recursion order insert a common zero-loss row pointing to state one. Pad the initial zero vector with the remaining zero-loss dates. Each reset makes each value vector constant. Either recursion passes an additive constant through unchanged. Both costs therefore multiply by $b$ and the ratio stays the same. Resets add no positive levels.

By contraction, for a single active block the shared and split errors at state one are nonnegative and at most $\beta^n L/d$ and $\beta^n L/\tau$, respectively. Here the errors are the infinite values minus the finite values, and the bounds use the largest fixed-point coordinates for $J$ and the geometric sum for $S$. Since $h_1\ge L/R$, if $R\beta^n\le1/2$ the total shared value is at least $bL/(2dR)\ge j$. Dividing the split lower bound by the limiting shared value gives
\[
 0\le C(m,R)-D(T;m,R,j)\le\nu R\beta^n .
\]
For fixed parameters the right side vanishes. It also vanishes under Corollary 2 since $b=O(R)$ and $n/\ln(1+R)\to\infty$. This proves both assertions.\done

\newpage
\sect{11 \quad THE TWO RESTRICTIONS TOGETHER}{What a near-extremal family must do}
Use the benchmark diameters and unit loss cap. Consider any sequence of models and starts for which
\[
 x_T=J_T(i_T)\ge1,\qquad \liminf_{T\to\infty} S_T(i_T)/(x_T\ln T)\ge c_3.
\]
Write $m_T$ for the actual number of positive menu maxima and $R_T$ for their largest-to-smallest ratio. This family faces three simultaneous restrictions.
\begin{align*}
 \liminf\frac{N_2(T)}{x_T\ln T}
    &\ge c_3-1/\ln4=0.1075747590\ldots,\\
 \liminf\frac{m_T}{\ln T}
    &\ge \tfrac23c_3=0.5526148530\ldots,\\
 \liminf\frac{\ln R_T}{\ln T}
    &\ge c_3\ln3=0.9106642026\ldots .
\end{align*}
The first is Corollary 1. The second follows from (8) by bounding each increment by one. For the third use $r=\lceil\ln R_T/\ln3\rceil$ in (9). The resulting bound is $\ln R_T/\ln3+1+3/2$. Thus even with an unrestricted state space, a sequence at the benchmark rate must have positive maxima on scales separated by at least $T^{0.910664\ldots-o(1)}$.

\topic{A joint restriction.} Along any subsequence with $m_T/\ln T\to A$ and $\ln R_T/\ln T\to B$ finite, (8) implies
\[
 c_3\le\tfrac32 A(1-e^{-B/A}).
\]
Here $A>0$ by the second bound. If $B=c_3\ln3$, it follows that $A\ge c_3$. Indeed the right side increases strictly with $A$ for $B>0$ by $e^z>1+z$ at $z=B/A$, and at $A=c_3$ it equals $c_3$. A family using the least possible range permitted by our bound would therefore need substantially more levels than the separate count estimate requires.

\topic{Recurring profiles.} With $K$ daily profiles on $n$ states, let $A$ collect positive maxima above their own day's minimum. Then $|A|\le K(n-1)$. On every date the maximum at the visited state is bounded by the daily minimum plus $\sum_{a\in A}a\,\mathrm{1}_{H=a}$. The minima sum to at most $J$ by collecting each day. Lemma \ref{lem:charge} with the exact-level indicators gives $S\le(1+\nu K(n-1))J$. Taking $\alpha=\beta=\delta$ recovers the recurring-profile inequality of [4]. Equations (8) and (9) can be much tighter when many profiles reuse a small set of values.

\topic{State restriction.} With $m_T=\lceil c_3\ln T\rceil$ and $R_T=T^{c_3\ln3}$, Corollary 2 and (7) give a matching coefficient $c_3$ when the state budget can grow. Indeed $R_T\ln(1+R_T)=o(T)$ and $m_T-1<\ln R_T/\ln3$, so the last branch has $R_T^{-1/(m_T-1)}\to1/3$. Sections 7.1 and 18 of the main text show why three states cannot attain this coefficient under both caps.

\newpage
\sect{12 \quad CONTEXT AND VERIFICATION}{Where the reduction fits}
A convex coverage set in multi-objective decision making selects policies that suffice for a family of scalarized preferences [1]. Here the selected objects are continuation states. The weights $( -r,1)$ include either sign in the first coordinate to preserve both ends of the shared-cost interval. The hull calculation by itself says nothing about feasible transitions. The common stochastic map in Section 3 is what carries both variation bounds through the recursion.

Value equivalence compares models through their Bellman updates on specified functions and policies [2]. Our quantifiers are different. A model is constructed after fixing the two value trajectories. It first preserves every shared candidate on that trajectory and then matches one terminal pair. This permits changing rows and losses. No assertion about general equivalence of the models' Bellman operators follows.

\topic{Projection and interpolation.} Section 3 interpolates across states. Section 4 adjusts forecasts within a state. Reference [3] supplies the benchmark rates and finite gap. The unrestricted four-state coefficient remains open in this analysis.

\medskip
\noindent\textbf{Proof coverage.} The accompanying Lean development uses namespace \texttt{Forecast.Collapse}. The entries identify the formal statements for the main steps.
\begin{center}\small
\begin{tabular}{@{}p{.41\linewidth}p{.53\linewidth}@{}}
\toprule
Mathematical statement & Selected declarations\\ \midrule
Two-point draws and projection & \texttt{two\_points}, \texttt{covers\_iff}, \texttt{contract}, \texttt{transfer}\\
Signed discrepancies and (3) & \texttt{budget}, \texttt{compress}, \texttt{paid\_gap}\\
Continuous adjustment and pairs & \texttt{interval}, \texttt{exact\_pair}, \texttt{frontier\_eq}\\
Floor and downward closure & \texttt{floor\_eq}, \texttt{at\_floor}, \texttt{down\_closed}\\
Two and three representatives & \texttt{two\_bound}, \texttt{three\_bound}, \texttt{needed}\\
Premium span and (5) & \texttt{premium\_span}, \texttt{endpoints}, \texttt{frequency}\\
Loss charges and thresholds & \texttt{price}, \texttt{mark}, \texttt{layer\_bound}\\
Range and level bounds & \texttt{slice}, \texttt{dynamic\_range}, \texttt{distinct\_levels}\\
\bottomrule
\end{tabular}
\end{center}
\noindent Lean uses (2) directly. For Theorem 3 it proves the threshold inequality underlying (8) and the geometric bound (9). Ordering the levels, optimizing those inequalities, the matching construction and the limiting argument are written proofs. The hull interpretation, bisection estimate, state enlargement, compactness, regularity and asymptotic consequences are also written arguments. Exact arithmetic checks of the examples and stationary systems are separate.

\newpage
\sect{REFERENCES}{Works cited in Appendix A}\par\medskip
{\small\setlength{\parindent}{0pt}\setlength{\parskip}{4pt}
[1] D. M. Roijers, P. Vamplew, S. Whiteson and R. Dazeley (2013).
\href{https://roijers.info/pub/roijers13a.pdf}{A survey of multi-objective sequential decision-making}. \emph{Journal of Artificial Intelligence Research} 48, 67--113.

[2] C. Grimm, A. Barreto, S. Singh and D. Silver (2020).
\href{https://proceedings.neurips.cc/paper/2020/file/3bb585ea00014b0e3ebe4c6dd165a358-Paper.pdf}{The value equivalence principle for model-based reinforcement learning}. \emph{Advances in Neural Information Processing Systems} 33.

[3] J. Candler (2026). \emph{When Two States Are Too Few}. Working paper, revision 6.1, Sections 2 and 7. See also the corresponding finite-gap proofs.

[4] J. Candler (2026). \href{https://doi.org/10.5281/zenodo.25465200}{How Much Can Separating Forecast Laws Cost?} Preprint, Theorem 5.\par}
\end{document}